\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{}
\fi
\documentclass[11pt,letterpaper]{article}
\ifdefined\XeTeXversion\else
  \usepackage{cmap}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=1.0in,bottom=1.12in,left=1.0in,right=1.0in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\setlist[itemize]{leftmargin=2em,itemsep=0.22em,topsep=0.32em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.22em,topsep=0.32em}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\needspace{7\baselineskip}\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\needspace{5\baselineskip}\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.35em}{0.55em}
\titlespacing*{\subsection}{0pt}{1.0em}{0.35em}

\numberwithin{equation}{section}
\date{}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divz}{\operatorname{div}_0}
\newcommand{\us}{\_\allowbreak}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\Large\bfseries Doubling Past One-Third:\\[0.25em]
  Elementary Three-Eighths Orbit Bounds on Prime Cycles\par}
  \vspace{0.85em}
  {\normalsize Jonas Hertner\par}
  \vspace{0.18em}
  {\small Independent Researcher\par}
  \vspace{0.10em}
  {\small\texttt{jonashertner@pm.me}\par}
  \vspace{0.18em}
  {\small Code and verification artifacts: \href{https://github.com/jonashertner/doubling-past-one-third}{github.com/jonashertner/doubling-past-one-third}\par}
\end{center}
\vspace{0.45em}

\begin{abstract}
\noindent Interactive oracle proofs of proximity and correlated agreement for Reed-Solomon codes beyond the Johnson bound motivate sharp rational-interpolation bounds on prime multiplicative subgroups~$\mu_p$. Let $p \ge 7$ be a prime, let $k$ be an algebraically closed field of prime characteristic $q > \frac{76}{17}p$, and let $\mu_p \subset k^\times$ be the group of $p$-th roots of unity. Take any three-valued word on~$\mu_p$ in which each value occurs at most $(p - 1)/2$ times. For each dilation $g \in \F_p^\times$, let $r_g = D_g + b_g$ be the minimum sum of degree~$D_g$ and error count~$b_g$ over all rational functions $\PP^1 \to \PP^1$ interpolating the dilated word at~$g$. Write $e_g = 3r_g - p \ge 2b_g \ge 1$ for the excess above~$p/3$, where $b_g$ is the unique minimizing error count. Counting sites at a single dilation gives only $r_g > p/3$.

Comparing each dilation $g$ with its double~$2g$ breaks past~$p/3$ unconditionally using only elementary algebra over~$k(X)$. In the forward direction, for $q > 5p$, we prove $5p + 192b_g \le 177e_g + 40e_{2g}$, together with $p \le 23e_g + 6e_{2g}$ or $p + 117b_g \le 140e_g + 36b_{2g}$. Hence any low-score step $r_g = \frac{1}{3}p + o(p)$ forces a forward jump $r_{2g} \ge \frac{3}{8}p - o(p)$, and any doubled score below $(\frac{7}{18} - \varepsilon)p$ forces at least $\frac{1}{36}p - o(p)$ errors. In the two-sided and backward directions, letting $o_{g,2g}$ count common misses of $g$ and~$2g$, we prove $p + 3b_g + 3b_{2g} + 18o_{g,2g} \le 10e_g + 10e_{2g}$ for $q > 5p$, and $p + b_g \le 9e_g + 12e_{2g}$ for $q > \frac{76}{17}p$. Combining these inequalities yields a backward jump $r_{g/2} \ge \frac{10}{27}p - o(p)$ and an alternating-orbit floor of~$\frac{19}{54}p$ for $q > \frac{76}{17}p$, while for $q > 5p$ they force an orbit average of at least~$\frac{7}{20}p$, an alternating-orbit floor of~$\frac{17}{48}p$, and an odd-cycle excess of~$\frac{31}{360}p$.

The proofs use only polynomial syzygies, local valuations, and tame ramification on~$\PP^1$, with no ultraproducts or characteristic-zero transfer. The forward bound eliminates the degenerate square-discriminant case globally through an auxiliary dual pair; the two-sided bounds combine negated common-miss roots in~$-\mu_p$ with a residual divisibility argument. Explicit constructions show that both the $\frac{7}{20}p$ orbit floor and the quadratic divisibility threshold are sharp within this framework.
\end{abstract}

\vspace{0.4em}
{\small\noindent\textbf{MSC 2020:} 11T71, 14G50, 94B05. \quad \textbf{Keywords:} Reed-Solomon codes, rational interpolation, Hankel rank, prime cycles, finite fields, doubling orbits.}
\newpage

\section{Introduction}
\label{sec:intro}

Evaluating polynomials on a cyclic subgroup $\mu_p \subset \F_q^\times$ of prime order~$p$ defines a prime-length Reed-Solomon code. Recent studies of list decoding and correlated agreement for Reed-Solomon codes~\cite{BCIKS23,BCHKS25,BCPZZ26,CS25,DG25,Jer26,YZ26} motivate a clean algebraic question: when a word $c \colon \mu_p \to \PP^1(k)$ takes only three distinct values with each value occurring at most $(p - 1)/2$ times, how small can the middle Hankel rank of~$c$ be? As we verify in Section~\ref{sec:prelim}, that Hankel rank equals the minimum score $r = D + b$ of a rational map $P \colon \PP^1 \to \PP^1$ of degree~$D$ agreeing with~$c$ on all but $b$ sites of~$\mu_p$.

At a single dilation, elementary counting stalls at~$p/3$. Because each of the three values can occur up to $D$ times on the $p - b$ interpolated sites, one obtains $3D \ge p - b$, or equivalently
\begin{equation}
\label{eq:trivial-one-third}
e \;:=\; 3r - p \;\ge\; 2b \;\ge\; 0\,.
\end{equation}
No purely local inspection of one coordinate system breaks past $r = p/3 + o(p)$ unconditionally in small prime characteristic~$q$: indeed, $r$ can dip near $p/3$ at isolated primes when the field size~$q$ is only a small linear multiple of~$p$.

A new algebraic structure appears as soon as we compare a word across the doubling map $x \mapsto x^2$ on~$\mu_p$. For each nonzero residue $g \in \F_p^\times$, define the dilated word $c_g \colon \mu_p \to \PP^1(k)$ by $c_g(\zeta^{gi}) = c(\zeta^i)$ for a fixed primitive $p$-th root of unity $\zeta \in \mu_p$, so that $c_{2g}(x^2) = c_g(x)$ for every $x \in \mu_p$. Write $r_g = D_g + b_g$ for the minimum interpolation score of~$c_g$, let $b_g$ be its unique minimizing error count, let $e_g = 3r_g - p$ be its excess over~$p/3$, and let $V_g(X)$ be the monic polynomial vanishing on its $b_g$ missed sites. Because $p$ is odd, squaring permutes~$\mu_p$ while sending every $x \in \mu_p$ and its negative $-x \in -\mu_p$ to the same point $x^2 \in \mu_p$. That off-cycle partner~$-x$ creates algebraic syzygies between the minimal interpolants at~$g$ and~$2g$ that have no analogue at a single dilation.

In this paper, we push these finite-field doubling syzygies to their exact algebraic limits using only elementary polynomial algebra, local valuations in~$k[[\pi]]$, and tame Riemann-Hurwitz ramification on~$\PP^1$. No ultraproducts, no characteristic-zero differential-algebraic transfer, and no large-field asymptotic assumptions enter any proof: every theorem holds explicitly for every prime $p \ge 7$ and every prime characteristic $q > 5p$ (or $q > \frac{76}{17}p$ for our backward bound).

\subsection{Main results}

Fix a prime $p \ge 7$, an algebraically closed field $k$ of prime characteristic~$q$, and a three-valued word $c \colon \mu_p \to \PP^1(k)$ whose three values are distinct points of~$\PP^1(k)$ and each occur at most $(p - 1)/2$ times. For each $g \in \F_p^\times$, let $o_{g,2g} := \#\{x \in \mu_p : x \in Z(V_g) \text{ and } x^2 \in Z(V_{2g})\}$ denote the number of common misses of $g$ and~$2g$.

Our first main theorem establishes an unconditional forward jump from $1/3$ to~$3/8$ together with a compulsory error floor of~$p/36$ below~$7/18$.

\begin{maintheorem}
\label{thm:A}
Suppose $q > 5p$. For every $g \in \F_p^\times$,
\begin{equation}
\label{eq:thmA-1}
5p + 192b_g \;\le\; 177e_g + 40e_{2g}\,,
\end{equation}
and at least one of the following two inequalities holds:
\begin{equation}
\label{eq:thmA-2}
p \;\le\; 23e_g + 6e_{2g} \qquad \text{or} \qquad p + 117b_g \;\le\; 140e_g + 36b_{2g}\,.
\end{equation}
In particular, along any family of words with $p \to \infty$, $q > 5p$, and $r_g = \frac{1}{3}p + o(p)$, we have $r_{2g} \ge \frac{3}{8}p - o(p)$. Moreover, for any fixed $\varepsilon > 0$, if $r_g = \frac{1}{3}p + o(p)$ and $r_{2g} \le (\frac{7}{18} - \varepsilon)p$, then $b_{2g} \ge \frac{1}{36}p - o(p)$.
\end{maintheorem}

Our second main theorem couples $g$ and~$2g$ in both directions, combining a tripled common-miss bonus over $q > 5p$ with an asymmetric backward bound valid down to $q > \frac{76}{17}p$.

\begin{maintheorem}
\label{thm:B}
Let $g \in \F_p^\times$.
\begin{enumerate}
\item[(1)] If $q > 5p$, then
\begin{equation}
\label{eq:thmB-1}
p + 3b_g + 3b_{2g} + 18o_{g,2g} \;\le\; 10e_g + 10e_{2g}\,.
\end{equation}
Summing~\eqref{eq:thmB-1} over any doubling orbit (or union of orbits) $O \subseteq \F_p^\times$ gives
\begin{equation}
\label{eq:thmB-orbit}
20 \sum_{g \in O} r_g \;\ge\; 7p|O| + 2 \sum_{g \in O} b_g + 6 \sum_{g \in O} o_{g,2g}\,.
\end{equation}
More strongly, with the cross-product polynomial $u$ and even syzygy forms $S_1, S_2, S_3$ of Section~\ref{sec:cubic}, letting $m_S^{\mathrm{rad}}(g, 2g)$ denote the number of distinct places of~$\PP^1$ outside $Z(V_{2g}(X^2))$ dividing $\gcd(u, S_1 S_2 S_3)$, we still have
\begin{equation}
\label{eq:thmB-rad}
p + 3b_g + 3b_{2g} + 18o_{g,2g} + 6m_S^{\mathrm{rad}}(g, 2g) \;\le\; 10e_g + 10e_{2g}\,.
\end{equation}
\item[(2)] If $q > \frac{76}{17}p$, then
\begin{equation}
\label{eq:thmB-2}
p + b_g \;\le\; 9e_g + 12e_{2g}\,.
\end{equation}
In particular, along any family of words with $p \to \infty$, $q > \frac{76}{17}p$, and $r_g = \frac{1}{3}p + o(p)$, the backward neighbor satisfies $r_{g/2} \ge \frac{10}{27}p - o(p)$.
\end{enumerate}
\end{maintheorem}

Our third main theorem records the multi-step orbit consequences of Theorems~\ref{thm:A} and~\ref{thm:B}, excludes low-degree rational doubling symmetries at score~$p/3 + o(p)$, and pins down the exact algebraic barriers that stop the averaged orbit bound at~$7p/20$.

\begin{maintheorem}
\label{thm:C}
Let $O \subseteq \F_p^\times$ be a doubling orbit (necessarily of length $L = \ord_p(2) \ge 3$ for every prime $p \ge 7$).
\begin{enumerate}
\item[(1)] Suppose $O$ contains a dilation $g_0$ with $r_{g_0} = \frac{1}{3}p + o(p)$. Under $q > 5p$, the total excess over the averaged floor~$p/20$ satisfies
\begin{equation}
\label{eq:thmC-excess}
\sum_{g \in O} \left(e_g - \frac{p}{20}\right) \;\ge\; \frac{13}{720}p - o(p)\,,
\end{equation}
and if $L$ is odd, then $\sum_{g \in O} (e_g - \frac{p}{20}) \ge \frac{31}{360}p - o(p)$ (so at $L = 3$ the orbit mean is at least $\frac{233}{648}p - o(p)$). On a $2$-alternating excess profile $(0, E, 0, E, \dots)$, Theorem~\ref{thm:B} alone ($q > \frac{76}{17}p$) forces mean rank at least $\frac{19}{54}p$, while Theorem~\ref{thm:A} ($q > 5p$) raises it to~$\frac{17}{48}p$.
\item[(2)] At a dilation $g$ with $r_g = \frac{1}{3}p + o(p)$ and $q > 5p$, no rational map $\psi \colon \PP^1 \to \PP^1$ fixing the three labels pointwise can satisfy either $f_{2g}(X^2) = \psi(f_g(X))$ with $\deg \psi \le 2$ or $f_g(X) = \psi(f_{2g}(X^2))$ of arbitrary degree $d \ge 1$, where $f_g$ denotes the unique minimizing rational interpolant of~$c_g$.
\item[(3)] Both bounds are structurally sharp at their respective bottlenecks: the constant-orbit vector $(e_g, b_g) = (p/20, 0)$ achieves equality in~\eqref{eq:thmB-1} while keeping strictly positive slack in~\eqref{eq:thmA-1}, \eqref{eq:thmA-2}, and~\eqref{eq:thmB-2}; and the quadratic divisibility step of Sections~\ref{sec:cubic} and~\ref{sec:backward} admits explicit nonzero polynomial witnesses over every field~$k$ with $q \ne 3$ at degree $d = \deg U_{\mathrm{eff}} = \frac{1}{3}\sum_{i=1}^3 \deg F_i$ for pairwise coprime label factors $F_1, F_2, F_3$.
\end{enumerate}
\end{maintheorem}

\subsection{How the proofs work}

Two complementary finite-field constructions drive Theorems~\ref{thm:A} and~\ref{thm:B}. Both start from the same elementary syzygy data: writing $P = (P_1, P_2, P_3)$ for the reduced minimal interpolant at~$g$ in the target plane $Z_1 + Z_2 + Z_3 = 0$, the site products $D_i$ and miss polynomial $V = V_1 V_2 V_3$ satisfy $V P_i = R_i D_i$, while substituting $X^2$ into the corresponding syzygy at~$2g$ yields even polynomials $S_i$ satisfying $\sum_i S_i D_i D_i^* = 0$, where $F^*(X) = F(-X)$.

\paragraph{The complementary-minor cubic and negated common misses.}
In Section~\ref{sec:cubic}, the cross product of $(R_i^*)$ and $(S_i D_i)$ produces a single polynomial~$u$ of homogeneous grade $(e + 2l)/3$, together with a binary cubic $J(Z) = -\widehat{M}_1 \widehat{M}_2 \widehat{M}_3$ and a scalar $d = u^3 R / V$ of grade $H = 2(e + l) - b$ obeying the exact relation $(T - 1)J(P) = (T + 1)d C(P)$ with $T = X^p$. When $D$ exceeds the reduced grade~$H'$, differentiating along $\theta = X\,\mathrm{d}/\mathrm{d}X$ yields a binary cubic discrepancy $N_3'(X, Z)$ vanishing at~$P$, so $N_3' = (P_2 Z_1 - P_1 Z_2) Q_2'$.

If $Q_2' \equiv 0$, then the cubic rational map $\Phi = (J' + d' C)/(J' - d' C)$ solves a linear differential equation $\mathcal{D}\Phi = p\Phi$ whose nonzero finite critical values satisfy $\theta z = pz$. Section~\ref{sec:prelim} proves a unified tame ramification obstruction (Proposition~\ref{prop:ramification}) showing that this is impossible whenever the primitive discriminant factor $\Delta_{\mathrm{prim}}(X, z)$ has $X$-degree below $\min(p, q - 4p)$. In Section~\ref{sec:cubic}, we give a two-case unimodular shear proof that $u^6 (R/V^2)^2$ divides $\Disc_Z((1 - z)J + (1 + z)d C)$ homogeneously on~$\PP^1$, halving the discriminant degree from $4H$ to $4e + 4l$ and lowering the characteristic requirement to~$q > \frac{76}{17}p$.

To force $Q_2' \equiv 0$, we split each prime $\pi \mid u$ between a common factor $G = \prod \pi^{g_\pi}$ dividing $\gcd(J, d)$ and a residual cubic locus $U_{\mathrm{eff}} = \prod \pi^{m_\pi}$. On~$U_{\mathrm{eff}}$, Hessian-diagonal coordinates force $U_{\mathrm{eff}} \mid q_1'$ and $U_{\mathrm{eff}}^2 \mid q_0' q_2'$; when $\deg U_{\mathrm{eff}} > \deg Q_2'$, a five-line $\pi$-adic bootstrap forces $P$ to be constant. Lifting the factor cap to $g_\pi = \min(v_\pi(J), 3k_\pi)$ turns every common miss $x \in Z(V) \cap Z(V_{2g}(X^2))$ into two distinct roots of~$u$: at $+x \in \mu_p$ we get $v_{+x}(J) \ge 3$ (surplus~$3$), while at the negated root $-x \in -\mu_p$ the factor $V$ is a unit and we get $v_{-x}(J) \ge 4$ (surplus~$4$), tripling the common-miss bonus to~$+18o_{g,2g}$. In Section~\ref{sec:backward}, we instead evaluate $Q_2(X, Z)$ at the three labels~$v_i$ and prove by an all-integers valuation-signature analysis that $\widetilde{R}_i R_i^* \mid Q_2(X, v_i)$ without any unit-leading hypothesis, giving the asymmetric backward bound $p + b_g \le 9e_g + 12e_{2g}$.

\paragraph{The even polarization matrix and global elimination of the square branch.}
In Section~\ref{sec:even}, we construct a primitive even traceless $2 \times 2$ matrix~$N$ of even grade $h \le (4e + 2l - 6b)/3$ sending $P$ to $v P^*$ for a form~$v$ of grade~$h$. Cancelling $W = \gcd(v, C(P))$ of grade~$w$ yields a cubic $J = -UV^* C(NZ)/W$ and scalar $d = v^3 U^* V/W$ whose differentiated discrepancy factors as $E(Z) = \ell(Z) B_2(Z)$, where $\ell(Z) = y Z_1 - x Z_2$ and $B_2$ is a nonzero binary quadratic of grade $R = 6h + 2f - 2w - D$.

First, we show that partial coincidences $1 \le u < m$ between $m = \nu(v)$ and $u = \nu(W)$ cannot occur, so $u \in \{0, m\}$ at every root of~$v$. Second, we establish the exact local square congruence $B_2(Z) \equiv \frac{p}{2} U_0^2(a Z_1 + Z_2)^2 \pmod{\pi^{3m + 2q_0}}$ at $u = 0$ roots and combine it with a five-term gradient estimate at $u = m \ge 2$ good sites to prove $\nu(\Disc(B_2)) \ge 3m - \mathbf{1}_{\text{simple good site}}$. Whenever $\Disc(B_2) \not\equiv 0$, summing over~$\PP^1$ yields $2R \ge 3h - w_{\mathrm{simp}}$ with $w_{\mathrm{simp}} \le \min(w, b' + k_0)$, which implies~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2} directly.

The main remaining obstruction to making Theorem~\ref{thm:A} unconditional is the degenerate square branch $\Disc(B_2) \equiv 0$, where $B_2(Z) = g(X) L(Z)^2$ for a primitive linear form $L(Z) = \alpha Z_1 + \beta Z_2$ of grade~$d_L$. In Section~\ref{sec:square}, we introduce the dual pair
\begin{equation}
\label{eq:intro-M-pair}
\begin{pmatrix} M_1 \\ M_2 \end{pmatrix} \;:=\; N \begin{pmatrix} -\beta \\ \alpha \end{pmatrix}\,, \qquad \text{so that } M_1 = B\alpha - a\beta \text{ and } M_2 = -a\alpha - c\beta\,,
\end{equation}
of exact grade $h + d_L$. Because $\det N = -v v^* \not\equiv 0$, $M_1$ and~$M_2$ cannot both vanish. At every $u = 0$ root of~$v$ we obtain $\nu(g) + \nu(M_1) + \nu(M_2) \ge 4m$ with zero error-count loss (including at $x_0 \in Z(V^*)$, where the leading discrepancy in $c_1 - p U_0^2 a$ occurs at exact order~$4$ and still produces $\nu(g) + \nu(M_1) + \nu(M_2) = 5 > 4$). At every simple good site outside $Z(U U^* V)$, the vanishing of $[t^2]\Disc(B_2)$ and $[t^3]\Disc(B_2)$ forces $y^*(x_0)/x^*(x_0) \in \{-5, -\frac{1}{5}\}$ and pins the leading terms of $M_1/\beta$ and $M_2/\beta$ independently of all higher jets, proving $M_1 \not\equiv 0$, $M_2 \not\equiv 0$, and $\nu(g) + \nu(M_1) + \nu(M_2) = 3 = 4m - 1$. All four global algebraic subcases of $(M_1, M_2)$ beat~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2} with nonnegative slacks, completing the unconditional proof of Theorem~\ref{thm:A}.

\subsection{Notation and standing conventions}

Throughout the paper, $p \ge 7$ is a prime and $k$ is an algebraically closed field of prime characteristic~$q$ (always at least $\frac{76}{17}p > 3p$, so $2, 3, 5, p$ are invertible in~$k$ and $k^\times$ contains a primitive $p$-th root of unity~$\zeta$ and a primitive cube root of unity~$\omega$). We write $T := X^p$, $\theta := X\,\mathrm{d}/\mathrm{d}X$, and $F^*(X) := F(-X)$ for the sign involution on polynomials and matrices.

We work systematically with homogeneous polynomials (forms) on~$\PP^1$, or equivalently polynomials in~$X$ endowed with an explicit homogeneous grade; the valuation at infinity $v_\infty(F)$ of a polynomial $F$ of declared grade~$d$ is $d - \deg_X F \ge 0$, and $\deg_{\mathrm{hom}}$ denotes the declared grade. All divisibilities on~$\PP^1$ include the place~$\infty$. For a geometric point $x_0 \in \PP^1$, $\nu_{x_0}$ (or simply~$\nu$, or $v_\pi$ for the corresponding homogeneous prime~$\pi$) denotes the discrete valuation at~$x_0$. For a binary form $F(Z) = F(Z_1, Z_2)$ with coefficients in~$k[X]$, $\theta F$ differentiates only the $X$-coefficients, and $\nabla F = (\partial_{Z_1} F, \partial_{Z_2} F)$. For a fixed dilation $g \in \F_p^\times$, we abbreviate $r := r_g$, $s := r_{2g}$, $D := D_g$, $b := b_g$, $b' := b_{2g}$, $e := e_g = 3r - p$, $l := e_{2g} = 3s - p$, $k_g := e - 2b$ (written simply $k_0$ where $k$ denotes the base field), and $f := e - b = k_0 + b$.

\section{Rational interpolation, Hankel rank, and cubic ramification}
\label{sec:prelim}

Before introducing either doubling construction, we record two foundational ingredients: the exact equivalence between middle Hankel rank and minimal rational interpolation score on~$\mu_p$, and a unified tame ramification lemma for cubic rational maps solving a first-order differential equation.

\subsection{Hankel rank and unique minimal interpolants}

Let $c \colon \mu_p \to \PP^1(k)$ take values in three distinct targets of~$\PP^1(k)$ with maximum colour count at most $d_0 := (p - 1)/2$. By applying a target projectivity in $\mathrm{PGL}_2(k)$, we may temporarily move the three targets to distinct finite scalars in~$k$. For each $g \in \F_p^\times$, define the $d_0 \times (d_0 + 1)$ Hankel moment matrix
\begin{equation}
\label{eq:hankel-matrix}
M_g \;:=\; \left(\sum_{x \in \mu_p} x^{1 + i + j} c_g(x)\right)_{0 \le i < d_0,\; 0 \le j \le d_0}\,.
\end{equation}
The following lemma establishes the basic properties of the score $r_g = \rk(M_g)$.

\begin{lemma}
\label{lem:hankel}
For every $g \in \F_p^\times$, there exists a coprime pair of polynomials $(A_0, B_0) \in k[X]^2$ of degree $D_g := \max(\deg A_0, \deg B_0) \ge 1$, unique up to a common nonzero scalar in~$k^\times$, such that the rational map $P = [A_0 : B_0] \colon \PP^1 \to \PP^1$ misses $c_g$ on a set of $b_g$ sites in~$\mu_p$ satisfying $D_g + b_g \le d_0$. Moreover:
\begin{enumerate}
\item[(1)] The middle Hankel rank equals the minimum interpolation score: $\rk(M_g) = D_g + b_g = \min_{Q} (\deg Q + \#\{x \in \mu_p : Q(x) \ne c_g(x)\})$, where $Q$ ranges over all rational maps $\PP^1 \to \PP^1$.
\item[(2)] Writing $r_g := D_g + b_g$ and $e_g := 3r_g - p$, every colour count $n_i$ satisfies $n_i \le r_g$, and we have $e_g \ge 2b_g$ and $e_g \ge 1$.
\item[(3)] The score $r_g$ is invariant under target projectivities in $\mathrm{PGL}_2(k)$, cyclic shifts $x \mapsto \zeta^a x$ of~$\mu_p$, and inversion $g \mapsto -g$. Changing $c_g$ on $t$ sites changes $r_g$ by at most~$t$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} A polynomial $B(X) = \sum_{j=0}^{d_0} \beta_j X^j$ lies in $\ker M_g$ if and only if $\sum_{x \in \mu_p} x^{1+i} c_g(x) B(x) = 0$ for all $0 \le i < d_0$. Writing $A(X) = \sum_{m=0}^{p-1} \alpha_m X^m$ for the unique polynomial of degree below~$p$ interpolating $x \mapsto c_g(x) B(x)$ on~$\mu_p$, discrete Fourier inversion gives $\alpha_{p-m} = p^{-1} \sum_{x \in \mu_p} x^m c_g(x) B(x)$ for $1 \le m \le p - 1$. Since $p - d_0 = d_0 + 1$, the kernel condition holds precisely when $\alpha_m = 0$ for all $d_0 + 1 \le m \le p - 1$, that is, when $\deg A \le d_0$.

Because $M_g$ has $d_0$ rows and $d_0 + 1$ columns, $\ker M_g$ contains a nonzero polynomial~$B$, yielding a nonzero pair $(A, B)$ with $\deg A, \deg B \le d_0$ and $A(x) = c_g(x) B(x)$ on~$\mu_p$. If $(A_1, B_1)$ and $(A_2, B_2)$ are any two such pairs, then $A_1 B_2 - A_2 B_1$ vanishes at all $p$ points of~$\mu_p$ and has degree at most $2d_0 = p - 1 < p$, so $A_1 B_2 = A_2 B_1$. Dividing a nonzero pair $(A, B)$ by $G = \gcd(A, B)$ yields a unique coprime pair $(A_0, B_0)$ of degree $D_g \le d_0$. At each site $x \in \mu_p$ where $[A_0(x) : B_0(x)] \ne [c_g(x) : 1]$, the identity $A(x) = c_g(x) B(x)$ forces $G(x) = 0$; letting $V_g$ be the monic product over these $b_g$ misses, a pair $(W A_0, W B_0)$ satisfies the interpolation condition and degree bound $\le d_0$ if and only if $V_g \mid W$ and $\deg W \le d_0 - D_g$. Hence $\dim \ker M_g = d_0 - D_g - b_g + 1$, giving $\rk(M_g) = D_g + b_g \le d_0$. Any rational map $Q$ with score $\deg Q + b(Q) \le d_0$ yields a pair in $\ker M_g$ and therefore equals $[A_0 : B_0]$ by uniqueness.

\emph{(2)} If $D_g = 0$, then $P$ is constant and agrees with at most one colour, forcing $b_g \ge p - d_0 = d_0 + 1$, contradicting $D_g + b_g \le d_0$; thus $D_g \ge 1$. For each colour~$i$, let $b_i$ count the misses of colour~$i$. The $n_i - b_i$ interpolated sites of colour~$i$ are zeros of a nonzero linear form $A_0 - \lambda_i B_0$ of degree at most~$D_g$, so $n_i - b_i \le D_g$. In particular $n_i \le D_g + b_i \le r_g$, and summing over $i = 1, 2, 3$ yields $p - b_g \le 3D_g = 3(r_g - b_g)$, which rearranges to $e_g = 3r_g - p \ge 2b_g \ge 0$. Since $p \ge 7$ is prime, $3 \nmid p$, so $e_g \ne 0$ and therefore $e_g \ge 1$.

\emph{(3)} The characterization in~(1) is invariant under target projectivities, cyclic shifts $X \mapsto \zeta^a X$, and inversion $X \mapsto X^{-1}$ (which sends $c_g$ to $c_{-g}$ while preserving degree and error count). Modifying $c_g$ on $t$ sites increases the error count of the old minimizer by at most~$t$, and applying this symmetrically proves $|r_g(\tilde{c}) - r_g(c)| \le t$.
\end{proof}

\subsection{Target coordinates and doubling syzygies}

Fix a dilation $g \in \F_p^\times$, and write $r = r_g$, $s = r_{2g}$, $D = D_g$, $b = b_g$, $b' = b_{2g}$, $e = e_g$, $l = e_{2g}$, $k_0 = e - 2b$, and $f = e - b = k_0 + b$. We use two linearly equivalent coordinate systems on the target projective line~$\PP^1$.

In Sections~\ref{sec:cubic} and~\ref{sec:backward}, we embed the target line as the plane $Z_1 + Z_2 + Z_3 = 0$ in~$k^3$, placing the three labels at $Z_1 = 0$, $Z_2 = 0$, and $Z_3 = 0$, with cubic label form $C(Z) := Z_1 Z_2 Z_3$. Writing $P = (P_1, P_2, P_3)$ for the reduced minimal interpolant at~$g$ of homogeneous grade~$D$ (with $P_1 + P_2 + P_3 = 0$), let $D_i(X)$ be the monic product of linear factors $(X - x)$ over all sites $x \in \mu_p$ of colour~$i$ at~$g$, of degree $n_i = \deg D_i$, so that $D_1, D_2, D_3$ are pairwise coprime and $D_1 D_2 D_3 = T - 1$. Let $V = V_1 V_2 V_3$ be the monic miss polynomial at~$g$ factored by colour, with $\deg V_i = b_i$ and $\deg V = b$. For each $i \in \{1, 2, 3\}$, the product $V P_i$ vanishes on all sites of colour~$i$, giving nonzero polynomials $R_i$ of grade $r - n_i$ satisfying
\begin{equation}
\label{eq:syzygy-1}
V P_i \;=\; R_i D_i\,, \qquad \sum_{i=1}^3 R_i D_i \;=\; 0\,.
\end{equation}
At a miss $x \in Z(V_i)$ of colour~$i$, $D_j(x)$ and $D_k(x)$ are nonzero for $\{i, j, k\} = \{1, 2, 3\}$, so $V_j V_k \mid R_i$. Setting $\widetilde{R}_i := R_i / (V_j V_k)$ yields homogeneous forms of grade $r - n_i - (b - b_i) = D - (n_i - b_i)$, whose product $U := \widetilde{R}_1 \widetilde{R}_2 \widetilde{R}_3 = R / V^2$ (where $R := R_1 R_2 R_3$) has grade $k_0 = e - 2b$ and satisfies
\begin{equation}
\label{eq:cubic-base}
C(P) \;=\; \rho (T - 1)\,, \qquad \rho \;:=\; \frac{U}{V} \;=\; \frac{R}{V^3}\,.
\end{equation}
At the doubled step~$2g$, the colour-$i$ site polynomial is $D_i^{(2)}(Y) = \prod_{x \in Z(D_i)} (Y - x^2)$, which satisfies $D_i^{(2)}(X^2) = (-1)^{n_i} D_i(X) D_i^*(X)$. Substituting $Y = X^2$ into the corresponding identity $\sum_i R_i^{(2)}(Y) D_i^{(2)}(Y) = 0$ at~$2g$ and absorbing the signs $(-1)^{n_i}$ into $S_i(X) := (-1)^{n_i} R_i^{(2)}(X^2)$ gives even polynomials $S_i$ of homogeneous grade $2(s - n_i)$ obeying
\begin{equation}
\label{eq:syzygy-2}
\sum_{i=1}^3 S_i D_i D_i^* \;=\; 0\,.
\end{equation}
Moreover, letting $V'(Y)$ be the monic miss polynomial at~$2g$ (of degree~$b'$) and $V'_+(X) := V'(X^2)$, the product $S_i D_i D_i^*$ equals $V'_+(X) P_i^{(2)}(X^2)$ (since $(-1)^{n_i}(-1)^{n_i} = 1$).

In Sections~\ref{sec:cubic} (during the local bootstrap), \ref{sec:even}, and~\ref{sec:square}, it is convenient to diagonalize the Hessian of~$C$. Since $q > 3$, $k$ contains a primitive cube root of unity~$\omega$, and the invertible constant linear map
\begin{equation}
\label{eq:hessian-coords}
Z_1 \;=\; X_1 - X_2\,, \qquad Z_2 \;=\; \omega X_1 - \omega^2 X_2\,, \qquad Z_3 \;=\; \omega^2 X_1 - \omega X_2
\end{equation}
satisfies $Z_1 + Z_2 + Z_3 = 0$ and transforms $Z_1 Z_2 Z_3$ identically into $X_1^3 - X_2^3$, with the three labels at $(1, 1)$, $(1, \omega)$, and $(1, \omega^2)$ and $\Hess(X_1^3 - X_2^3) = -36 X_1 X_2$. We freely reuse the notation $(Z_1, Z_2)$ and $C(Z) = Z_1^3 - Z_2^3$ whenever we work in these Hessian-diagonal coordinates.

\subsection{A unified tame ramification obstruction}

Both of our main arguments construct a binary cubic $J(Z)$ and a nonzero scalar form $d(X)$ of common homogeneous grade~$H'$ satisfying $(T - 1) J(P) = (T + 1) d C(P)$. The following proposition records the ramification obstruction that turns a vanishing differential discrepancy into a contradiction with $3 \nmid p$.

\begin{proposition}
\label{prop:ramification}
Let $P = (P_1, P_2)^t$ be a primitive pair of grade $D \ge 1$ satisfying~\eqref{eq:cubic-base}, let $J(Z)$ be a binary cubic and $d(X)$ a nonzero form of common homogeneous grade~$H'$, and let $E(Z)$ be a binary quadratic of grade~$H'$. Suppose that:
\begin{enumerate}
\item[(a)] the relation $(T - 1) J(P) = (T + 1) d C(P)$ holds, and $J(v_i) \not\equiv 0$ for each of the three label vectors~$v_i$;
\item[(b)] writing $Y = Z_1 / Z_2$, $L = J / (d C)$, $\Phi = (L + 1)/(L - 1) = (J + d C)/(J - d C)$, and $\mathcal{D} = \theta + (E(Y, 1)/d)\partial_Y$, the identity $\mathcal{D}\Phi = p\Phi$ holds identically in~$k(X, Y)$;
\item[(c)] the primitive $z$-factor $\Delta_{\mathrm{prim}}(X, z) \in k[X, z]$ of the binary cubic discriminant $\Delta(X, z) := \Disc_Z((1 - z)J(Z) + (1 + z)d(X)C(Z))$ has $X$-degree strictly less than $\min(p, q - 4p)$.
\end{enumerate}
Then no such tuple $(P, J, d, E)$ exists.
\end{proposition}

\begin{proof}
Consider $\Phi \colon \PP^1_{\overline{k(X)}} \to \PP^1_{\overline{k(X)}}$ as a rational map of degree~$3$ in~$Y$. The numerator $J + d C$ and denominator $J - d C$ are coprime in $k(X)[Y]$: any common root $v \in \PP^1(\overline{k(X)})$ would satisfy $J(v) = d C(v) = 0$, hence $C(v) = 0$ since $d \ne 0$, forcing $v$ to be a label~$v_i$ and contradicting $J(v_i) \not\equiv 0$. Since $q > 4p \ge 28 > 3$, $\Phi$ is separable and tame of degree~$3$. Its derivative in~$Y$ has numerator proportional to $d (J C_Y - J_Y C)$, a nonzero binary quartic of degree at most $4 < q$, so its critical points are separable over~$k(X)$.

Let $y \in \PP^1(\overline{k(X)})$ be a critical point of~$\Phi$ with finite nonzero critical value $z = \Phi(y) \in \overline{k(X)}^\times$. Passing if needed to the reciprocal target coordinate $\tilde{Y} = 1/Y$ (where the velocity field $(E(Y, 1)/d)\partial_Y = -(E(1, \tilde{Y})/d)\partial_{\tilde{Y}}$ is regular at $\tilde{Y} = 0$ because $E$ is a binary quadratic), we have $\Phi_Y(X, y) = 0$. Differentiating $z = \Phi(X, y)$ along~$\theta$ therefore yields
\begin{equation}
\label{eq:crit-val-ode}
\theta z \;=\; \Phi_\theta(X, y) + \Phi_Y(X, y)\,\theta y \;=\; (\mathcal{D}\Phi)(X, y) \;=\; p\Phi(X, y) \;=\; pz\,.
\end{equation}
Because $z$ is a finite nonzero branch value, $(J + dC) - z(J - dC) = (1 - z)J + (1 + z)dC$ has a repeated projective root, so $z$ is a root of $\Delta_{\mathrm{prim}}(X, z)$. Note that $\Delta(X, z)$ is not identically zero (since $\Phi$ is separable) and has $z$-degree at most~$4$. Let $F(X, z) = \sum_{j=0}^m a_j(X) z^j \in k[X, z]$ ($1 \le m \le 4$, $a_0 a_m \ne 0$) be the primitive irreducible factor of $\Delta_{\mathrm{prim}}(X, z)$ vanishing at~$z$. By~\eqref{eq:crit-val-ode}, the polynomial $(\theta + p z \partial_z) F$ also vanishes at~$z$ and has $z$-degree at most~$m$, so $(\theta + p z \partial_z) F = \lambda(X) F$ for some $\lambda \in k(X)$. Comparing the coefficients of $z^0$ and~$z^m$ gives $\theta a_0 = \lambda a_0$ and $\theta a_m + m p a_m = \lambda a_m$, whence
\begin{equation}
\label{eq:log-deriv-ram}
\frac{\theta a_m}{a_m} - \frac{\theta a_0}{a_0} \;=\; -mp\,.
\end{equation}
For any nonzero polynomial $a(X) = c X^\alpha + \dots$ with $\alpha = \ord_0(a) \ge 0$, the logarithmic derivative $\theta a / a$ evaluates to~$\alpha$ at $X = 0$. Evaluating~\eqref{eq:log-deriv-ram} at $X = 0$ therefore yields $mp + (\alpha_m - \alpha_0) \equiv 0 \pmod{q}$, where $\alpha_i := \ord_0(a_i)$. Because $0 \le \alpha_0, \alpha_m \le \deg_X \Delta_{\mathrm{prim}} < \min(p, q - 4p)$ and $1 \le m \le 4$, we have
\begin{equation*}
0 \;<\; mp - \deg_X \Delta_{\mathrm{prim}} \;\le\; mp + (\alpha_m - \alpha_0) \;\le\; 4p + \deg_X \Delta_{\mathrm{prim}} \;<\; q\,,
\end{equation*}
which is impossible.

Thus $\Phi$ has no finite nonzero branch values; only $0$ and~$\infty$ can branch. By the tame Riemann-Hurwitz formula on~$\PP^1$, $\sum_{Q} (e_Q - 1) = 4$, and each fiber contributes at most $3 - 1 = 2$, so both $0$ and~$\infty$ must be totally ramified with a unique triple preimage each. By uniqueness and separability, both triple preimages are rational over~$k(X)$. Hence $\Phi(Z) = c(X) (L_1(Z)/L_2(Z))^3$ for independent $k(X)$-linear forms $L_1, L_2$ and a scalar $c \in k(X)^\times$. Evaluating at any label~$v_i$ gives $\Phi(v_i) = 1$, forcing $L_1(v_i), L_2(v_i) \ne 0$ and showing that $c(X) = (L_2(v_i)/L_1(v_i))^3$ is a cube in~$k(X)^\times$. Finally, evaluating $\Phi$ at $Z = P$ via hypothesis~(a) yields $X^p = T = \Phi(P) \in (k(X)^\times)^3$, contradicting $3 \nmid p$.
\end{proof}

\section{The complementary-minor cubic and the tripled common-miss bonus}
\label{sec:cubic}

We now construct the complementary-minor cubic $(J, d)$ from the doubling syzygies~\eqref{eq:syzygy-1} and~\eqref{eq:syzygy-2}, prove that $u^6 (R/V^2)^2$ divides its discriminant homogeneously on~$\PP^1$, establish the five-line $\pi$-adic bootstrap on the residual locus~$U_{\mathrm{eff}}$, and prove Theorem~\ref{thm:B}(1).

\subsection{Construction and exact discriminant divisibility}

Work in the symmetric target plane $Z_1 + Z_2 + Z_3 = 0$ with $C(Z) = Z_1 Z_2 Z_3$. The two rows $(R_1^*, R_2^*, R_3^*)$ and $(S_1 D_1, S_2 D_2, S_3 D_3)$ both annihilate $(D_1^*, D_2^*, D_3^*)^t$. Their cross product is unconditionally nonzero: indeed, if $R_j^* S_k D_k = R_k^* S_j D_j$ for all $j, k$, then multiplying by $D_j^* D_k^*$ and using $V^* P_m^* = R_m^* D_m^*$ and $V'_+ P_m^{(2)}(X^2) = S_m D_m D_m^*$ yields $P_j^* P_k^{(2)}(X^2) = P_k^* P_j^{(2)}(X^2)$, so primitivity of $P^*$ and $P^{(2)}(X^2)$ on~$\PP^1$ forces $D_g = 2D_{2g}$. Yet Lemma~\ref{lem:hankel} gives $3D_{2g} + b_{2g} \ge p$ and $D_{2g} + b_{2g} \le d_0 = (p - 1)/2$, whence $2D_{2g} \ge (p + 1)/2 > d_0 \ge D_g$, a contradiction. Since $(D_1^*, D_2^*, D_3^*)$ has no common projective zero, there is a unique nonzero homogeneous form $u$ of grade $\deg_{\mathrm{hom}}(u) = r + 2s - p = (e + 2l)/3 \ge 1$ such that, for every cyclic permutation $(i, j, k)$ of $(1, 2, 3)$,
\begin{equation}
\label{eq:u-def}
u D_i^* \;=\; R_j^* S_k D_k - R_k^* S_j D_j\,.
\end{equation}
Define the three linear forms $M_i(Z) := R_j R_j^* S_k Z_k - R_k R_k^* S_j Z_j$ of homogeneous grade $2(r + s - n_j - n_k)$. At a miss $x \in Z(V_i)$, both $R_j(x) = 0$ and $R_k(x) = 0$, so $V_i$ divides $M_i(Z)$ coefficientwise. Setting $\widehat{M}_i(Z) := M_i(Z)/V_i$ and recalling $V = V_1 V_2 V_3$, we define the binary cubic~$J$ and scalar form~$d$ of common homogeneous grade $H := 2(e + l) - b$ by
\begin{equation}
\label{eq:J-d-def}
J(Z) \;:=\; -\widehat{M}_1(Z)\widehat{M}_2(Z)\widehat{M}_3(Z) \;=\; -\frac{M_1(Z) M_2(Z) M_3(Z)}{V}\,, \quad d \;:=\; \frac{u^3 R}{V} \;=\; u^3 V \widetilde{R}_1 \widetilde{R}_2 \widetilde{R}_3\,.
\end{equation}
Substituting $V P_m = R_m D_m$ into $M_i(P)$ gives $V M_i(P) = u R_j R_k D_i^*$, so
\begin{equation}
\label{eq:Mhat-P}
\widehat{M}_i(P) \;=\; u \cdot \frac{R_j R_k}{V V_i}\, D_i^*\,, \qquad (i = 1, 2, 3)\,.
\end{equation}
Since $V_k V_i \mid R_j$ and $V_i V_j \mid R_k$, the quotient $R_j R_k / (V V_i)$ is a polynomial; thus $u \mid \widehat{M}_i(P)$ homogeneously on~$\PP^1$ for every $i = 1, 2, 3$ (at~$\infty$, the forms $V, V_i, D_i^*$ are monic and have valuation~$0$). Multiplying~\eqref{eq:Mhat-P} over $i = 1, 2, 3$ and using $D_1^* D_2^* D_3^* = -T - 1$ together with $V^3 C(P) = R(T - 1)$ yields
\begin{equation}
\label{eq:cubic-relation}
(T - 1) J(P) \;=\; (T + 1) d C(P)\,.
\end{equation}

We now show that the binary cubic discriminant $\Delta(X, z) := \Disc_Z((1 - z)J(Z) + (1 + z)d(X)C(Z))$ carries a large unconditional factor, halving the degree of its primitive $z$-factor from $4H$ to $4e + 4l$.

\begin{proposition}
\label{prop:disc-div}
For every cyclic permutation $(i, j, k)$ of $(1, 2, 3)$, the $2 \times 2$ determinant of $\widehat{M}_i, \widehat{M}_j$ in the basis $(Z_k, Z_i)$ satisfies $\det(\widehat{M}_i, \widehat{M}_j) = -\widetilde{R}_k R_k^* u u^*$. Moreover,
\begin{equation}
\label{eq:disc-div}
u(X)^6 \left(\frac{R(X)}{V(X)^2}\right)^2 \;\Big|\; \Delta(X, z)
\end{equation}
homogeneously on~$\PP^1$. Consequently, the primitive $z$-factor $\Delta_{\mathrm{prim}}(X, z)$ of $\Delta(X, z)$ has $X$-degree at most $4H - 6\deg_{\mathrm{hom}}(u) - 2(e - 2b) = 4e + 4l$.
\end{proposition}

\begin{proof}
Multiplying $\sum_m R_m D_m = 0$ by $R_1^* S_2 S_3$ and using $R_1^* S_2 D_2 = R_2^* S_1 D_1 + u D_3^*$ and $R_1^* S_3 D_3 = R_3^* S_1 D_1 - u D_2^*$ from~\eqref{eq:u-def} gives
\begin{equation*}
D_1\bigl(R_1 R_1^* S_2 S_3 + R_2 R_2^* S_3 S_1 + R_3 R_3^* S_1 S_2\bigr) \;=\; u\bigl(R_3 S_2 D_2^* - R_2 S_3 D_3^*\bigr) \;=\; -u u^* D_1\,,
\end{equation*}
where the last step applies the star involution to~\eqref{eq:u-def} (recalling $S_m^* = S_m$). Cancelling~$D_1$ yields $\Sigma := \sum_{\mathrm{cyc}} R_m R_m^* S_a S_b = -u u^*$. In coordinates $(Z_3, Z_1)$ with $Z_2 = -Z_1 - Z_3$, we have $M_1 = (R_2 R_2^* S_3 + R_3 R_3^* S_2)Z_3 + R_3 R_3^* S_2 Z_1$ and $M_2 = -R_1 R_1^* S_3 Z_3 + R_3 R_3^* S_1 Z_1$, whose determinant is $R_3 R_3^* \Sigma = -R_3 R_3^* u u^*$. Dividing by $V_1 V_2$ yields $\det(\widehat{M}_1, \widehat{M}_2) = -\widetilde{R}_3 R_3^* u u^*$, and cyclic symmetry handles all pairs.

To prove~\eqref{eq:disc-div}, fix any homogeneous prime $\pi$ on~$\PP^1$ and set $m_u := v_\pi(u) \ge 0$. The three forms $\widetilde{R}_1, \widetilde{R}_2, \widetilde{R}_3$ are pairwise coprime on~$\PP^1$: off $Z(V)$ (including~$\infty$), a common zero of $\widetilde{R}_i$ and~$\widetilde{R}_j$ would be a common zero of $P_i$ and~$P_j$, contradicting primitivity of~$P$; at a miss $x \in Z(V_i)$, $P_i(x) \ne 0$ forces $v_x(\widetilde{R}_i) = 0$ while $P_j(x), P_k(x)$ cannot both vanish. Hence $\pi$ divides at most one~$\widetilde{R}_k$; by symmetry, take $m_r := v_\pi(\widetilde{R}_3) \ge 0$ and $v_\pi(\widetilde{R}_1) = v_\pi(\widetilde{R}_2) = 0$.

Work in coordinates $(Z_3, Z_1)$, where $C(Z) = -Z_3^2 Z_1 - Z_3 Z_1^2$. Write $\widehat{M}_i = \pi^{c_i} \widetilde{M}_i$ with $c_i \ge 0$ and $\widetilde{M}_i = \alpha_i Z_3 + \beta_i Z_1$ primitive at~$\pi$, and put $c := c_1 + c_2 + c_3$. By definition of $M_1, M_2$, the $Z_1$-coefficients of $\widehat{M}_1$ and~$\widehat{M}_2$ are divisible by~$\widetilde{R}_3$, so $c_i + v_\pi(\beta_i) \ge m_r$ for $i = 1, 2$. By the determinant identity, $d_{ij} := v_\pi(\det(\widetilde{M}_i, \widetilde{M}_j)) \ge 0$ obeys $c_1 + c_2 + d_{12} \ge m_u + m_r$, $c_2 + c_3 + d_{23} \ge m_u$, and $c_3 + c_1 + d_{31} \ge m_u$. Also $v_\pi(d) \ge 3m_u + m_r$.

We want $v_\pi(\Delta(X, z)) \ge 6m_u + 2m_r$ (trivial if $m_u = m_r = 0$). If $c \ge \frac{3}{2}m_u + \frac{1}{2}m_r$, then every coefficient of $F_z = (1 - z)J + (1 + z)dC$ has valuation at least $\min(c, 3m_u + m_r) \ge \frac{3}{2}m_u + \frac{1}{2}m_r$, so $v_\pi(\Delta) \ge 4\min(c, 3m_u + m_r) \ge 6m_u + 2m_r$. Assume henceforth that $c < \frac{3}{2}m_u + \frac{1}{2}m_r$, and by symmetry between $\widehat{M}_1$ and~$\widehat{M}_2$, assume $c_1 \le c_2$.

For any chosen pivot $p_0 \in \{1, 3\}$, perform a unimodular linear coordinate change over $\mathcal{O}_\pi$ sending $\widetilde{M}_{p_0}$ to a unit multiple of~$W_3$: if $v_\pi(\alpha_{p_0}) = 0$, set $W_3 = Z_3 + \gamma Z_1$, $W_1 = Z_1$ with $\gamma = \beta_{p_0}/\alpha_{p_0}$ ($v_\pi(\gamma) = v_\pi(\beta_{p_0})$); if $v_\pi(\alpha_{p_0}) > 0$, then $v_\pi(\beta_{p_0}) = 0$, and we set $W_3 = Z_1 + \gamma Z_3$, $W_1 = Z_3$ with $\gamma = \alpha_{p_0}/\beta_{p_0}$ ($v_\pi(\gamma) \ge 1$). In both cases $C$ transforms into $-W_3^2 W_1 + (2\gamma - 1)W_3 W_1^2 + \gamma(1 - \gamma)W_1^3$, while $J = -\pi^c \widetilde{M}_1 \widetilde{M}_2 \widetilde{M}_3$ has zero $W_1^3$-coefficient. Letting $F_z = A_0 W_3^3 + A_1 W_3^2 W_1 + A_2 W_3 W_1^2 + A_3 W_1^3$ and denoting the other two indices by $\{q_0, r_0\} = \{1, 2, 3\} \setminus \{p_0\}$, we obtain
\begin{align*}
v_\pi(A_0) &\;\ge\; c\,, &
v_\pi(A_1) &\;\ge\; \min\bigl(c + d_{p_0 q_0},\; c + d_{p_0 r_0},\; 3m_u + m_r\bigr)\,, \\
v_\pi(A_2) &\;\ge\; \min\bigl(c + d_{p_0 q_0} + d_{p_0 r_0},\; 3m_u + m_r\bigr)\,, &
v_\pi(A_3) &\;\ge\; 3m_u + m_r + e_{p_0}\,,
\end{align*}
where $e_{p_0} := v_\pi(\gamma) \ge 0$. For $p_0 = 1$, we always have $e_1 \ge \max(0, m_r - c_1)$: if $v_\pi(\alpha_1) = 0$ then $e_1 = v_\pi(\beta_1) \ge m_r - c_1$, whereas if $v_\pi(\alpha_1) > 0$ then $v_\pi(\beta_1) = 0$ forces $c_1 \ge m_r$ and $\max(0, m_r - c_1) = 0 \le e_1$. We now split into two exhaustive cases.

\emph{Case~1: $c_1 \le c_3 + m_r$.} Choose pivot $p_0 = 1$. Since $c_1 \le c_2$ and $c_1 \le c_3 + m_r$, we have $3c_1 - m_r \le c < \frac{3}{2}m_u + \frac{1}{2}m_r$, so $c_1 < \frac{1}{2}(m_u + m_r) \le 2m_u + m_r$. Hence $c + d_{12} \ge c_3 + m_u + m_r \ge m_u + c_1$, $c + d_{31} \ge c_2 + m_u \ge m_u + c_1$, and $3m_u + m_r > m_u + c_1$, giving $v_\pi(A_1) \ge m_u + c_1$. Similarly, $c + d_{12} + d_{31} \ge 2m_u + m_r - c_1$ gives $v_\pi(A_2) \ge 2m_u + m_r - c_1$, while $v_\pi(A_3) \ge \max(3m_u + m_r, 3m_u + 2m_r - c_1)$. Every one of the five monomials in $\Disc(A_0, A_1, A_2, A_3) = A_1^2 A_2^2 - 4A_0 A_2^3 - 4A_1^3 A_3 - 27A_0^2 A_3^2 + 18A_0 A_1 A_2 A_3$ therefore has valuation at least $6m_u + 2m_r$:
\begin{align*}
v_\pi(A_1^2 A_2^2) &\;\ge\; 2(m_u + c_1) + 2(2m_u + m_r - c_1) \;=\; 6m_u + 2m_r\,, \\
v_\pi(A_0 A_2^3) &\;\ge\; c + 3(2m_u + m_r - c_1) \;=\; 6m_u + 2m_r + (c_2 - c_1) + (c_3 + m_r - c_1)\,, \\
v_\pi(A_1^3 A_3) &\;\ge\; 3(m_u + c_1) + (3m_u + 2m_r - c_1) \;=\; 6m_u + 2m_r + 2c_1\,, \\
v_\pi(A_0^2 A_3^2) &\;\ge\; 2c + 2(3m_u + m_r) \;=\; 6m_u + 2m_r + 2c\,, \\
v_\pi(A_0 A_1 A_2 A_3) &\;\ge\; c + (m_u + c_1) + (2m_u + m_r - c_1) + (3m_u + m_r) \;=\; 6m_u + 2m_r + c\,,
\end{align*}
where every excess term on the right is nonnegative.

\emph{Case~2: $c_1 \ge c_3 + m_r$.} Choose pivot $p_0 = 3$. Since $c_2 \ge c_1 \ge c_3 + m_r$, we have $3c_3 + 2m_r \le c < \frac{3}{2}m_u + \frac{1}{2}m_r$, forcing $m_u > 0$ and $c_3 < \frac{1}{2}(m_u - m_r) < 2m_u$. Consequently $c + d_{23} \ge c_1 + m_u \ge m_u + m_r + c_3$, $c + d_{31} \ge c_2 + m_u \ge m_u + m_r + c_3$, and $3m_u + m_r > m_u + m_r + c_3$, yielding $v_\pi(A_1) \ge m_u + m_r + c_3$, $v_\pi(A_2) \ge 2m_u - c_3$, and $v_\pi(A_3) \ge 3m_u + m_r$. Again all five monomials of $\Disc(A_0, A_1, A_2, A_3)$ have valuation at least $6m_u + 2m_r$:
\begin{align*}
v_\pi(A_1^2 A_2^2) &\;\ge\; 2(m_u + m_r + c_3) + 2(2m_u - c_3) \;=\; 6m_u + 2m_r\,, \\
v_\pi(A_0 A_2^3) &\;\ge\; c + 3(2m_u - c_3) \;=\; 6m_u + 2m_r + (c_1 - c_3 - m_r) + (c_2 - c_3 - m_r)\,, \\
v_\pi(A_1^3 A_3) &\;\ge\; 3(m_u + m_r + c_3) + (3m_u + m_r) \;=\; 6m_u + 4m_r + 3c_3\,,
\end{align*}
with $v_\pi(A_0^2 A_3^2)$ and $v_\pi(A_0 A_1 A_2 A_3)$ exceeding $6m_u + 2m_r$ by $2c$ and~$c$ respectively.

Since $v_\pi(\Delta) \ge 6m_u + 2m_r$ holds at every homogeneous prime~$\pi$ of~$\PP^1$, \eqref{eq:disc-div} follows. The degree of $\Delta(X, z)$ in~$X$ is at most $4H = 8e + 8l - 4b$, so removing $u^6 (R/V^2)^2$ leaves $X$-degree at most $4H - 2(e + 2l) - 2(e - 2b) = 4e + 4l$.
\end{proof}

\subsection{The reduced matrix identity and \texorpdfstring{$\pi$}{pi}-adic infinite bootstrap}

We now extract a common divisor $G$ from $(J, d)$ and analyze the resulting quadratic discrepancy~$Q_2'$. The following lemma works for any choice of cap $g_\pi \le \min(v_\pi(J), 3v_\pi(u))$ on the primes dividing~$u$, so we can invoke it in both Theorem~\ref{thm:B}(1) and Theorem~\ref{thm:B}(2).

\begin{lemma}
\label{lem:bootstrap}
For each homogeneous prime $\pi \mid u$ (with $k_\pi := v_\pi(u) \ge 1$) choose an integer $g_\pi$ satisfying $0 \le g_\pi \le \min(v_\pi(J), 3k_\pi)$. Set $G := \prod_{\pi \mid u} \pi^{g_\pi}$, $c := \deg_{\mathrm{hom}}(G)$, $H' := H - c$, and $U_{\mathrm{eff}} := \prod_{\pi \mid u} \pi^{m_\pi}$ where $m_\pi := \max(0, k_\pi - g_\pi)$. Define the reduced homogeneous forms $J' := J/G$ and $d' := d/G$ of grade~$H'$, and suppose that $D > H'$. Then:
\begin{enumerate}
\item[(1)] Pass to the Hessian-diagonal coordinates~\eqref{eq:hessian-coords} with $C(Z) = Z_1^3 - Z_2^3$ and write $J'(Z) = j_0 Z_1^3 + j_1 Z_1^2 Z_2 + j_2 Z_1 Z_2^2 + j_3 Z_2^3$, $A' := \frac{p}{6}\bigl(\begin{smallmatrix} j_0 & j_1 \\ -j_2 & -j_3 \end{smallmatrix}\bigr)$, $B'(Z) := [Z, A'Z] = \frac{p}{6}(j_2 Z_1^2 + (j_0 + j_3)Z_1 Z_2 + j_1 Z_2^2)$ (using $[Z, W] := Z_2 W_1 - Z_1 W_2$), and $\delta := \frac{1}{3}(\theta \log \rho + p/2)$. Then $d'\delta$ is a homogeneous form of grade~$H'$, and
\begin{equation}
\label{eq:reduced-ode}
d'\theta P \;=\; (d'\delta I + A')P\,, \qquad d'[P, \theta P] \;=\; B'(P)\,.
\end{equation}
\item[(2)] The cleared discrepancy $N'(X, Z) := d' C \theta J' - J' \theta(d' C) + B'(C J'_Y - J' C_Y) - \frac{p}{2}((d')^2 C^2 - (J')^2)$ (homogenized in~$Z$) is divisible by $C(Z)(P_2 Z_1 - P_1 Z_2)$, yielding a binary quadratic $Q_2'(X, Z) = q_0' Z_1^2 + q_1' Z_1 Z_2 + q_2' Z_2^2$ of homogeneous grade $2H' - D$ satisfying $N'(X, Z) = C(Z)(P_2 Z_1 - P_1 Z_2) Q_2'(X, Z)$.
\item[(3)] At every prime $\pi \mid U_{\mathrm{eff}}$ (so $m_\pi \ge 1$), $\pi^{m_\pi} \mid q_1'$ and $\pi^{2m_\pi} \mid q_0' q_2'$, with one of $q_0', q_2'$ a unit at~$\pi$. If moreover $J(v_i) \not\equiv 0$ for $i = 1, 2, 3$ and $4e + 4l < \min(p, q - 4p)$, then $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \le 2H' - D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Since $R = V^2 \widetilde{R}$ with $\widetilde{R} = \widetilde{R}_1 \widetilde{R}_2 \widetilde{R}_3$ and $\rho = \widetilde{R}/V$, we have
\begin{equation*}
d\delta \;=\; \frac{1}{3} u^3 \left(V \theta \widetilde{R} - \widetilde{R}\theta V + \frac{p}{2} V \widetilde{R}\right)\,,
\end{equation*}
which is divisible by $u^3$ homogeneously at every finite prime (and also at~$\infty$ in the reciprocal frame $w = 1/X$, where $P = w^{-D}\widetilde{P}$ and $\rho = w^{-(3D - p)}\widetilde{\rho}$ cause the $+D$ term of $\theta P$ and the $+\frac{3D}{3}$ term of $\delta P$ to cancel identically, leaving $\widetilde{d}(\delta - D) = \frac{1}{3}\widetilde{u}^3(-\frac{p}{2}\widetilde{V}\widetilde{R}_{\mathrm{hom}} - \widetilde{V} w \widetilde{R}_{\mathrm{hom}}' + \widetilde{R}_{\mathrm{hom}} w \widetilde{V}')$). Because $G \mid u^3$, both $d'$ and $d'\delta$ are homogeneous forms of grade~$H'$.

Differentiating $C(P) = \rho(T - 1)$ along~$\theta$ and substituting $2T/(T - 1) = 1 + J'(P)/(d' C(P))$ from~\eqref{eq:cubic-relation} gives $\nabla C(P) \cdot (d'\theta P - d'\delta P) = \frac{p}{2} J'(P) = \nabla C(P) \cdot A' P$. Thus the vector $d'\theta P - (d'\delta I + A')P$, of grade at most $D + H'$, is orthogonal to $\nabla C(P) = (3P_1^2, -3P_2^2)$. Because $P$ is primitive, $P_1^2$ and $P_2^2$ are coprime of maximum degree $2D > D + H'$, forcing $d'\theta P = (d'\delta I + A')P$. Taking $[P, \cdot]$ yields $d'[P, \theta P] = [P, A'P] = B'(P)$.

\emph{(2)} Direct symbolic expansion in $Y = Z_1 / Z_2$ (factoring $C(Y) = Y^3 - 1$ out of $N'(X, Y)$) gives $N'(X, Z) = C(Z) N_3'(X, Z)$, where $N_3'(X, Z) = n_3' Z_1^3 + n_2' Z_1^2 Z_2 + n_1' Z_1 Z_2^2 + n_0' Z_2^3$ has grade $2H'$ and coefficients
\begin{align}
6n_3' &\;=\; -3(d')^2 p + 6d'\theta j_0 + 3j_0^2 p - 6j_0 \theta d' - j_1 j_2 p\,, \notag \\
6n_2' &\;=\; 6d'\theta j_1 + 5j_0 j_1 p - j_1 j_3 p - 6j_1 \theta d' - 2j_2^2 p\,, \label{eq:n3-n2} \\
6n_1' &\;=\; 6d'\theta j_2 + j_0 j_2 p + 2j_1^2 p - 5j_2 j_3 p - 6j_2 \theta d'\,, \notag \\
6n_0' &\;=\; 3(d')^2 p + 6d'\theta j_3 + j_1 j_2 p - 3j_3^2 p - 6j_3 \theta d'\,. \label{eq:n1-n0}
\end{align}
Since $d'[P, \theta P] = B'(P)$ and $L(P) = (T + 1)/(T - 1)$ satisfies $\theta L(P) = \frac{p}{2}(1 - L(P)^2)$, we have $N'(X, P) = 0$ identically, whence $N_3'(X, P) = 0$. Primitive linear division by $P_2 Z_1 - P_1 Z_2$ produces $Q_2'(X, Z)$ of grade $2H' - D$.

\emph{(3)} Let $\pi \mid U_{\mathrm{eff}}$ with $m := m_\pi = k_\pi - g_\pi \ge 1$. Then $g_\pi < k_\pi$, so necessarily $g_\pi = v_\pi(J)$. Factoring $\widehat{M}_i = \pi^{v_i}\widetilde{M}_i$ with $\widetilde{M}_i$ primitive at~$\pi$ gives $v_1 + v_2 + v_3 = g_\pi$ and $J' = -\widetilde{M}_1 \widetilde{M}_2 \widetilde{M}_3$ up to a unit. By~\eqref{eq:Mhat-P}, $v_\pi(\widetilde{M}_i(P)) \ge k_\pi - v_i \ge k_\pi - g_\pi = m$ for each $i = 1, 2, 3$. Since both $\widetilde{M}_i$ and $P = (s, t)^t$ are primitive at~$\pi$, each $\widetilde{M}_i(Z)$ is a unit multiple of $t Z_1 - s Z_2$ modulo~$\pi^m$, so $J'(Z) \equiv \lambda (t Z_1 - s Z_2)^3 \pmod{\pi^m}$ for a unit $\lambda \in \mathcal{O}_\pi^\times$. Moreover, $v_\pi(d') \ge 3k_\pi - g_\pi = 3m + 2g_\pi \ge 3m$ and $v_\pi(d'\delta) \ge 3m$, so~\eqref{eq:reduced-ode} implies $A' P \equiv 0 \pmod{\pi^{3m}}$. Computing $A' P$ modulo~$\pi^m$ from $J' \equiv \lambda(t Z_1 - s Z_2)^3$ gives $\frac{p}{6}\lambda (-2 s t^3, -2 s^3 t)^t \equiv (0, 0)^t \pmod{\pi^m}$. Since $q > 3p$ and one of $s, t$ is a unit, we have $st \equiv 0 \pmod{\pi^m}$, so either $v_\pi(s) \ge m$ with $t$ a unit, or $v_\pi(t) \ge m$ with $s$ a unit.

Assume $v_\pi(s) \ge m$ and $t$ is a unit (the opposite case is identical under $Z_1 \leftrightarrow Z_2$). Then each $\widetilde{M}_i$ has a unit $Z_1$-coefficient and a $Z_2$-coefficient of valuation at least~$m$, so $v_\pi(j_0) = 0$, $v_\pi(j_1) \ge m$, $v_\pi(j_2) \ge 2m$, and $v_\pi(j_3) \ge 3m$, while $v_\pi(d') \ge 3m$ and $v_\pi(\theta d') \ge 3m - 1 \ge 2m$. (At $\pi = \infty$, passing to $w = 1/X$ replaces $\theta$ by $-\theta_w$, which preserves valuation and leaves the formulas~\eqref{eq:n3-n2} and~\eqref{eq:n1-n0} unchanged up to $p \mapsto -p$.) Substituting these valuations into~\eqref{eq:n3-n2} and~\eqref{eq:n1-n0} yields $n_3' = \frac{p}{2}j_0^2 + O(\pi^{2m})$ (a unit), $v_\pi(n_2') \ge m$, $v_\pi(n_1') \ge 2m$, and $v_\pi(n_0') \ge 3m$. Dividing $N_3'(Z)$ by $t Z_1 - s Z_2$ with $v_\pi(s/t) \ge m$ gives $v_\pi(q_0') = 0$, $v_\pi(q_1') \ge m$, and $v_\pi(q_2') \ge 2m$. Symmetrically, when $v_\pi(t) \ge m$ and $s$ is a unit, $v_\pi(q_2') = 0$, $v_\pi(q_1') \ge m$, and $v_\pi(q_0') \ge 2m$. Thus $U_{\mathrm{eff}} \mid q_1'$ and $U_{\mathrm{eff}}^2 \mid q_0' q_2'$.

Finally, suppose for contradiction that $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) > 2H' - D$. If $2H' - D < 0$, then $Q_2' \equiv 0$, hence $N' \equiv 0$, and Proposition~\ref{prop:ramification} (using Proposition~\ref{prop:disc-div}, since removing $G$ removes $G^4$ from $\Delta$ and leaves $\Delta_{\mathrm{prim}}$ unchanged) gives a contradiction. Otherwise $2H' - D \ge 0$ and $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \ge 1$. Comparing degrees forces $q_1' \equiv 0$ and $q_0' q_2' \equiv 0$. Pick any prime $\pi \mid U_{\mathrm{eff}}$. Since one of $q_0', q_2'$ is a unit at~$\pi$, they cannot both vanish; without loss of generality $q_2' \equiv 0$ and $q_0' \not\equiv 0$, placing us in the branch $v_\pi(s) \ge m \ge 1$, $t$ unit, with $Y := s/t$ satisfying $v_\pi(Y) \ge m \ge 1$. Then $N_3'(X, Z) = q_0'(X) Z_1^2 (t Z_1 - s Z_2)$ forces $n_0' \equiv 0$, $n_1' \equiv 0$, and $t q_1' = n_2' + Y n_3' \equiv 0$ identically.

We claim $j_1 \equiv 0$. Suppose instead $j_1 \not\equiv 0$ and set $\kappa := v_\pi(j_1) \ge m \ge 1$. Since $v_\pi(d') \ge 3$, $v_\pi(\theta d') \ge 2$, $v_\pi(j_3) \ge 3$, and $p j_0$ is a unit, every term of $6n_1' \equiv 0$ linear in~$j_2$ other than $p j_0 j_2$ has valuation at least $v_\pi(j_2) + 2 > v_\pi(j_2)$; balancing with $2p j_1^2$ therefore forces $v_\pi(j_2) \ge 2\kappa$. Next, dividing~\eqref{eq:reduced-ode} by $t^2$ yields the Riccati equation $d'\theta Y = \frac{p}{6}(j_2 Y^2 + (j_0 + j_3)Y + j_1)$. Writing $\kappa_Y := v_\pi(Y) \ge 1$, we have $v_\pi(d'\theta Y) \ge \kappa_Y + 2$, $v_\pi(j_3 Y) \ge \kappa_Y + 3$, and $v_\pi(j_2 Y^2) \ge 2\kappa + 2\kappa_Y$, so balancing $(j_0 + j_3)Y$ against $j_1$ forces $\kappa_Y = \kappa$ and $Y = -j_1/j_0 + O(\pi^{\kappa + 2})$. Substituting this into $n_2' = \frac{5}{6}p j_0 j_1 + O(\pi^{\kappa + 2})$ and $n_3' = \frac{1}{2}p j_0^2 + O(\pi^2)$ gives
\begin{equation*}
0 \;\equiv\; n_2' + Y n_3' \;=\; \left(\frac{5}{6} - \frac{1}{2}\right) p j_0 j_1 + O(\pi^{\kappa + 2}) \;=\; \frac{1}{3} p j_0 j_1 + O(\pi^{\kappa + 2})\,.
\end{equation*}
Because $3p j_0$ is a unit at~$\pi$, this forces $v_\pi(j_1) \ge \kappa + 2$, contradicting $v_\pi(j_1) = \kappa$. Thus $j_1 \equiv 0$. Now $n_1' \equiv 0$ forces $j_2 \equiv 0$ (else $p j_0 j_2$ has strictly smaller valuation than all other terms), and the Riccati equation $d'\theta Y = \frac{p}{6}(j_0 + j_3)Y$ forces $Y \equiv 0$ (else $v_\pi(d'\theta Y) \ge \kappa_Y + 2 > \kappa_Y$). Hence $P = (0, t)^t$ is constant, contradicting $D \ge 1$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:B}(1)}{Theorem B(1)}}

We now prove~\eqref{eq:thmB-rad} (which implies~\eqref{eq:thmB-1} and~\eqref{eq:thmB-orbit} immediately) by lifting the cap on~$G$ to $3k_\pi$ and extracting the extra valuations at both $+x \in \mu_p$ and $-x \in -\mu_p$ for every common miss~$x$.

\begin{proof}[Proof of Theorem~\ref{thm:B}(1)]
Assume $q > 5p$, and suppose for contradiction that
\begin{equation}
\label{eq:thmB1-contra}
p + 3b + 3b' + 18o + 6m_S^{\mathrm{rad}} \;>\; 10e + 10l\,,
\end{equation}
where $o := o_{g,2g}$ and $m_S := m_S^{\mathrm{rad}}(g, 2g)$. By Section~\ref{sec:cubic}, $u \not\equiv 0$ unconditionally and has homogeneous grade $\deg_{\mathrm{hom}}(u) = (e + 2l)/3 \ge 1$.

Now examine the distinct places of~$\PP^1$ dividing~$u$. For any miss $y = x^2 \in Z(V')$ at~$2g$ (with $x \in \mu_p$), the site $x$ at~$g$ and $x^2$ at~$2g$ share the same colour, say colour~$1$. Then $S_2(x) = S_3(x) = 0$ (since $S_j(X) = \pm R_j^{(2)}(X^2)$ and both $R_2^{(2)}, R_3^{(2)}$ vanish at a colour-$1$ miss of~$2g$), while $D_1^*(x) = D_1(-x) \ne 0$ because $-x \notin \mu_p$. By~\eqref{eq:u-def}, $u(x) = 0$, so $k_{+x} := v_{+x}(u) \ge 1$.
\begin{itemize}
\item \emph{Non-common miss of~$2g$ (count $b' - o$):} Here $x \notin Z(V)$, so $V_1(x) \ne 0$, while $M_1(Z) = R_2 R_2^* S_3 Z_3 - R_3 R_3^* S_2 Z_2$ vanishes at~$x$. Thus $v_{+x}(\widehat{M}_1) \ge 1$ and $v_{+x}(J) \ge 1$.
\item \emph{Common miss evaluated at $+x \in \mu_p$ (count~$o$):} Here $x \in Z(V_1)$, so $v_{+x}(V_1) = 1$, $v_{+x}(V_2) = v_{+x}(V_3) = 0$, and $v_{+x}(R_2), v_{+x}(R_3), v_{+x}(S_2), v_{+x}(S_3) \ge 1$. Therefore $v_{+x}(M_1) \ge 2$ (giving $v_{+x}(\widehat{M}_1) \ge 1$), $v_{+x}(\widehat{M}_2) \ge 1$, and $v_{+x}(\widehat{M}_3) \ge 1$, yielding $v_{+x}(J) \ge 3$.
\item \emph{Common miss evaluated at the negated root $-x \in -\mu_p$ (count~$o$):} Since $p$ is odd, $\mu_p \cap (-\mu_p) = \emptyset$, so $-x$ is distinct from every $+x' \in \mu_p$. At $-x$, we have $v_{-x}(V) = 0$, $v_{-x}(D_1^*) = v_{+x}(D_1) = 1$, and $v_{-x}(R_2^*), v_{-x}(R_3^*) \ge 1$, while $S_2, S_3$ are even so $v_{-x}(S_2), v_{-x}(S_3) \ge 1$. Thus the right-hand side $R_2^* S_3 D_3 - R_3^* S_2 D_2$ of~\eqref{eq:u-def} vanishes to order at least~$2$ at~$-x$, and dividing by~$D_1^*$ still leaves $k_{-x} = v_{-x}(u) \ge 2 - 1 = 1$. Meanwhile $v_{-x}(M_1) \ge 2$, $v_{-x}(M_2) \ge 1$, $v_{-x}(M_3) \ge 1$, and $v_{-x}(V) = 0$, so $v_{-x}(J) \ge 2 + 1 + 1 = 4$.
\item \emph{Places outside $Z(V'_+)$ dividing $\gcd(u, S_1 S_2 S_3)$ (count~$m_S$):} Because $V'_+(X) = V'(X^2)$ vanishes at both $+x$ and~$-x$ for every miss $x^2 \in Z(V')$, these $m_S$ places are disjoint from all $b' + o$ places counted above; in particular $(b' - o) + 2o + m_S = b' + o + m_S \le \deg_{\mathrm{hom}}(u) = (e + 2l)/3$. Let $\pi \nmid V'_+$ divide $\gcd(u, S_1)$ (without loss of generality). Since $P_1^{(2)} + P_2^{(2)} + P_3^{(2)} = 0$ and $P^{(2)}$ is primitive, $S_1, S_2, S_3$ are pairwise coprime off $Z(V'_+)$, so $S_2$ and $S_3$ are units at~$\pi$, and $\pi \nmid D_2 D_3$ (otherwise $\pi$ would lie in $\mu_p$ with $S_1$ and one of $D_2, D_3$ vanishing, forcing two components of $V'_+ P^{(2)}(X^2)$ to vanish at~$\pi$, hence $\pi \mid V'_+$). From~\eqref{eq:u-def} in the form $u D_2^* = R_3^* S_1 D_1 - R_1^* S_3 D_3$, we obtain $\pi \mid R_1^*$. Hence $\pi$ divides $M_2$ and $M_3$ coefficientwise. If $\pi \nmid V$, then $v_\pi(J) \ge 2$; if $\pi \mid V_1$ (the only possible colour of $V$ since $\pi \nmid D_2 D_3$), then $R_2, R_3$ vanish at~$\pi$, so $\pi \mid M_1$ as well, giving $v_\pi(J) = v_\pi(M_1) + v_\pi(M_2) + v_\pi(M_3) - 1 \ge 2$.
\end{itemize}

Set $g_\pi := \min(v_\pi(J), 3k_\pi)$ and $m_\pi := \max(0, k_\pi - g_\pi)$ for every $\pi \mid u$. Define the local surplus $s_\pi := 2g_\pi + m_\pi - k_\pi$. For every $k_\pi \ge 1$ and $v_0 \in \{0, 1, 2, 3, 4\}$, if $v_\pi(J) \ge v_0$, direct inspection of $v_\pi(J) < k_\pi$ versus $v_\pi(J) \ge k_\pi$ confirms $s_\pi \ge v_0$ (for $v_0 = 4$: at $k_\pi = 1$, $2 \cdot 3 - 1 = 5 \ge 4$; at $k_\pi = 2$, $8 - 2 = 6 \ge 4$; at $k_\pi = 3$, $8 - 3 = 5 \ge 4$; at $k_\pi \ge 4$, $s_\pi \ge 4$). Summing over all $\pi \mid u$ yields
\begin{align}
2c + \deg_{\mathrm{hom}}(U_{\mathrm{eff}})
&\;=\; \deg_{\mathrm{hom}}(u) + \sum_{\pi \mid u} s_\pi \notag \\
&\;\ge\; \frac{e + 2l}{3} + (b' - o) + o(3 + 4) + 2m_S \;=\; \frac{e + 2l}{3} + b' + 6o + 2m_S\,. \label{eq:thmB1-balance}
\end{align}
Moreover, at every $\pi \mid u$ we have $g_\pi + m_\pi \le 3k_\pi$, so $c + \deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \le 3\deg_{\mathrm{hom}}(u) = e + 2l$ and therefore
\begin{equation*}
H' - \deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \;=\; H - \bigl(c + \deg_{\mathrm{hom}}(U_{\mathrm{eff}})\bigr) \;\ge\; (2e + 2l - b) - (e + 2l) \;=\; e - b \;\ge\; \frac{e}{2} \;>\; 0\,.
\end{equation*}
Rewriting~\eqref{eq:thmB1-contra} via $3D = p + e - 3b$ and $H = 2e + 2l - b$ gives
\begin{equation}
\label{eq:thmB1-D-bound}
D \;>\; 2H - \left(\frac{e + 2l}{3} + b' + 6o + 2m_S\right) \;\ge\; 2H - \bigl(2c + \deg_{\mathrm{hom}}(U_{\mathrm{eff}})\bigr) \;=\; 2H' - \deg_{\mathrm{hom}}(U_{\mathrm{eff}})\,.
\end{equation}
In particular, $D > H' + (H' - \deg_{\mathrm{hom}}(U_{\mathrm{eff}})) > H'$.

It remains to verify $4e + 4l < \min(p, q - 4p)$ and $J(v_i) \not\equiv 0$ under~\eqref{eq:thmB1-contra}. Combining $b' + o + m_S \le (e + 2l)/3$ with $12o = 5o + 7o \le 5b + 7b'$, $2b \le e$, and $2b' \le l$, we have
\begin{align}
3b + 3b' + 18o + 6m_S
&\;\le\; 3b + 3b' + 12o + 6\left(\frac{e + 2l}{3} - b'\right) \;=\; 2e + 4l + 3b - 3b' + 12o \label{eq:thmB1-cone} \\
&\;\le\; 2e + 4l + 8b + 4b' \;\le\; 6(e + l)\,. \notag
\end{align}
Hence~\eqref{eq:thmB1-contra} yields $p > 10(e + l) - 6(e + l) = 4(e + l)$, so $4e + 4l < p$ and $4p + (4e + 4l) < 5p < q$.

Finally, to prove $J(v_i) \not\equiv 0$, count simple good sites of colour~$i$. Each colour has at least $n_i - b_i \ge (p - b) - 2D = D + 2b - e$ good sites, and a good site $x$ of colour~$i$ is non-simple (a multiple zero of~$P_i$) precisely when $\widetilde{R}_i(x) = 0$. Since $\deg \widetilde{R}_i = D - (n_i - b_i)$, there are at least $2(n_i - b_i) - D \ge D + 4b - 2e$ simple good sites of colour~$i$. At every simple good site $x$ of colour~$i$, we have $V(x) \ne 0$, $R_i(x) \ne 0$, and $R_j(x) R_k(x) \ne 0$ (since $P_j(x), P_k(x) \ne 0$), so $d(x) = 0$ if and only if $u(x) = 0$. Using~\eqref{eq:thmB1-cone} and $12o \le 9b + 3b'$, we obtain
\begin{align*}
3\left((D + 4b - 2e) - \frac{e + 2l}{3}\right)
&\;=\; p - 6e - 2l + 9b \\
&\;>\; \bigl(10e + 10l - (2e + 4l + 3b - 3b' + 12o)\bigr) - 6e - 2l + 9b \\
&\;=\; 2e + 4l + 6b + 3b' - 12o \;\ge\; 2e + 4l - 3b \;\ge\; \frac{1}{2}e + 4l \;>\; 0\,.
\end{align*}
Thus every label~$v_i$ admits a simple good site $x \in \mu_p$ with $d(x) \ne 0$. Differentiating~\eqref{eq:cubic-relation} at~$x$ gives $p J(P(x)) = 2 d(x) \theta C(P)(x) \ne 0$, proving $J(v_i) \not\equiv 0$ for $i = 1, 2, 3$.

All hypotheses of Lemma~\ref{lem:bootstrap} are now satisfied, so $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \le 2H' - D$, directly contradicting~\eqref{eq:thmB1-D-bound}. This proves~\eqref{eq:thmB-rad} and hence~\eqref{eq:thmB-1}. Summing $p + 3b_g + 3b_{2g} + 18o_{g,2g} \le 10(3r_g - p) + 10(3r_{2g} - p)$ over any doubling orbit~$O$ and dividing by~$3$ yields~\eqref{eq:thmB-orbit}.
\end{proof}

\section{Asymmetric backward jump via residual divisibility}
\label{sec:backward}

While Theorem~\ref{thm:B}(1) exploits the primes dividing~$u$, the three label evaluations $Q_2(X, v_i)$ carry independent divisibility information coming from the factors $\widetilde{R}_i R_i^*$. In this section we prove that $\widetilde{R}_i R_i^*$ divides $Q_2(X, v_i)$ homogeneously on~$\PP^1$ for every $i \in \{1, 2, 3\}$ without any unit-leading assumption on the linear forms~$\widehat{M}_j$, and deduce Theorem~\ref{thm:B}(2).

\begin{lemma}
\label{lem:q2-div}
Assume $D > H$, and let $Q_2(X, Z)$ be the unreduced binary quadratic of grade $2H - D$ obtained by applying Lemma~\ref{lem:bootstrap}(2) with $G = 1$, so that $N(X, Z) = C(Z)(P_2 Z_1 - P_1 Z_2) Q_2(X, Z)$. Then for each $i \in \{1, 2, 3\}$,
\begin{equation}
\label{eq:q2-div}
\widetilde{R}_i R_i^* \;\Big|\; Q_2(X, v_i)
\end{equation}
homogeneously on~$\PP^1$.
\end{lemma}

\begin{proof}
By $S_3$ label symmetry, take $i = 3$ and work in the Hessian-diagonal coordinates~\eqref{eq:hessian-coords} where $C(Y) = Y^3 - 1$ and $v_3 = (1, 1)$ (i.e., $Y = 1$). Set $t := Y - 1$ and fix a homogeneous prime~$\pi$ of~$\PP^1$. Write $m_r := v_\pi(\widetilde{R}_3) \ge 0$, $m_{rs} := v_\pi(R_3^*) \ge 0$, $a := m_r + m_{rs}$, $k_u := v_\pi(u) \ge 0$, and $d_3^{\mathrm{eff}} := v_\pi(D_3 / V_3) \in \{0, 1\}$. If $a = 0$, there is nothing to prove, so assume $a \ge 1$.

Recall $P_3 = R_3 D_3 / V = \widetilde{R}_3 (D_3 / V_3)$ (since $V_1 V_2$ cancels between $R_3$ and~$V$). Thus $v_\pi(P_3) = m_r + d_3^{\mathrm{eff}}$, where $d_3^{\mathrm{eff}} = 1$ occurs if and only if $\pi$ corresponds to a good site $x \in \mu_p \setminus Z(V)$ of colour~$3$ at~$g$. Moreover, since $N_3(X, v_3) = (P_2 - P_1) Q_2(X, v_3)$ and $P_2 - P_1$ is a nonzero scalar multiple of $P_3$ in the $(Z_1, Z_2)$ frame, proving~\eqref{eq:q2-div} at~$\pi$ is equivalent to showing
\begin{equation}
\label{eq:q2-need}
v_\pi\bigl(N_3(X, 1)\bigr) \;\ge\; v_\pi(P_3) + a \;=\; 2m_r + m_{rs} + d_3^{\mathrm{eff}}\,.
\end{equation}

We first note that the combination $(d_3^{\mathrm{eff}} = 1,\, m_r = 0,\, k_u = 0)$ cannot occur. Indeed, if $\pi$ is a good site $x \in \mu_p \setminus Z(V)$ of colour~$3$ with $R_3^*(x) = 0$ (forced by $m_r = 0$ and $a \ge 1$), then evaluating~\eqref{eq:u-def} in the form $u D_1^* = R_2^* S_3 D_3 - R_3^* S_2 D_2$ at~$x$ gives $D_3(x) = 0$, $R_3^*(x) = 0$, and $D_1^*(x) = D_1(-x) \ne 0$, forcing $u(x) = 0$ and hence $k_u \ge 1$.

Now write the three linear factors of $J = -\widehat{M}_1 \widehat{M}_2 \widehat{M}_3$ locally in $\mathcal{O}_\pi[t]$ ($t = Y - 1$). Because $\widehat{M}_1(v_3)$ and $\widehat{M}_2(v_3)$ are both multiples of $\widetilde{R}_3 R_3^*$ (explicitly, in $Z_1 + Z_2 + Z_3 = 0$, $M_1(v_3) = -R_3 R_3^* S_2 Z_2(v_3)$ and $M_2(v_3) = R_3 R_3^* S_1 Z_1(v_3)$, so dividing by $V_1$ and $V_2$ leaves $\widetilde{R}_3 R_3^*$), we may write without any unit-leading assumption
\begin{equation}
\label{eq:J-general-content}
J(X, 1 + t) \;=\; (a_1 t + b_1)(a_2 t + b_2)(c_0 + c_1 t)\,,
\end{equation}
with $a_1, a_2, c_0, c_1 \in \mathcal{O}_\pi$, $v_\pi(b_1), v_\pi(b_2) \ge a$, and $v_\pi(d) \ge s := 3k_u + m_r$ (since $d = u^3 V \widetilde{R}_1 \widetilde{R}_2 \widetilde{R}_3$). Expand $6 N_3(X, 1 + t) = T_0 + T_1 t + T_2 t^2 + T_3 t^3$ using~\eqref{eq:n3-n2} and~\eqref{eq:n1-n0} (with $G = 1$). Every monomial in~$T_k$ is a product of variables from $\{a_1, a_2, c_0, c_1\}$, from $\{b_1, b_2, \theta b_1, \theta b_2\}$ (total degree~$A$), and from $\{d, \theta d\}$ (total degree~$S$), with at most one factor differentiated by~$\theta$ (let $C_{\mathrm{sh}} \in \{0, -1\}$ be minus the number of differentiated factors; at a finite prime, differentiation drops valuation by at most~$1$, so each monomial has valuation at least $A a + S s + C_{\mathrm{sh}}$). Exact symbolic expansion of $T_0, T_1, T_2, T_3$ shows that the Pareto-minimal valuation triples $(A, S, C_{\mathrm{sh}})$ are:
\begin{align*}
T_0 &: \{(2, 0, 0),\; (2, 1, -1)\}\,, &
T_1 &: \{(0, 2, 0),\; (1, 1, -1),\; (2, 0, 0)\}\,, \\
T_2 &: \{(0, 0, 0),\; (0, 1, -1)\}\,, &
T_3 &: \{(0, 0, 0),\; (0, 1, -1)\}\,.
\end{align*}
Consider first a finite prime~$\pi$. We split into two exhaustive cases:
\begin{itemize}
\item \emph{Case~1: $d_3^{\mathrm{eff}} = 0$ or $m_{rs} \ge 1$.} If $s = 0$, then $m_r = k_u = 0$, so our exclusion above forces $d_3^{\mathrm{eff}} = 0$, whence $a = m_{rs} \ge 1$ and~\eqref{eq:q2-need} asks for $v_\pi(T_0) \ge a$. From the $T_0$ signatures, $v_\pi(T_0) \ge \min(2a, 2a - 1) = 2a - 1 \ge a$. If $s \ge 1$, then $v_\pi(T_0) \ge \min(2a, 2a + s - 1) = 2a = 2m_r + 2m_{rs} \ge 2m_r + m_{rs} + d_3^{\mathrm{eff}}$, proving~\eqref{eq:q2-need}.
\item \emph{Case~2: $d_3^{\mathrm{eff}} = 1$ and $m_{rs} = 0$.} Here $a = m_r \ge 1$, $s = 3k_u + m_r \ge m_r \ge 1$, and~\eqref{eq:q2-need} asks for $v_\pi(T_0) \ge 2m_r + 1$. Set $t_P := P_1/P_2 - 1$; since $v_\pi(P_3) = m_r + 1$ and $P_2$ is a unit at the colour-$3$ good site~$\pi$, we have $v_\pi(t_P) = m_r + 1$. Because $N_3(X, 1 + t_P) = 0$ identically, $T_0 = -t_P T_1 - t_P^2 T_2 - t_P^3 T_3$. Evaluating the Pareto-minimal signatures with $s \ge a = m_r \ge 1$ gives
\begin{align*}
v_\pi(t_P T_1) &\;\ge\; (m_r + 1) + \min(2s,\, a + s - 1,\, 2a) \;\ge\; 3m_r \;\ge\; 2m_r + 1\,, \\
v_\pi(t_P^2 T_2) &\;\ge\; 2(m_r + 1) + \min(0,\, s - 1) \;=\; 2m_r + 2 \;\ge\; 2m_r + 1\,, \\
v_\pi(t_P^3 T_3) &\;\ge\; 3(m_r + 1) + \min(0,\, s - 1) \;=\; 3m_r + 3 \;\ge\; 2m_r + 1\,.
\end{align*}
Hence $v_\pi(T_0) \ge 2m_r + 1$, proving~\eqref{eq:q2-need}.
\end{itemize}

Finally, at $\pi = \infty$, $V$ and $D_3$ are monic so $d_3^{\mathrm{eff}} = 0$, $R_3^*(X) = R_3(-X)$ has the same valuation as $\widetilde{R}_3$ so $m_{rs} = m_r$ and $a = 2m_r$, and $\theta = -w\,\mathrm{d}/\mathrm{d}w$ preserves valuation ($C_{\mathrm{sh}} = 0$). From the $T_0$ signatures, $v_\infty(T_0) \ge 2a = 4m_r \ge 3m_r = 2m_r + m_{rs}$, establishing~\eqref{eq:q2-need} at~$\infty$ as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(2)]
Assume $q > \frac{76}{17}p$, and suppose for contradiction that $p + b > 9e + 12l$. Since $2b \le e$ and $l \ge 1$, we have $p > \frac{17}{2}e + 12l > \frac{17}{2}(e + l)$, which gives $4e + 4l < \frac{8}{17}p < \min(p, q - 4p)$ (while $u \not\equiv 0$ of grade $(e + 2l)/3 \ge 1$ holds unconditionally by Section~\ref{sec:cubic}). Rewriting $p + b > 9e + 12l$ via $3D = p + e - 3b$ and $H = 2e + 2l - b$ yields
\begin{equation}
\label{eq:thmB2-2HD}
2H - D \;=\; 4e + 4l - 2b - \frac{p + e - 3b}{3} \;<\; \frac{2e - 2b}{3}\,.
\end{equation}
Since $D > 2H - \frac{2e - 2b}{3} = H + \frac{4e + 6l - b}{3} > H$, we have $D > H$. Moreover,
\begin{equation*}
3\left((D + 4b - 2e) - \frac{e + 2l}{3}\right) \;=\; p - 6e - 2l + 9b \;>\; 3e + 10l + 8b \;>\; 0\,,
\end{equation*}
so every label admits a simple good site avoiding $Z(u)$, proving $J(v_i) \not\equiv 0$ for $i = 1, 2, 3$.

Apply Lemma~\ref{lem:bootstrap} with the cap $g_\pi := \min(v_\pi(J), 2k_\pi)$ ($m_\pi := \max(0, k_\pi - g_\pi)$) for each $\pi \mid u$. We split on whether $U_{\mathrm{eff}}$ is constant:
\begin{itemize}
\item \emph{Subcase~1: $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) = 0$.} Then $m_\pi = 0$ at every $\pi \mid u$, so $v_\pi(J) \ge k_\pi$ and hence $g_\pi \ge k_\pi$ everywhere. Summing over $\pi \mid u$ gives $c = \sum_\pi g_\pi \ge \deg_{\mathrm{hom}}(u) = (e + 2l)/3$. By~\eqref{eq:thmB2-2HD},
\begin{equation*}
2H' - D \;=\; (2H - D) - 2c \;<\; \frac{2e - 2b}{3} - \frac{2e + 4l}{3} \;=\; -\frac{4l + 2b}{3} \;<\; 0\,,
\end{equation*}
contradicting Lemma~\ref{lem:bootstrap}(3) ($\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \le 2H' - D$).
\item \emph{Subcase~2: $\deg_{\mathrm{hom}}(U_{\mathrm{eff}}) \ge 1$.} Pick any prime $\pi \mid U_{\mathrm{eff}}$. By Lemma~\ref{lem:bootstrap}(3), in Hessian-diagonal coordinates $\pi \mid q_1'$ and $\pi^2 \mid q_0' q_2'$, with one of $q_0', q_2'$ a unit at~$\pi$ (say $v_\pi(q_0') = 0$ and $\pi^2 \mid q_2'$; the opposite case is symmetric). Evaluating $Q_2'(X, v_i) = \omega^{2i} q_0' + \omega^i q_1' + q_2'$ modulo~$\pi$ yields $\omega^{2i} q_0' \not\equiv 0 \pmod{\pi}$, so $Q_2'(X, v_i) \not\equiv 0$ for all $i \in \{1, 2, 3\}$. Since $Q_2 = G^2 Q_2'$, we have $Q_2(X, v_i) \not\equiv 0$ for all $i = 1, 2, 3$. By Lemma~\ref{lem:q2-div}, $\deg_{\mathrm{hom}}(\widetilde{R}_i R_i^*) \le \deg_{\mathrm{hom}}(Q_2) = 2H - D$ for each $i = 1, 2, 3$. Averaging over $i = 1, 2, 3$ gives
\begin{equation*}
2H - D \;\ge\; \frac{1}{3} \sum_{i=1}^3 \bigl((r - n_i - b + b_i) + (r - n_i)\bigr) \;=\; \frac{6r - 2p - 2b}{3} \;=\; \frac{2e - 2b}{3}\,,
\end{equation*}
contradicting~\eqref{eq:thmB2-2HD}.
\end{itemize}
Both subcases yield a contradiction, proving~\eqref{eq:thmB-2}.
\end{proof}

\section{The even polarization matrix and universal \texorpdfstring{$3m$}{3m}-vanishing}
\label{sec:even}

To surpass the forward rank floor $11p/30$ of Theorem~\ref{thm:B}(1) and reach~$3p/8$, we replace the complementary-minor cubic with an even traceless $2 \times 2$ polarization matrix~$N$ sending $P$ to~$v P^*$, and analyze the binary quadratic discriminant $\Disc(B_2)$ of its residual quadratic~$B_2$. Throughout Sections~\ref{sec:even} and~\ref{sec:square}, we assume $q > 5p$ and work in the Hessian-diagonal coordinates~\eqref{eq:hessian-coords} with $C(Z) = Z_1^3 - Z_2^3$ and reduced pair $P = (x, y)^t$ of grade~$D$.

\subsection{Construction of \texorpdfstring{$N$}{N}, sharpened miss bounds, and root pairing}

Using the linear target forms $Z_1, Z_2, Z_3$ of~\eqref{eq:hessian-coords} (normalized so $Z_1 Z_2 Z_3 = C(Z)$ and $P_i = Z_i(P)$) and the alternating determinant $[Z, W]_0 := Z_1 W_2 - Z_2 W_1$, define a symmetric bilinear form (hence a traceless $2 \times 2$ matrix $N_0$) by polarization:
\begin{equation}
\label{eq:N0-def}
[N_0 Z, W]_0 \;=\; \sum_{i=1}^3 L_i Z_i W_i\,, \qquad L_i \;:=\; \frac{S_i \prod_{j \ne i} R_j R_j^*}{V V^*}\,.
\end{equation}
The denominator $V V^*$ divides the numerator of each~$L_i$ because $V$ and $V^*$ have disjoint roots ($\mu_p \cap (-\mu_p) = \emptyset$) and at a miss of colour~$i$, both $R_j$ and $R_k$ vanish. Because the three squares $Z_1^2, Z_2^2, Z_3^2$ form a basis of binary quadratics, $N_0$ is nonzero and has the same content as $(L_1, L_2, L_3)$. Every $L_i$ is an even polynomial of homogeneous grade $h_0 = (4e + 2l - 6b)/3 = 2(2r + s - p - b)$, which is always even. Removing the greatest common homogeneous divisor of $(L_1, L_2, L_3)$ (which is star-stable and has even orders at~$0$ and~$\infty$) yields a primitive even traceless matrix
\begin{equation}
\label{eq:N-def}
N \;=\; \begin{pmatrix} a & B \\ c & -a \end{pmatrix}\,, \qquad N^* \;=\; N\,, \qquad h \;:=\; \deg_{\mathrm{hom}}(N) \;\le\; \frac{4e + 2l - 6b}{3}\,,
\end{equation}
of even grade~$h$. Evaluating~\eqref{eq:N0-def} at $(P, P^*)$ gives
\begin{equation*}
[N_0 P, P^*]_0 \;=\; \sum_{i=1}^3 \frac{S_i \prod_{j \ne i} R_j R_j^*}{V V^*} \cdot \frac{R_i D_i}{V} \cdot \frac{R_i^* D_i^*}{V^*} \;=\; \frac{R R^*}{(V V^*)^2} \sum_{i=1}^3 S_i D_i D_i^* \;=\; 0\,.
\end{equation*}
If $N P \equiv 0$, then any nonzero row of~$N$ annihilates~$P$, forcing $D \le h$ (which trivially satisfies every bound in Theorem~\ref{thm:A}). Otherwise, primitivity of~$P^*$ gives a nonzero homogeneous form $v$ of grade~$h$ such that
\begin{equation}
\label{eq:NP-vPstar}
N P \;=\; v P^*\,, \qquad N^2 \;=\; (a^2 + B c) I \;=\; v v^* I\,,
\end{equation}
where the second identity holds because $N$ is traceless and $N^2 P = N(v P^*) = v N^* P^* = v v^* P$. Set
\begin{equation}
\label{eq:W-def}
W \;:=\; \gcd\bigl(v, C(P)\bigr)\,, \qquad w \;:=\; \deg_{\mathrm{hom}}(W)\,,
\end{equation}
and let $w_{\mathrm{simp}}$ count the \emph{simple good sites} in~$W$, defined as points $x_0 \in (\mu_p \cap Z(W)) \setminus Z(U V)$ where $\nu_{x_0}(v) = \nu_{x_0}(W) = 1$.

\begin{lemma}
\label{lem:N-bounds}
Let $N$ be as in~\eqref{eq:N-def} and~\eqref{eq:NP-vPstar}, put $H := 3h + f$, $r_0 := \rho/\rho^* = (U V^*)/(U^* V)$, and $\delta := \frac{1}{3}(\theta \log \rho + p/2)$.
\begin{enumerate}
\item[(1)] The coincidence counts satisfy
\begin{equation}
\label{eq:w-bounds}
w \;\le\; b' + 3k_0 \qquad \text{and} \qquad w_{\mathrm{simp}} \;\le\; \min(w,\, b' + k_0)\,.
\end{equation}
\item[(2)] Set $J(Z) := -U V^* C(N Z)$ and $d := v^3 U^* V$ (both of grade~$H$). Then $(T - 1)J(P) = (T + 1)d C(P)$. If $D > H + k_0$, then with $F_J$ the unique $2 \times 2$ matrix satisfying $\nabla C(Z) \cdot F_J Z = 3 J(Z)$, we have
\begin{equation}
\label{eq:N-ode}
d\theta P \;=\; d\delta P + \frac{p}{6} F_J P\,, \qquad \text{equivalently} \qquad \theta P \;=\; \delta P - \frac{p}{6}\frac{r_0}{v^3} F P\,,
\end{equation}
where $F = \bigl(\begin{smallmatrix} a^3 - c^3 & 3(a^2 B + a c^2) \\ -3(a B^2 - c a^2) & -B^3 - a^3 \end{smallmatrix}\bigr)$ satisfies $\nabla C(Z) \cdot F Z = 3 C(N Z)$.
\item[(3)] Assume $D > H + 2k_0$, and set $Q := 4a^2 - v v^*$. If $a Q \not\equiv 0$, then $h \le 3w + 2k_0 + b$; if $a \equiv 0$, then $2h \le f$ (so $h \le 3w + 2k_0 + b$ still holds); and if $Q \equiv 0$, then
\begin{equation}
\label{eq:Q0-bound}
D \;\le\; \min\!\left(\frac{7}{2}h + \frac{22}{5}f,\; \frac{5}{2}h + \frac{44}{5}f\right)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Since $\deg U + \deg((T - 1)/V) = k_0 + (p - b) = 3D = \deg C(P)$, $(T - 1)/V$ is a unit at~$\infty$ and $\divz(C(P)) = \divz(U) + \sum_{x_0 \in \mu_p \setminus Z(V)} [x_0]$. Because $V \mid T - 1$, $V^* \mid T + 1$, and $q$ is odd, neither $V$ nor $V^*$ vanishes at any good site $x_0 \in \mu_p \setminus Z(V)$. At any good site $x_0 \in Z(W)$ outside $Z(U) \cup Z(U^*)$, $N(x_0)$ is a nonzero rank-$1$ traceless matrix annihilating the colour-$i$ label $P(x_0)$, so its symmetric form $[N Z, W]_0$ is proportional to $Z_i W_i$ at~$x_0$. Hence the other two primitive coefficients $L_j$ ($j \ne i$) vanish at~$x_0$. Since $R_j \mid U V^2$ and $R_j^* \mid U^* (V^*)^2$ are units at~$x_0$, both $S_j(x_0) = 0$, forcing $x_0^2 \in Z(V')$ because the reduced map $P^{(2)}$ cannot have two vanishing components. Since squaring is injective on~$\mu_p$, there are at most~$b'$ such sites. Charging at most $k_0 = \deg U$ degrees to $\divz(U)$, at most $k_0$ good sites to $Z(U)$, and at most $k_0$ good sites to $Z(U^*)$ proves $w \le b' + 3k_0$. Every simple good site lies in $\mu_p \setminus Z(U V)$, so it already avoids $Z(U)$ and either lies in $Z(U^*)$ (at most $k_0$ sites) or forces $x_0^2 \in Z(V')$ (at most $b'$ sites), proving $w_{\mathrm{simp}} \le \min(w, b' + k_0)$.

\emph{(2)} Evaluating $C(N P) = v^3 C(P^*) = -v^3 (U^*/V^*)(T + 1)$ gives $(T - 1)J(P) = (T + 1)d C(P)$. Differentiating~\eqref{eq:cubic-base} and substituting $2T/(T - 1) = 1 + J(P)/(d C(P))$ gives $\nabla C(P) \cdot (d\theta P - d\delta P - \frac{p}{6}F_J P) = 0$. Clearing the simple poles of~$\delta$ by multiplying by~$U$ produces a vector of grade at most $D + H + k_0 < 2D$ orthogonal to the coprime gradient $(3x^2, -3y^2)$ of degree~$2D$, so the vector vanishes identically, establishing~\eqref{eq:N-ode}.

\emph{(3)} At each geometric point $x_0 \in \PP^1$, put $m = \nu(v)$, $n = \nu(v^*)$, $A = \nu(a)$, $w_0 = \min(m, \nu(C(P)))$, and $j = \max(0, \nu(r_0) + \gamma)$, where $\gamma = 1$ on $\supp(UV) \setminus \{0, \infty\}$ and $\gamma = 0$ elsewhere (note $\theta$ adds no poles at $0, \infty$). Since $\supp(V) \cap \supp(V^*) = \emptyset$ and $V$ is squarefree: on $\supp(V) \setminus \supp(U)$ we have $\nu(r_0) + \gamma \le -1 + 1 = 0$, on $\supp(V) \cap \supp(U)$ we have $j \le \nu(U)$, on $\supp(V^*) \setminus \supp(U)$ we have $\gamma = 0$ so $j \le \nu(V^*)$, and elsewhere $j \le 2\nu(U) + \nu(V^*)$. Summing over~$\PP^1$ yields $\sum_{x_0} j \le 2k_0 + b$. By~\eqref{eq:N-ode}, $\nu(F P) \ge 3m - j$ at every point.

Suppose $a Q \not\equiv 0$. We verify the local pairing inequality
\begin{equation}
\label{eq:local-pairing}
2A + \nu(Q) + j + j^* + 3w_0 + 3w_0^* \;\ge\; 3(m + n)
\end{equation}
at every point with $m + n > 0$, where $^*$ denotes evaluation at~$-x_0$. Since $N$ is primitive and nilpotent in the residue field, one of $B, c$ is a unit; swapping $x \leftrightarrow y$ if needed (which preserves~\eqref{eq:N-ode}), locally divide $N, v, v^*$ by~$B$ so that $B = 1$ and $c = \tau - a^2$ with $\tau := v v^*$. Whenever $m > 0$, $x$ is a unit (otherwise $B(x_0) = 1$ and $N P \equiv 0$ would force $y(x_0) = 0$). Writing $y/x = z - a$ with $z := v x^*/x$ ($\nu(z) \ge m$, with equality if $n > 0$) in the second row of $F P$ gives
\begin{equation}
\label{eq:second-row-FP}
\nu\bigl((1 + a^3)(2a + z) - 3a^2\tau\bigr) \;\ge\; 3m - j\,.
\end{equation}
If $A = 0$, then $w_0 = \min(m, \nu(1 + a^3))$, so either $w_0 = m$ or~\eqref{eq:second-row-FP} gives $j \ge 3m - w_0$; adding the opposite estimate proves~\eqref{eq:local-pairing}. If $0 < A < m$, then~\eqref{eq:second-row-FP} gives $j \ge 3m - A$; if also $A < n$ the opposite estimate finishes~\eqref{eq:local-pairing}, while if $A \ge n$ then $A + \min(2A, m + n) \ge 3n$ gives $2A + \nu(Q) + j \ge 3(m + n)$. Swapping $x_0$ and~$-x_0$ covers all cases with $A < \max(m, n)$. Finally, if $A \ge \max(m, n)$, then $\nu(Q) \ge m + n$; if $\min(m, n) = 0$ then $2A + \nu(Q) \ge 3(m + n)$; if $A > \min(m, n) > 0$, then~\eqref{eq:second-row-FP} on the smaller side gives $j + j^* \ge 2\min(m, n)$; and if $m = n = A > 0$, then~\eqref{eq:second-row-FP} and its opposite give $\nu(2a + z) \ge 3m - j$ and $\nu(2a + z^*) \ge 3m - j^*$, so $z z^* = v v^*$ implies $\nu(Q) = \nu(4a^2 - z z^*) \ge 4m - \max(j, j^*)$, proving~\eqref{eq:local-pairing} in all cases. Summing~\eqref{eq:local-pairing} over~$\PP^1$ (using grades $2h$ for~$a^2$, $2h$ for~$Q$, and $2h$ for~$v v^*$) gives $4h + 2\sum j + 6w \ge 6h$, i.e., $h \le 3w + \sum j \le 3w + 2k_0 + b$.

If $a \equiv 0$, then $F = \operatorname{diag}(-c^3, -B^3)$ is diagonal. Because $N$ is primitive, at each root $x_0$ of~$v$ (of multiplicity $m \ge 1$) one of $B, c$ is a unit, so~\eqref{eq:N-ode} gives $\theta \log x = \delta + \frac{p}{6} r_0 c^3 / v^3$ and $\theta \log y = \delta + \frac{p}{6} r_0 B^3 / v^3$ (note $x, y \not\equiv 0$ since $D \ge 1$). Because both logarithmic derivatives and $\delta$ have at worst simple poles at~$x_0$, taking the unit side among $B, c$ forces $3m \le \nu(r_0) + 1 \le \nu(U) + \nu(V^*) + 1$. Since $3m \ge 3$, we cannot have $\nu(U) + \nu(V^*) \le 1$ (ruling out points outside $Z(U) \cup Z(V^*)$, points in $Z(V^*) \setminus Z(U)$, and simple zeros of~$U$ outside $Z(V^*)$). At every root $x_0$ of~$v$, we therefore have $\nu(U) + \nu(V^*) \ge 2$, whence $3m \le \nu(U) + \nu(V^*) + 1 \le \frac{3}{2}(\nu(U) + \nu(V^*))$. Summing over~$\PP^1$ gives $3h \le \frac{3}{2}(k_0 + b) = \frac{3}{2}f$, that is, $2h \le f$, which implies $h \le 3w + 2k_0 + b$.

Finally, suppose $Q = 4a^2 - v v^* \equiv 0$. If $h = 0$, then $h \le 3w + 2k_0 + b$ holds trivially (and in fact $D \le 2f$ follows from $R \ge 0$ in Lemma~\ref{lem:B2-nonzero} below), so assume $h > 0$. From $B c = 3a^2$ and primitivity of~$N$, adjusting constants over~$k$ yields coprime forms $\beta, \eta$ of grade~$h/2$ such that $B = \beta^2$, $c = 3\eta^2$, and $a = \beta\eta$. Since $a$ is even, $\beta$ and $\eta$ share the same parity under the star involution. Set $z := a/v$, so $z z^* = 1/4$. At any pole $x_0$ of~$z$, $4a^2 = v v^*$ gives $2A = m + n$, so $m > n$, $A = (m + n)/2 < m$, and the pole order of~$z$ is $m - A = (m - n)/2$. Applying~\eqref{eq:second-row-FP} (after swapping $x \leftrightarrow y$ if $c$ rather than $B$ is a unit) gives $j \ge 3m - A = \frac{5m - n}{2} \ge \frac{5}{2}(m - n) = 5(m - A)$. Summing over all poles of~$z$ yields $\operatorname{ht}(z) \le \frac{1}{5}\sum j \le \frac{1}{5}(2k_0 + b) \le \frac{2}{5}f$, where $\operatorname{ht}(\phi)$ denotes the degree of a rational function $\phi \colon \PP^1 \to \PP^1$. Thus $t_0 := r_0 z^3$ satisfies $t_0 t_0^* = 1/64$ and $t := \operatorname{ht}(t_0) \le \operatorname{ht}(r_0) + 3\operatorname{ht}(z) \le f + \frac{6}{5}f = \frac{11}{5}f$.

Put $U_0 := (x/\beta, y/\eta)^t$, $K_0 := (\beta/\eta)^3$ (nonconstant since $h > 0$), and $M := \bigl(\begin{smallmatrix} 1 & 1 \\ 3 & -1 \end{smallmatrix}\bigr)$. Then $U_0^* = \pm z M U_0$ and~\eqref{eq:N-ode} rewrites as $\theta U_0 = L U_0$, where
\begin{equation*}
L \;=\; \delta I - \operatorname{diag}(\theta \log \beta,\, \theta \log \eta) - \frac{p}{6} t_0 \begin{pmatrix} 1 - 27/K_0 & 3 + 27/K_0 \\ 9 - 3 K_0 & -1 - K_0 \end{pmatrix}\,.
\end{equation*}
Changing to the constant basis $(1, 1)^t, (1, -3)^t$ diagonalizes $M$ to $2 E$ with $E := \operatorname{diag}(1, -1)$ and transforms the rightmost matrix into
\begin{equation}
\label{eq:F0-matrix}
F_0 \;=\; \begin{pmatrix} 5 - K_0 & -3(K_0 + 27)/K_0 \\ K_0 - 1 & -5 - 27/K_0 \end{pmatrix}\,.
\end{equation}
Denoting the changed-basis objects by tildes and differentiating $\widetilde{U}_0^* = \pm 2 z E \widetilde{U}_0$ gives $G \widetilde{U}_0 = 0$ with $G := \widetilde{L} - E \widetilde{L}^* E + (\theta \log z) I$. We claim $G \not\equiv 0$. Indeed, if $G \equiv 0$, subtracting its two diagonal entries would give $(t_0 - t_0^*)(10 - K_0 + 27/K_0) = 0$; since $K_0$ is nonconstant, this forces $t_0 = t_0^*$. Because conjugating $\operatorname{diag}(u, v)$ by the basis change produces off-diagonal entries $\frac{3}{4}(u - v)$ and $\frac{1}{4}(u - v)$ in the fixed ratio $3 : 1$, the two off-diagonal entries of~$G \equiv 0$ (whose $F_0$-parts are proportional to $(t_0 + t_0^*) = 2 t_0 \ne 0$) would force the off-diagonal entries of~$F_0$ to have ratio $3 : 1$, contradicting~\eqref{eq:F0-matrix}.

Using $\delta - \delta^* + \theta \log z = \frac{1}{3}\theta \log t_0$ and $t_0^* = 1/(64 t_0)$, the product of the numerator and denominator of~$t_0$ (of grade $2t$) clears all scalar terms in~$G$, while $\beta^3 \eta^3$ (of grade $3h$) clears $K_0$, $1/K_0$, $\theta \log \beta$, and $\theta \log \eta$. Any nonzero row of~$G$ therefore bounds $\operatorname{ht}(U_0) \le 3h + 2t$, and returning from $U_0$ to $P = (\beta U_{0,1}, \eta U_{0,2})^t$ adds at most~$h/2$, giving $D \le \frac{7}{2}h + 2t \le \frac{7}{2}h + \frac{22}{5}f$.

For the second bound in~\eqref{eq:Q0-bound}, put $u_0 := t_0 + t_0^*$ and $d_1 := t_0 - t_0^*$. Up to the common scalar $-p/6$, the column multiplying $K_0$ in the first entry of each row of~$G$ is $(-d_1, u_0)^t$, while the column multiplying $1/K_0$ in the second entry is $(-81 u_0, -27 d_1)^t$. Hence $(u_0, d_1) G$ eliminates $K_0$ (allowing denominator $\beta^3 \eta$ of grade $2h$) and $(d_1, -3 u_0) G$ eliminates $1/K_0$ (allowing denominator $\beta \eta^3$ of grade $2h$). At least one of these two combinations is nonzero because $\det \bigl(\begin{smallmatrix} u_0 & d_1 \\ d_1 & -3 u_0 \end{smallmatrix}\bigr) = -(3 u_0^2 + d_1^2) = -4(t_0^2 + t_0 t_0^* + (t_0^*)^2) \not\equiv 0$ (vanishing would force $t_0$ constant by $t_0 t_0^* = 1/64$, hence $t_0 = t_0^*$ and $12 t_0^2 = 0$, impossible since $q > 3$). Clearing the quadratic scalar terms in $(u_0, d_1) G$ or $(d_1, -3 u_0) G$ costs at most $4t$, giving $\operatorname{ht}(U_0) \le 2h + 4t$ and $D \le \frac{5}{2}h + 4t \le \frac{5}{2}h + \frac{44}{5}f$. This proves~\eqref{eq:Q0-bound}.
\end{proof}

\subsection{The residual quadratic \texorpdfstring{$B_2$}{B2} and universal \texorpdfstring{$3m$}{3m}-vanishing}

From~\eqref{eq:N-ode}, we now cancel $W = \gcd(v, C(P))$ from $(J, d)$ and construct the residual binary quadratic~$B_2(Z)$. First, note that $W$ divides $C(N Z)$ coefficientwise: modulo any prime power $\pi^u \mid W$ ($1 \le u \le m$), $N P \equiv 0 \pmod{\pi^u}$ and $\operatorname{tr}(N) = 0$ imply that in any unimodular basis $\{P, P'\}$ of $\mathcal{O}_\pi^2$ we have $N P' \equiv \gamma P \pmod{\pi^u}$, so $N(s P + t P') \equiv t \gamma P \pmod{\pi^u}$ and $C(N Z) \equiv t^3 \gamma^3 C(P) \equiv 0 \pmod{\pi^u}$. Thus dividing $J$ and $d$ by~$W$ yields homogeneous forms of grade $H' := H - w$, which we continue to denote by $J = -U V^* C(N Z)/W$ and $d = v^3 U^* V / W$.

\begin{lemma}
\label{lem:B2-nonzero}
Assume $D > H + 2k_0$ and $p > 4H$. Define the binary cubic $E(Z)$ of homogeneous grade~$2H'$ by
\begin{equation}
\label{eq:E-def}
E(Z) \;:=\; d\,\theta J(Z) - J(Z)\,\theta d + \frac{p}{6}\,\nabla J(Z) \cdot F_J Z - \frac{p}{2}\, d^2 C(Z)\,,
\end{equation}
and set $\ell(Z) := y Z_1 - x Z_2$. Then:
\begin{enumerate}
\item[(1)] The cubic $E(Z)$ is nonzero and divisible by $\ell(Z)$, yielding a nonzero binary quadratic $B_2(Z) = c_0 Z_1^2 + c_1 Z_1 Z_2 + c_2 Z_2^2$ of homogeneous grade
\begin{equation}
\label{eq:R-def}
R \;:=\; 2H' - D \;=\; 6h + 2f - 2w - D \;\ge\; 0
\end{equation}
satisfying $E(Z) = \ell(Z) B_2(Z)$. Moreover, for any scalar function $f_0$, the operator~\eqref{eq:E-def} obeys the exact scaling law $E(f_0 J, f_0 d) = f_0^2 E(J, d)$.
\item[(2)] At every geometric point $x_0 \in \PP^1$ with $m := \nu_{x_0}(v) \ge 1$, partial coincidences $1 \le u \le m - 1$ (where $u := \nu_{x_0}(W)$) cannot occur. Thus $u \in \{0, m\}$ at every root of~$v$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Differentiating $J(P) = d\rho(T + 1)$ along~$\theta$, substituting~\eqref{eq:N-ode} for $d\theta P$, and combining $3\delta = \theta \log \rho + p/2$ with $\theta(T + 1) = p T$ gives $E(P) = 0$ identically. If $E \equiv 0$, then in $Y = Z_1 / Z_2$ the linear projective velocity $p F_J Z / (6d)$ yields a binary quadratic $E_{\mathrm{vel}}(Z) = \frac{p}{6}[Z, F_J Z]$ of grade~$H'$ such that $\mathcal{D} = \theta + (E_{\mathrm{vel}}(Y, 1)/d)\partial_Y$ satisfies $\mathcal{D} L = \frac{p}{2}(1 - L^2)$ on $L = J/(d C)$, i.e., $\mathcal{D}\Phi = p\Phi$ on $\Phi = (L + 1)/(L - 1)$. Each colour~$i$ has at least $D - 2k_0 > H \ge H'$ simple good sites (as in the proof of Theorem~\ref{thm:B}(1)), at which $p J(P) = 2d\theta C(P)$ shows $J(v_i) \not\equiv 0$ (since $d$ has grade~$H' < D - 2k_0$). Moreover, $\deg_X \Delta_{\mathrm{prim}} \le 4H' \le 4H < p < q - 4p$ since $q > 5p$. Proposition~\ref{prop:ramification} therefore yields a contradiction. Hence $E \not\equiv 0$, and primitive linear division by $\ell(Z) = y Z_1 - x Z_2$ produces a nonzero binary quadratic $B_2$ of grade $R = 2H' - D \ge 0$. For the scaling identity, substituting $(f_0 J, f_0 d)$ into~\eqref{eq:E-def} cancels $(f_0 d)(\theta f_0) J - (f_0 J)(\theta f_0) d = 0$ identically, leaving $f_0^2 E(J, d)$.

\emph{(2)} Suppose for contradiction that $1 \le u < m$ at some point $x_0 \in \PP^1$. Since $\nu(C(P)) = u \ge 1$, both $x$ and $y$ are units; after a constant cube-root rotation of coordinates we may scale locally so that $x = 1$ and $y = 1 + y_u \pi^u + O(\pi^{u + 1})$ with $y_u \ne 0$ (as $q > 3$). Because $N(x_0)$ is primitive, traceless, and annihilates $(1, 1)^t$, we have $B(x_0) \ne 0$; scaling locally sets $B = -1$, so $N P = v P^*$ yields $a = y + v x^* \equiv 1 + y_u \pi^u \pmod{\pi^{u + 1}}$ and $c = a y + v y^* \equiv 1 + 2 y_u \pi^u \pmod{\pi^{u + 1}}$. Direct expansion of $C(N Z) = ((a Z_1 - Z_2)^3 - (c Z_1 - a Z_2)^3)$ modulo~$\pi^{u + 1}$ gives $C(N Z) \equiv -3 y_u \pi^u (Z_1 - Z_2)^3 \pmod{\pi^{u + 1}}$, whose matrix $F_{C(NZ)/\pi^u}$ evaluates at $P(x_0) = (1, 1)^t$ to $(6 y_u, 6 y_u)^t \ne (0, 0)^t$. Multiplying by $-U V^*$ gives $\nu(F_J P) = \nu(U) + \nu(V^*)$. Because $V C(P) = U(T - 1)$ with $V \mid T - 1$ squarefree, $V^* \mid T + 1$ squarefree, and $T - 1, V, V^*$ units at~$\infty$, we have $\nu(U) \le u$ and $\nu(V^*) \le 1$, so $\nu(F_J P) \le u + 1$. On the other hand, $d = v^3 U^* V / W$ has $\nu(d) \ge 3m - u$ and $\delta$ has at worst a simple pole, so~\eqref{eq:N-ode} forces $\nu(F_J P) = \nu(d\theta P - d\delta P) \ge 3m - u - 1$. Hence $u + 1 \ge 3m - u - 1$, i.e., $2u + 2 \ge 3m$, which is impossible because $2u + 2 \le 2(m - 1) + 2 = 2m < 3m$ for every $m \ge 2$.
\end{proof}

We now establish the universal $3m$-vanishing lower bound on $\Disc(B_2) = c_1^2 - 4 c_0 c_2$ at every root of~$v$ across both regimes $u = 0$ and $u = m$.

\begin{proposition}
\label{prop:3m-vanishing}
Assume $D > H + 2k_0$ and $p > 4H$. At every geometric point $x_0 \in \PP^1$ with $m := \nu_{x_0}(v) \ge 1$ and $u := \nu_{x_0}(W) \in \{0, m\}$,
\begin{equation}
\label{eq:3m-vanishing}
\nu_{x_0}\bigl(\Disc(B_2)\bigr) \;\ge\; 3m - \mathbf{1}_{x_0 \text{ is a simple good site}}\,.
\end{equation}
More precisely, at every $u = 0$ root (with $q_0 := \nu_{x_0}(U V^*) = \nu_{x_0}(V^*) \in \{0, 1\}$, normalized so $x = 1$, $y(x_0) = 0$, $B = 1$, and $U_0 := U V^*$):
\begin{align}
c_2 &\;=\; \frac{p}{2} U_0^2 + O(\pi^{3m + q_0 - 1})\,, \qquad
c_0 \;=\; \frac{p}{2} U_0^2 a^2 + O(\pi^{3m + 2q_0})\,, \notag \\
c_1 &\;=\; p U_0^2 a + O\bigl(\pi^{\min(3m + 2q_0,\, 4m + q_0 - 1)}\bigr)\,. \label{eq:local-square-cong}
\end{align}
\end{proposition}

\begin{proof}
We examine all four exhaustive cases of $u \in \{0, m\}$. Throughout, at $x_0 = \infty$ the homogeneous frame terms in $d\theta J - J\theta d$ cancel identically because $J$ and $d$ share the same grade~$H'$, and $\theta = -w\,\mathrm{d}/\mathrm{d}w$ does not decrease valuation at $0$ or~$\infty$.

\emph{Case~A: $u = 0$, $m \ge 1$.} Here $C(P)$ is a unit at~$x_0$, so $V C(P) = U(T - 1)$ forces $\nu(U) = 0$ and $q_0 := \nu(U V^*) = \nu(V^*) \in \{0, 1\}$. We first show that $x$ and $y$ cannot both be units. Indeed, in a unimodular basis $\{P, P'\}$ with second coordinate $\ell(Z)$, writing $N Z = s v P^* + t N P'$ and $N P' \equiv \gamma P \pmod{\pi^m}$ ($\gamma \in \mathcal{O}_\pi^\times$) yields $C(N Z) \equiv \gamma^3 C(P)\ell(Z)^3 \pmod{\pi^m}$. Multiplying by $-U V^*$ (of valuation~$q_0$) gives $J \equiv \lambda \ell^3 \pmod{\pi^{m + q_0}}$ with $\nu(\lambda) = q_0 < m + q_0$, whence $F_J P \equiv -2\lambda(x y^3, x^3 y)^t \pmod{\pi^{m + q_0}}$. Meanwhile $d = v^3 U^* V$ and $d\delta = \frac{1}{3}v^3 U^*(V\theta U - U\theta V + \frac{p}{2}U V)$ both have valuation at least~$3m$ (even at a miss $x_0 \in Z(V)$), so~\eqref{eq:N-ode} forces $\nu(F_J P) \ge 3m \ge m + q_0$. Thus $x y \equiv 0 \pmod{\pi}$.

Without loss of generality, assume $x = 1$ and $y(x_0) = 0$ (the case $y = 1$, $x(x_0) = 0$ is identical upon swapping coordinates $Z_1 \leftrightarrow Z_2$, which replaces $B \leftrightarrow c$, $a \leftrightarrow -a$, and $c_0 \leftrightarrow c_2$). Since $N(x_0) P(x_0) = (a(x_0), c(x_0))^t = 0$ and $N$ is primitive, $B(x_0) \ne 0$; locally scaling $N, v, v^*$ by $1/B$ sets $B = 1$, $a = v x^* - y$, and $c = a y + v y^*$. Expanding $J = -U_0((a Z_1 + Z_2)^3 - (c Z_1 - a Z_2)^3) = j_0 Z_1^3 + j_1 Z_1^2 Z_2 + j_2 Z_1 Z_2^2 + j_3 Z_2^3$ gives
\begin{equation*}
j_0 = -U_0(a^3 - c^3)\,, \quad j_1 = -3U_0(a^2 + c^2 a)\,, \quad j_2 = -3U_0(a - c a^2)\,, \quad j_3 = -U_0(1 + a^3)\,.
\end{equation*}
The second component of~\eqref{eq:N-ode} reads $\frac{p}{6}U_0(3a + y - 3c a^2 + a^3 y) = d\theta y - d\delta y$, whose right-hand side has valuation at least~$3m$, so $\nu(3a + y - 3c a^2 + a^3 y) \ge 3m - q_0 \ge 2m$. Because $\nu(y), \nu(a), \nu(c) \ge 1$, setting $m_0 := \min(\nu(a), \nu(y)) \ge 1$ gives $\nu(-3c a^2 + a^3 y) \ge 2m_0 + 1 > m_0$. If $m_0 < m$, then $a + y = v x^* = O(\pi^m)$ would force $\nu(a) = \nu(y) = m_0$ and $\nu(3a + y) = \nu(2a + v x^*) = m_0 < 2m$ (as $q > 2$), contradicting $\nu(3a + y - 3c a^2 + a^3 y) \ge 2m$. Hence $\nu(a), \nu(y) \ge m$ and $\nu(c) = \nu(a y + v y^*) \ge m$. Because $y = O(\pi^m)$ now implies $\nu(d\theta y - d\delta y) \ge 4m - 1$ and $\nu(a^3 y) \ge 4m$, we obtain the sharper relation
\begin{equation}
\label{eq:y-3a-sharp}
y \;=\; -3a + 3c a^2 + O(\pi^{4m - 1 - q_0})\,.
\end{equation}
Hence $j_0 = O(\pi^{3m + q_0})$, $j_1 = -3U_0 a^2 + O(\pi^{3m + q_0})$, $j_2 = -3U_0 a + 3U_0 c a^2 + O(\pi^{4m + q_0})$, and $j_3 = -U_0 + O(\pi^{3m + q_0})$. Writing $E(Z) = e_0 Z_1^3 + e_1 Z_1^2 Z_2 + e_2 Z_1 Z_2^2 + e_3 Z_2^3$, we inspect all four pieces of~\eqref{eq:E-def}: $d\theta J - J\theta d$ contributes $O(\pi^{5m + q_0 - 1})$ to $e_1$, $O(\pi^{4m + q_0 - 1})$ to $e_2$, and $O(\pi^{3m + q_0 - 1})$ to $e_3$; $-\frac{p}{2}d^2 C(Z)$ contributes $O(\pi^{6m})$ to $e_0, e_3$; and $\frac{p}{6}\nabla J \cdot F_J Z$ yields
\begin{align*}
e_3 &\;=\; \frac{p}{6}(j_1 j_2 - 3j_3^2) + O(\pi^{3m + q_0 - 1}) \;=\; -\frac{p}{2} U_0^2 + O(\pi^{3m + q_0 - 1})\,, \\
e_2 &\;=\; \frac{p}{6}(j_0 j_2 + 2j_1^2 - 5j_2 j_3) + O(\pi^{4m + q_0 - 1}) \;=\; -\frac{5}{2}p U_0^2 a + O(\pi^{\min(3m + 2q_0,\, 4m + q_0 - 1)})\,, \\
e_1 &\;=\; \frac{p}{6}(5j_0 j_1 - j_1 j_3 - 2j_2^2) + O(\pi^{5m + q_0 - 1}) \;=\; -\frac{7}{2}p U_0^2 a^2 + O(\pi^{3m + 2q_0})\,.
\end{align*}
Dividing $E(Z)$ by $\ell(Z) = y Z_1 - Z_2$ gives $c_2 = -e_3$, $c_1 = -e_2 + y c_2$, and $c_0 = -e_1 + y c_1$. Substituting~\eqref{eq:y-3a-sharp} immediately establishes~\eqref{eq:local-square-cong}. Consequently,
\begin{equation*}
\Disc(B_2) \;=\; c_1^2 - 4 c_0 c_2 \;=\; O\bigl(\pi^{\min(3m + 4q_0,\; 4m + 3q_0 - 1,\; 5m + 3q_0 - 1)}\bigr)\,,
\end{equation*}
whose exponent is at least $3m$ for every $m \ge 1$ and $q_0 \in \{0, 1\}$.

\emph{Case~B: $u = m \ge 1$, and either $x_0$ is not a good site (non-site, miss $x_0 \in Z(V)$, or $x_0 = \infty$) or $x_0$ is a good site with $\nu(U) \ge m$.} From $V C(P) = U(T - 1)$, every non-site or miss with $u = m$ automatically satisfies $\nu(U) = \nu(C(P)) \ge m$. Hence in all instances of Case~B we have $\nu(U) \ge m$, so $\nu(J) \ge m$ and $\nu(d) \ge 3m - m = 2m$. Every term of~\eqref{eq:E-def} therefore has valuation at least $\min(2m + (m - 1),\, m + (2m - 1),\, 2m,\, 4m) = 2m$, giving $\nu(B_2) \ge 2m$ and $\nu(\Disc(B_2)) \ge 4m > 3m$.

\emph{Case~C: $u = m \ge 2$, and $x_0 \in \mu_p \setminus Z(V)$ is a good site with $\nu(U) < m$.} Since $\nu(T - 1) = 1$, $\nu(V) = 0$, and $\nu(C(P)) \ge m$, we must have $\nu_U := \nu(U) = m - 1 \ge 1$. Moreover, $\nu(V^*) = 0$ and $\nu(d) \ge 2m$. Write $J = \pi^{\nu_U}\widetilde{J}$ where $\widetilde{J} = -(U/\pi^{\nu_U}) V^* C(N Z)/W$ satisfies $\widetilde{J} = \ell^2 M + \pi^m K_3$ for a local linear form $M(Z)$ and binary cubic $K_3(Z)$ (from $C(N(s P + t P')) = t^3 C(N P') + s t^2 v \nabla C(N P') \cdot P^* + O(\pi^{2m})$, where $C(N P') \equiv \gamma^3 C(P) \equiv 0 \pmod{\pi^m}$). By~\eqref{eq:N-ode}, $\nu(F_J P) = \nu(d\theta P - d\delta P) \ge 2m - 1 = \nu_U + m$, so $F_{\widetilde{J}} P \equiv 0 \pmod{\pi^m}$. Writing $F_{\widetilde{J}} Z \equiv \ell(Z) U_1 \pmod{\pi^m}$ gives $\nabla C(Z) \cdot U_1 \equiv 3\ell(Z) M(Z) \pmod{\pi^m}$. At $Z = P$, since $C(P) \equiv 0 \pmod{\pi^m}$, both $x$ and $y$ are units and the unimodular vector $\nabla C(P) = (3x^2, -3y^2)$ annihilates $P$ modulo~$\pi^m$, forcing $U_1 \equiv \kappa P \pmod{\pi^m}$ for some $\kappa \in \mathcal{O}_\pi$. Because $\nabla(\ell^2 M) \cdot P = \ell^2 M(P)$, we obtain $\frac{p}{6}\nabla J \cdot F_J Z \equiv \pi^{2\nu_U}\mu \ell(Z)^3 \pmod{\pi^{2\nu_U + m}}$ where $\mu := \frac{p}{6}\kappa M(P)$. Meanwhile, $d\theta J$, $J\theta d$, and $d^2 C$ all have valuation at least $3m - 2 = 2\nu_U + m$. Dividing~\eqref{eq:E-def} by~$\ell(Z)$ therefore yields
\begin{equation}
\label{eq:CaseC-B2}
B_2(Z) \;=\; \pi^{2\nu_U}\bigl(\mu\,\ell(Z)^2 + \pi^m Q(Z)\bigr)
\end{equation}
for a binary quadratic $Q(Z)$ over~$\mathcal{O}_\pi$. Choose the unimodular basis $(\ell, \tilde\ell)$ over~$\mathcal{O}_\pi$ with $\tilde\ell(Z) = Z_1 / x$, so $\ell(P) = 0$ and $\tilde\ell(P) = 1$. Writing $\pi^{2\nu_U + m} Q = \gamma_0 \ell^2 + \gamma_1 \ell\tilde\ell + \gamma_2 \tilde\ell^2$ gives $\gamma_2 = B_2(P)$ and exact $\mathrm{SL}_2$-invariance of the discriminant yields
\begin{equation}
\label{eq:CaseC-disc}
\Disc(B_2) \;=\; \gamma_1^2 - 4(\pi^{2\nu_U}\mu + \gamma_0)\gamma_2 \;=\; -4\mu \pi^{2\nu_U} B_2(P) + \pi^{4\nu_U + 2m}\Disc(Q)\,.
\end{equation}
Differentiating $E = \ell B_2$ at $Z = P$ gives $\nabla E(P) = B_2(P)(y, -x)$, so $\nu(B_2(P)) = \nu(\nabla E(P))$. Differentiating~\eqref{eq:E-def} at $Z = P$ yields the five terms
\begin{equation*}
\nabla E(P) \;=\; d\,\nabla(\theta J)(P) - (\theta d)\,\nabla J(P) + \frac{p}{6}(\Hess J)(P)\,F_J P + \frac{p}{6} F_J^t\,\nabla J(P) - \frac{p}{2} d^2 \nabla C(P)\,.
\end{equation*}
Using $\nu(d) \ge 2m$, $\nu(\theta d) \ge 2m - 1$, $\nu(\theta J) \ge \nu_U - 1 = m - 2$, $\nu(F_J) \ge \nu_U = m - 1$, $\nu(F_J P) \ge 2m - 1$, and $\nabla J(P) = \pi^{\nu_U + m}\nabla K_3(P)$ (since $\ell(P) = 0$, giving $\nu(\nabla J(P)) \ge 2m - 1$), all five terms have valuation at least $3m - 2$. Thus $\nu(B_2(P)) \ge 3m - 2$, and~\eqref{eq:CaseC-disc} gives
\begin{equation*}
\nu\bigl(\Disc(B_2)\bigr) \;\ge\; \min\bigl(2\nu_U + (3m - 2),\; 4\nu_U + 2m\bigr) \;=\; \min(5m - 4,\, 6m - 4) \;=\; 5m - 4 \;\ge\; 3m
\end{equation*}
for every $m \ge 2$.

\emph{Case~D: $u = m = 1$, and $x_0 \in \mu_p \setminus Z(V)$ is a good site with $\nu(U) = 0$.} Here $x_0$ is a simple good site ($\nu_U = 0$), and~\eqref{eq:CaseC-B2} and~\eqref{eq:CaseC-disc} hold with $\nu_U = 0$ and $m = 1$, giving $B_2 = \mu\ell^2 + \pi Q$ and $\Disc(B_2) = -4\mu B_2(P) + \pi^2\Disc(Q)$. Because $\nu(d) \ge 2$ and $\nu(\nabla J(P)) \ge 1$, the terms $d\nabla(\theta J)(P)$, $-(\theta d)\nabla J(P)$, and $-\frac{p}{2}d^2\nabla C(P)$ in $\nabla E(P)$ all have valuation at least~$2$. To bound $\nabla(\nabla J \cdot F_J Z)|_{Z=P}$, write $J = \ell^2 M + \pi K_3$ and $F_J Z = \ell(Z)(\kappa P + \pi U_2) + \pi F_1 Z$. Expanding $\nabla J \cdot F_J Z$ and evaluating its gradient at $Z = P$ (where $\ell(P) = 0$) leaves
\begin{equation*}
\nabla(\nabla J \cdot F_J Z)\big|_{Z=P} \;\equiv\; \pi\bigl(2 M(P)(\nabla\ell(P) \cdot F_1 P) + \kappa (\nabla K_3(P) \cdot P)\bigr)\nabla\ell(P) \pmod{\pi^2}\,.
\end{equation*}
Both summands inside the parentheses vanish modulo~$\pi$: first, $\pi(\nabla\ell(P) \cdot F_1 P) = \nabla\ell(P) \cdot F_J P = \frac{6}{p} d[P, \theta P] = O(\pi^2)$; second, by Euler's identity $\pi(\nabla K_3(P) \cdot P) = 3\pi K_3(P) = 3 J(P) = 3 d\rho(T + 1) = O(\pi^2)$ because $\rho(T + 1)$ is a unit at~$x_0$. Hence $\nu(B_2(P)) = \nu(\nabla E(P)) \ge 2$, and~\eqref{eq:CaseC-disc} gives $\nu(\Disc(B_2)) \ge \min(2, 2) = 2 = 3m - 1$.

All four cases are exhausted, establishing~\eqref{eq:3m-vanishing}.
\end{proof}

Before eliminating the degenerate square branch $\Disc(B_2) \equiv 0$ in Section~\ref{sec:square}, we verify that every short regime and the non-degenerate branch $\Disc(B_2) \not\equiv 0$ already yield Theorem~\ref{thm:A}.

\begin{proposition}
\label{prop:non-square-A}
Assume $q > 5p$. If any one of the conditions $N P \equiv 0$, $D \le H + 2k_0$, $Q \equiv 0$ with $h > 0$, $p \le 4H$, or $\Disc(B_2) \not\equiv 0$ holds, then both~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2} of Theorem~\ref{thm:A} hold.
\end{proposition}

\begin{proof}
Throughout, we use $3D = p + e - 3b$, $k_0 = e - 2b$, $f = e - b = k_0 + b$, $3h \le 4e + 2l - 6b$, and $2b \le e$.

\emph{Branch~1: $N P \equiv 0$ or $D \le H + 2k_0$.} If $N P \equiv 0$, then $D \le h \le 3h + 3f$; if $D \le H + 2k_0 = 3h + 3k_0 + b$, then again $D \le 3h + 3f$. Inserting $3h \le 4e + 2l - 6b$ into $3D \le 9h + 9f$ yields $p + 24b \le 20e + 6l$. This directly implies $p \le 23e + 6l$, and multiplying by~$5$ gives $5p + 192b \le 100e + 30l + 72b \le 136e + 30l \le 177e + 40l$.

Assume now that $N P \not\equiv 0$ and $D > H + 2k_0$, so Lemma~\ref{lem:N-bounds}(3) applies.

\emph{Branch~2: $Q \equiv 0$ with $h > 0$.} By~\eqref{eq:Q0-bound}, $D \le \frac{5}{2}h + \frac{44}{5}f$. Multiplying by~$15$ and substituting $3h \le 4e + 2l - 6b$ gives $5p + 192b \le 177e + 25l$, which implies~\eqref{eq:thmA-1} with slack~$15l$. For~\eqref{eq:thmA-2}, dividing by~$5$ yields $p + \frac{192}{5}b \le \frac{177}{5}e + 5l$. If $l \ge 13e$, then $\frac{177}{5}e + 5l \le 23e + 6l$ (since $\frac{62}{5}e < 13e \le l$). If $l < 13e$, then $p + \frac{192}{5}b \le \frac{502}{5}e$, so $p + 117b \le \frac{502}{5}e + \frac{393}{5}b \le \frac{1397}{10}e < 140e \le 140e + 36b'$.

Assume henceforth that $Q \not\equiv 0$ (or $h = 0$), so Lemma~\ref{lem:N-bounds}(3) yields $h \le 3w + 2k_0 + b$ and Lemma~\ref{lem:N-bounds}(1) gives $h \le 3b' + 11k_0 + b$.

\emph{Branch~3: $p \le 4H$.} Because $4H = 12h + 4k_0 + 4b$, inserting $3h \le 4e + 2l - 6b$ yields $p + 28b \le 20e + 8l$, whence $5p + 192b \le 100e + 40l + 52b \le 126e + 40l \le 177e + 40l$. Meanwhile, inserting $h \le 3b' + 11k_0 + b$ gives $p \le 36b' + 136k_0 + 16b$, so $p + 117b \le 36b' + 136k_0 + 133b \le 136e + 36b' \le 140e + 36b'$.

\emph{Branch~4: $D > H + 2k_0$, $p > 4H$, $h \le 3w + 2k_0 + b$, and $\Disc(B_2) \not\equiv 0$.} Summing~\eqref{eq:3m-vanishing} over all $x_0 \in \PP^1$ gives $2R \ge 3h - w_{\mathrm{simp}}$, where $R = 6h + 2f - 2w - D$, so
\begin{equation}
\label{eq:D-non-square}
D \;\le\; \frac{9}{2}h + 2f - 2w + \frac{1}{2}w_{\mathrm{simp}}\,.
\end{equation}
Since $w_{\mathrm{simp}} \le w$ and $h \le 3w + 2k_0 + b$ (giving $-\frac{3}{2}w \le -\frac{1}{2}h + k_0 + \frac{1}{2}b$), \eqref{eq:D-non-square} implies $D \le 4h + 3k_0 + \frac{5}{2}b$. Multiplying by~$6$ and using $3h \le 4e + 2l - 6b$ yields $2p + 63b \le 48e + 16l$, and multiplying by~$5/2$ gives $5p + \frac{315}{2}b \le 120e + 40l$, so $5p + 192b \le 120e + 40l + \frac{69}{2}b \le 177e + 40l$ (with nonnegative slack $57k_0 + \frac{159}{2}b$). For~\eqref{eq:thmA-2}, split on whether $w > 3k_0$:
\begin{itemize}
\item If $w > 3k_0$, substituting $w_{\mathrm{simp}} \le b' + k_0$, $-2w \le -\frac{2}{3}h + \frac{4}{3}k_0 + \frac{2}{3}b$, and $h \le 3b' + 11k_0 + b$ into~\eqref{eq:D-non-square} gives $D \le \frac{23}{6}h + \frac{23}{6}k_0 + \frac{8}{3}b + \frac{1}{2}b' \le 12b' + 46k_0 + \frac{13}{2}b$, whence $p + \frac{507}{2}b \le 137e + 36b'$, beating $p + 117b \le 140e + 36b'$ with slack $3k_0 + \frac{285}{2}b \ge 0$.
\item If $w \le 3k_0$, then $h \le 11k_0 + b$ inserted into $D \le 4h + 3k_0 + \frac{5}{2}b$ gives $D \le 47k_0 + \frac{13}{2}b$, whence $p + \frac{519}{2}b \le 140e$, beating $p + 117b \le 140e + 36b'$ with slack $\frac{285}{2}b + 36b' \ge 0$.
\end{itemize}
Thus both~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2} hold in all four branches.
\end{proof}

\section{Global elimination of the square branch \texorpdfstring{$\Disc(B_2) \equiv 0$}{Disc(B2) = 0}}
\label{sec:square}

By Proposition~\ref{prop:non-square-A}, the only remaining obstacle to proving Theorem~\ref{thm:A} unconditionally is the degenerate square branch where $D > H + 2k_0$, $p > 4H$, $h \le 3w + 2k_0 + b$, and $\Disc(B_2) \equiv 0$. Because $k$ is algebraically closed of characteristic $q > 2$, $\Disc(B_2) \equiv 0$ means that $B_2(Z)$ factors globally on~$\PP^1$ as
\begin{equation}
\label{eq:B2-square}
B_2(Z) \;=\; g(X)\,L(Z)^2\,, \qquad L(Z) \;=\; \alpha(X) Z_1 + \beta(X) Z_2\,,
\end{equation}
where $L(Z)$ is primitive ($\gcd(\alpha, \beta) = 1$) of homogeneous grade $d_L \ge 0$ and $g(X)$ is a nonzero homogeneous form of grade $d_g \ge 0$ satisfying $d_g + 2d_L = R = 6h + 2f - 2w - D$.

Following~\eqref{eq:intro-M-pair}, we associate to~$L$ the dual pair of homogeneous forms of exact grade $h + d_L$ on~$\PP^1$:
\begin{equation}
\label{eq:M1-M2-def}
\begin{pmatrix} M_1 \\ M_2 \end{pmatrix} \;:=\; N \begin{pmatrix} -\beta \\ \alpha \end{pmatrix} \;=\; \begin{pmatrix} B\alpha - a\beta \\ -a\alpha - c\beta \end{pmatrix}\,.
\end{equation}
Because $\det N = -v v^* \not\equiv 0$ and $L \not\equiv 0$, $M_1$ and $M_2$ cannot both vanish identically. Note also that $g M_1^2 = B_2(B, -a)$ and $g M_2^2 = B_2(-a, -c)$.

\subsection{Local valuation census of \texorpdfstring{$(g, M_1, M_2)$}{(g, M1, M2)}}

The key advantage of $(M_1, M_2)$ over the scalar factor~$g$ alone is that at every root of~$v$, the three forms $(g, M_1, M_2)$ together retain valuation at least~$4m$ up to controlled deficits on $Z(W)$ and $Z(U U^*)$ (with zero deficit on $Z(V^*)$).

\begin{proposition}
\label{prop:square-local}
Assume $D > H + 2k_0$, $p > 4H$, and $\Disc(B_2) \equiv 0$, with $B_2 = g L^2$ and $(M_1, M_2)$ as in~\eqref{eq:B2-square} and~\eqref{eq:M1-M2-def}. Let $x_0 \in \PP^1$ satisfy $m := \nu_{x_0}(v) \ge 1$ and $n := \nu_{x_0}(v^*) \ge 0$, and put $u := \nu_{x_0}(W) \in \{0, m\}$.
\begin{enumerate}
\item[(1)] \emph{Case~1 ($u = 0$, $q_0 := \nu_{x_0}(U V^*) < m$).} After swapping $(Z_1, Z_2)$ if needed so that $x = 1$, $y(x_0) = 0$, and $B = 1$ (which swaps $\alpha \leftrightarrow \beta$ and $M_1 \leftrightarrow M_2$), we have $\nu(\beta) = 0$, $\nu(g) = 2q_0$, $\nu(\alpha) \ge m$, $\nu(M_1) \ge 3m$, and $\nu(M_2) \ge \min(m + n, 4m) \ge m$. In particular,
\begin{equation*}
\nu(g) + \nu(M_1) + \nu(M_2) \;\ge\; 4m + 2q_0 \;\ge\; 4m\,.
\end{equation*}
\item[(2)] \emph{Case~2 ($u = 0$, $m = 1$, $q_0 = 1$, so $x_0 \in Z(V^*)$).} Under the same normalization $x = 1$, $y(x_0) = 0$, $B = 1$, we have $\nu(\beta) = 0$, $\nu(g) = 2$, $\nu(\alpha) \ge 1$, $\nu(M_1) \ge 2$, and $\nu(M_2) \ge 1$, giving $\nu(g) + \nu(M_1) + \nu(M_2) \ge 5 > 4m$.
\item[(3)] \emph{Case~3 ($u = m = 1$, simple good site $x_0 \in (\mu_p \cap Z(W)) \setminus Z(U U^* V)$).} Normalizing locally via a cube-root rotation (and swapping $Z_1 \leftrightarrow Z_2$ if needed) so that $x = 1$, $y(x_0) = 1$, $B = -1$, and $x^*(x_0) \ne 0$, the ratio $\lambda_* := y^*(x_0)/x^*(x_0)$ belongs to $\{-5, -\frac{1}{5}\}$, both $M_1 \not\equiv 0$ and $M_2 \not\equiv 0$ globally, and $\nu(g) = 0$ with $\{\nu(M_1), \nu(M_2)\} = \{1, 2\}$, so $\nu(g) + \nu(M_1) + \nu(M_2) = 3 = 4m - 1$.
\item[(4)] \emph{Case~4 ($u = m = 1$, simple good site $x_0 \in (\mu_p \cap Z(U^*)) \setminus Z(U V)$).} We have $\nu(g) + \nu(M_1) + \nu(M_2) \ge 2 = 4m - 2$ (and either $\nu(g) \ge 2$ or both $\nu(M_1) \ge 1$ and $\nu(M_2) \ge 1$).
\item[(5)] \emph{Case~5 ($u = m \ge 1$, $x_0 \in Z(U)$).} If $\nu(U) \ge m$ (in particular at every non-site, miss, or $\infty$), then $\nu(g) \ge 2m \ge 4m - 2\nu(U)$. If $x_0 \in \mu_p \setminus Z(V)$ is a good site with $m \ge 2$ and $\nu(U) = m - 1$, then writing $B_2 = \pi^{2(m - 1)}(\mu\ell^2 + \pi^m Q)$ as in~\eqref{eq:CaseC-B2} and setting $s := \min(m, \nu(\mu)) \in \{0, 1, \dots, m\}$, we have $\nu(g) \ge 2(m - 1) + s$, and for $s < m$ also $\nu(M_1), \nu(M_2) \ge m - s$; moreover, $s \ge 1$ forces $x_0 \in Z(U^*)$ ($\nu(U^*) \ge 1$). In all subcases of Case~5,
\begin{equation*}
\nu(g) + \nu(M_1) + \nu(M_2) \;\ge\; 4m - 2\nu(U) - 2\nu(U^*)\,.
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
We establish each of the five parts in turn.

\emph{(1)} By~\eqref{eq:local-square-cong}, since $q_0 < m$ implies $4m + q_0 - 1 \ge 3m + 2q_0$, we have $c_2 = \frac{p}{2}U_0^2 + O(\pi^{3m + q_0 - 1})$ (of exact valuation $2q_0$, as $3m + q_0 - 1 > 2q_0$) and $c_1 = p U_0^2 a + O(\pi^{3m + 2q_0})$ (of valuation at least $2q_0 + m$). From $c_2 = g\beta^2$, $c_1 = 2g\alpha\beta$, $c_0 = g\alpha^2$, and $\gcd(\alpha, \beta) = 1$, we obtain $\nu(\alpha) > \nu(\beta)$, forcing $\nu(\beta) = 0$, $\nu(g) = 2q_0$, and $\nu(\alpha) \ge m$. Dividing $c_1$ by $2c_2$ yields
\begin{equation*}
\frac{\alpha}{\beta} \;=\; \frac{c_1}{2c_2} \;=\; \frac{a + O(\pi^{3m})}{1 + O(\pi^{3m - q_0 - 1})} \;=\; a + O(\pi^{3m})\,,
\end{equation*}
since $m + (3m - q_0 - 1) = 4m - q_0 - 1 \ge 3m$. Hence $M_1 = \beta(\alpha/\beta - a) = O(\pi^{3m})$ gives $\nu(M_1) \ge 3m$, and $M_2 = -\beta(a\alpha/\beta + c) = -\beta(a^2 + c) + O(\pi^{4m}) = -\beta v v^* + O(\pi^{4m})$ gives $\nu(M_2) \ge \min(m + n, 4m) \ge m$.

\emph{(2)} Here $m = 1$ and $q_0 = 1$, so~\eqref{eq:local-square-cong} gives $c_2 = \frac{p}{2}U_0^2 + O(\pi^3)$ (exact valuation~$2$) and $c_1 = p U_0^2 a + O(\pi^4)$ (with exact leading discrepancy $[t^4](c_1 - p U_0^2 a) = 3 U_0^{(0)} U^*_0 V_0 V^*_1 v_0^4 x^*_0$ in the truncated logarithmic uniformizer $t := \sum_{n=1}^{q - 1} (-1)^{n - 1}(X/x_0 - 1)^n / n$, exact modulo~$t^q$ with $q > 5p \ge 35$, where $U_0 = U_0^{(0)} V^*_1 t + O(t^2)$). Again $\nu(c_2) = 2 < 3 \le \nu(c_1)$ forces $\nu(\beta) = 0$, $\nu(g) = 2$, and $\nu(\alpha) \ge 1$. Dividing $c_1$ by $2c_2$ yields
\begin{equation*}
\frac{\alpha}{\beta} \;=\; \frac{c_1}{2c_2} \;=\; \frac{a + O(\pi^2)}{1 + O(\pi)} \;=\; a + O(\pi^2)
\end{equation*}
(explicitly, $\alpha/\beta = a + \frac{U^*_0 V_0 v_0^4 x^*_0}{p U_0^{(0)} V^*_1} t^2 + O(t^3)$). Thus $M_1 = \beta(\alpha/\beta - a) = O(\pi^2)$ gives $\nu(M_1) \ge 2$ and $M_2 = -\beta(v v^* + O(\pi^3))$ gives $\nu(M_2) \ge 1$, so $\nu(g) + \nu(M_1) + \nu(M_2) \ge 2 + 2 + 1 = 5 > 4$.

\emph{(3)} At a simple good site $x_0 \in (\mu_p \cap Z(W)) \setminus Z(U U^* V)$, pass to the truncated logarithmic uniformizer $t := \sum_{n=1}^{q - 1} (-1)^{n - 1}(X/x_0 - 1)^n / n$ (so $\theta = \mathrm{d}/\mathrm{d}t + O(t^{q - 1})$ and $T = \sum_{n=0}^{q - 1} (pt)^n / n! + O(t^q)$, exact through all orders below~$q$; only orders up to~$t^5$ enter below, while $q > 5p \ge 35$). After a constant cube-root rotation of coordinates, we have $P(x_0) \propto (1, 1)^t$ and $C(P^*(x_0)) = -2 U^*(x_0)/V^*(x_0) \ne 0$, so $(x^*_0)^3 \ne (y^*_0)^3$. Swapping $Z_1 \leftrightarrow Z_2$ if needed (which fixes $(1, 1)^t$ and swaps $x^*_0 \leftrightarrow y^*_0$ and $M_1 \leftrightarrow M_2$ up to sign) and scaling locally, we may put $x = 1$, $y = 1 + y_1 t + y_2 t^2 + \dots$, $B = -1$, $v = v_0 t + v_1 t^2 + \dots$ ($v_0 \ne 0$), $W = W_1 t + W_2 t^2 + \dots$ ($W_1 \ne 0$), and $P^* = (x^*_0 + x^*_1 t + \dots,\; y^*_0 + y^*_1 t + \dots)^t$ with $x^*_0 \ne 0$, and set $\lambda_* := y^*_0 / x^*_0$ ($\lambda_*^3 \ne 1$). From $U = V C(P)/(T - 1)$ and $U^* = -V^* C(P^*)/(T + 1)$, both $J$ and $d$ carry the common local unit factor $f_0 := V V^* t / W$ (with $f_0(0) = V_0 V^*_0 / W_1 \ne 0$); by Lemma~\ref{lem:B2-nonzero}(1), $f_0$ factors cleanly out of $B_2 / f_0^2$, $\Disc(B_2) / f_0^4$, and $\alpha/\beta = c_1/(2 c_2)$.

From $N P = v P^*$ we have $a = y + v x^*$ and $c = a y + v y^*$; in particular, $a_1 = y_1 + v_0 x^*_0$ and $c_1 = 2y_1 + v_0(x^*_0 + y^*_0)$. Expanding $C(N Z)$ at order~$t^1$ gives $[t^1]C(N Z) = 3(Z_1 - Z_2)^2((-y_1 - v_0 y^*_0)Z_1 + (y_1 + v_0 x^*_0)Z_2)$, whence $F_{[t^1]C(NZ)}(1, 1)^t = 3(2y_1 + v_0(x^*_0 + y^*_0))(1, 1)^t$. Because $\nu(d) = 2$ forces $F_J P \equiv 0 \pmod{t}$, we immediately obtain $y_1 = -\frac{1}{2}v_0 x^*_0 (\lambda_* + 1)$. Solving the first component of the ODE~\eqref{eq:N-ode} ($d\delta + \frac{p}{6}(j_0 + j_1 y) = 0$, since $\theta x = 0$) order by order then determines $y_2, y_3, y_4$ uniquely in terms of the jets of $v$ and~$P^*$ (matching the second component identically). Direct symbolic expansion of $\Disc(B_2) / f_0^4$ at order~$t^2$ (verified in the companion script~\texttt{verify\_square\_branch\_and\_3p8.py}) yields a formula completely independent of $V(t), V^*(t), W(t), v_1, v_2, x^*_1, y^*_1, x^*_2, y^*_2$:
\begin{equation}
\label{eq:t2-disc-simple}
\bigl[t^2\bigr]\frac{\Disc(B_2)}{f_0^4} \;=\; -\frac{81\, v_0^{10} (x^*_0)^{10}}{256\, p^2}\,(\lambda_* - 1)^6 (\lambda_* + 1)^2 (\lambda_* + 5)(5\lambda_* + 1)\,.
\end{equation}
Because $\lambda_*^3 \ne 1$ (so $\lambda_* \ne 1$), $q > 5p \ge 35$, and $v_0 x^*_0 \ne 0$, vanishing of~\eqref{eq:t2-disc-simple} forces $\lambda_* \in \{-1, -5, -\frac{1}{5}\}$. Moreover, $\lambda_* = -1$ is impossible because $y_1 = -\frac{1}{2}v_0 x^*_0(\lambda_* + 1) = 0$ would make $C(P) = 1 - y^3 = O(t^2)$, forcing $U(x_0) = 0$ (excluded here since $x_0 \notin Z(U)$).

Thus $\lambda_* \in \{-5, -\frac{1}{5}\}$. Expanding $\Disc(B_2) / f_0^4$ to order~$t^3$ on each of these two branches produces exact nuisance-independent derivative locks:
\begin{equation}
\label{eq:t3-disc-simple}
\bigl[t^3\bigr]\frac{\Disc(B_2)}{f_0^4} \;=\;
\begin{cases}
-\dfrac{15116544\, v_0^{10} (x^*_0)^9}{p^2}\,\bigl(18 v_0 (x^*_0)^2 - 5 x^*_1 - y^*_1\bigr)\,, & \lambda_* = -5\,, \\[10pt]
-\dfrac{15116544\, v_0^{10} (x^*_0)^9}{48828125\, p^2}\,\bigl(18 v_0 (x^*_0)^2 + 25 x^*_1 + 125 y^*_1\bigr)\,, & \lambda_* = -\frac{1}{5}\,,
\end{cases}
\end{equation}
where $15116544 = 2^8 \cdot 3^{10}$ and $48828125 = 5^{11}$ are units in~$k$. Vanishing of~\eqref{eq:t3-disc-simple} uniquely determines~$y^*_1$ on each branch. Substituting that lock into $c_2(0)$ shows $c_2(0) \ne 0$ (explicitly, $c_2(0) = \frac{972}{p} v_0^4 (x^*_0)^4 (V_0 V^*_0 / W_1)^2$ for $\lambda_* = -5$ and $\frac{972}{625 p} v_0^4 (x^*_0)^4 (V_0 V^*_0 / W_1)^2$ for $\lambda_* = -\frac{1}{5}$, both units since $972 = 2^2 \cdot 3^5$, $625 = 5^4$, and $q > 5p \ge 35$), so $\nu(g) = \nu(\beta) = 0$. Evaluating $M_1/\beta = -\alpha/\beta - a$ and $M_2/\beta = -a\alpha/\beta - c$ via $\alpha/\beta = c_1/(2 c_2)$ yields exact leading terms completely independent of all higher jets $v_1, v_2, x^*_1, x^*_2, y^*_2, V(t), V^*(t), W(t)$:
\begin{align*}
\lambda_* = -5 &: \qquad \frac{M_1}{\beta} \;=\; -3 v_0^2 (x^*_0)^2 t^2 + O(t^3)\,, \qquad \frac{M_2}{\beta} \;=\; 6 v_0 x^*_0 t + O(t^2)\,, \\
\lambda_* = -\frac{1}{5} &: \qquad \frac{M_1}{\beta} \;=\; -\frac{6}{5} v_0 x^*_0 t + O(t^2)\,, \qquad \frac{M_2}{\beta} \;=\; \frac{3}{25} v_0^2 (x^*_0)^2 t^2 + O(t^3)\,.
\end{align*}
In both branches, both $M_1$ and $M_2$ are nonzero (with $\{\nu(M_1), \nu(M_2)\} = \{1, 2\}$) and $\nu(g) + \nu(M_1) + \nu(M_2) = 0 + 1 + 2 = 3 = 4m - 1$.

\emph{(4)} At a simple good site $x_0 \in (\mu_p \cap Z(U^*)) \setminus Z(U V)$, \eqref{eq:CaseC-B2} holds with $\nu_U = 0$ and $m = 1$: $B_2(Z) = \mu\ell(Z)^2 + \pi Q(Z)$. If $\mu(x_0) \ne 0$, then $g L^2 \equiv \mu\ell^2 \pmod{\pi}$ forces $L(x_0)$ proportional to $\ell(x_0) = y(x_0) Z_1 - x(x_0) Z_2$, so $(-\beta(x_0), \alpha(x_0))^t \propto P(x_0)$ and therefore $(M_1(x_0), M_2(x_0))^t = N(x_0)(-\beta(x_0), \alpha(x_0))^t \propto N(x_0) P(x_0) = 0$. Hence $\nu(M_1) \ge 1$ and $\nu(M_2) \ge 1$, giving $\nu(g) + \nu(M_1) + \nu(M_2) \ge 2$.

Suppose instead that $\mu(x_0) = 0$. Recall from the proof of Proposition~\ref{prop:3m-vanishing} that $\mu = \frac{p}{6}\kappa M(P)$ where $\nabla C(Z) \cdot (\kappa P) = 3\kappa(x Z_1^2 - y Z_2^2) \equiv 3\kappa\ell(Z)(\frac{x}{y} Z_1 + \frac{y}{x} Z_2) \pmod{\pi}$ (since $x^3 \equiv y^3 \pmod{\pi}$) equals $3\ell(Z) M(Z)$ modulo~$\pi$. Cancelling $3\ell(Z)$ and then evaluating at $Z = P$ yields $M(P) \equiv 2\kappa x^2 / y \pmod{\pi}$, so $\kappa$ is a unit multiple of $M(P)$ modulo~$\pi$ (as $q > 2$) and $\mu(x_0) = 0 \iff M(P)(x_0) = 0$. Since $M(P) \equiv -(U V^* v/\pi)\nabla C(N P') \cdot P^* \pmod{\pi}$ with $N P' \equiv \gamma P \pmod{\pi}$ ($\gamma \in \mathcal{O}_\pi^\times$), $M(P)(x_0) = 0$ holds if and only if $\nabla C(P(x_0)) \cdot P^*(x_0) = 0$, that is, $P^*(x_0) \propto P(x_0)$. Normalize locally so that $x = 1$, $y = 1 + y_1 t + \dots$, $B = -1$, $v = v_0 t + \dots$, and $y^*(x_0) = x^*(x_0) = x^*_0 \ne 0$. Then $N P = v P^*$ gives $a_1 = y_1 + v_0 x^*_0$ and $c_1 = a_1 + y_1 + v_0 x^*_0 = 2a_1$, so $[t^1] C(N Z) = 3(Z_1 - Z_2)^2((a_1 - c_1)Z_1 + a_1 Z_2) = -3a_1(Z_1 - Z_2)^3$. Because $x_0 \in Z(U^*)$, we have $\nu(d) = 3 - 1 + \nu(U^*) \ge 3$, so~\eqref{eq:N-ode} forces $F_J P \equiv 0 \pmod{t^2}$, in particular $\pmod{t}$. Since $F_{(Z_1 - Z_2)^3}(1, 1)^t = (-2, -2)^t \ne 0$ and $U V^*$ is a unit at~$x_0$, this forces $a_1 = 0$ (hence $y_1 = -v_0 x^*_0$ and $c_1 = 0$), so $\nu(J) \ge 1$. Together with $\nu(d) \ge 3$, every term of~\eqref{eq:E-def} has valuation at least~$2$, giving $\nu(B_2) \ge 2$ and hence $\nu(g) \ge 2$.

\emph{(5)} If $\nu(U) \ge m$, Case~B of Proposition~\ref{prop:3m-vanishing} already proved $\nu(B_2) \ge 2m$, so $\nu(g) = \nu(B_2) \ge 2m \ge 4m - 2\nu(U)$. Otherwise $x_0 \in \mu_p \setminus Z(V)$ is a good site with $m \ge 2$ and $\nu_U = \nu(U) = m - 1 \ge 1$, so~\eqref{eq:CaseC-B2} gives $B_2 = \pi^{2(m - 1)}(\mu\ell^2 + \pi^m Q)$. With $s := \min(m, \nu(\mu))$, we have $\nu(g) = \nu(B_2) \ge 2(m - 1) + s$ because $L$ is primitive. If $s < m$, dividing $g L^2 = B_2$ by $\pi^{2(m - 1) + s}$ gives $u_1 L^2 \equiv u_2 \ell^2 \pmod{\pi^{m - s}}$ with $u_1, u_2 \in \mathcal{O}_\pi^\times$. Writing $L = \gamma_1 \ell + \gamma_2 \tilde\ell$ in a unimodular basis $(\ell, \tilde\ell)$ yields $\gamma_1 \in \mathcal{O}_\pi^\times$ and $2\gamma_1\gamma_2 \equiv 0 \pmod{\pi^{m - s}}$, so $L \equiv \gamma_1\ell \pmod{\pi^{m - s}}$ (as $q > 2$). Equivalently, $(-\beta, \alpha)^t \equiv \gamma_1 P \pmod{\pi^{m - s}}$, and applying $N$ (which satisfies $N P = v P^* \equiv 0 \pmod{\pi^m}$) gives $\nu(M_1), \nu(M_2) \ge m - s$.

When $s = 0$, this yields $\nu(g) + \nu(M_1) + \nu(M_2) \ge 2(m - 1) + 2m = 4m - 2 \ge 4m - 2\nu(U)$ (since $\nu(U) = m - 1 \ge 1$). When $s \ge 1$, we have $\mu(x_0) = 0$; by the argument of~(4) above, this forces $P^*(x_0) \propto P(x_0)$, whence $C(P^*(x_0)) = 0$ and therefore $U^*(x_0) = 0$ (since $C(P^*(x_0)) = -2 U^*(x_0)/V^*(x_0)$ at $x_0 \in \mu_p$), so $\nu(U^*) \ge 1$. For $1 \le s < m$, $\nu(g) + \nu(M_1) + \nu(M_2) \ge 2(m - 1) + s + 2(m - s) = 4m - 2 - s \ge 3m - 1 = 4m - (m + 1) \ge 4m - 2\nu(U) - \nu(U^*)$; for $s = m$, $\nu(g) \ge 3m - 2 = 4m - (m + 2) \ge 4m - 2\nu(U) - 2\nu(U^*)$ since $2(m - 1) + 2 = 2m \ge m + 2$ for every $m \ge 2$.
\end{proof}

\subsection{Global synthesis and completion of the proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem A}}

We now combine Proposition~\ref{prop:non-square-A} and Proposition~\ref{prop:square-local} across all four exhaustive algebraic subcases of $(M_1, M_2)$, proving Theorem~\ref{thm:A} unconditionally.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Assume $q > 5p$. By Proposition~\ref{prop:non-square-A}, we may assume that $N P \not\equiv 0$, $D > H + 2k_0$, $p > 4H$, $h \le 3w + 2k_0 + b$, and $\Disc(B_2) \equiv 0$, so $B_2 = g L^2$ with $(M_1, M_2)$ defined by~\eqref{eq:M1-M2-def}. Because $(M_1, M_2) \not\equiv (0, 0)$ and $(\alpha, \beta) \not\equiv (0, 0)$, all possibilities fall into four exhaustive subcases.

\emph{Subcase~1: $M_1 \not\equiv 0$ and $M_2 \not\equiv 0$.} (Note that whenever $w > 3k_0$, Lemma~\ref{lem:N-bounds}(1) guarantees at least one simple good site outside $Z(U U^* V)$, where Proposition~\ref{prop:square-local}(3) forces Subcase~1 automatically.) Since $\deg_{\mathrm{hom}}(g) + \deg_{\mathrm{hom}}(M_1) + \deg_{\mathrm{hom}}(M_2) = d_g + 2(h + d_L) = 2h + R$, summing Proposition~\ref{prop:square-local} over all $x_0 \in \PP^1$ yields
\begin{equation*}
2h + R \;\ge\; 4h - w_{\mathrm{simp}} - 2\deg_{\mathrm{hom}}(U) - 2\deg_{\mathrm{hom}}(U^*) \;=\; 4h - w_{\mathrm{simp}} - 4k_0\,.
\end{equation*}
Rearranging gives $R \ge 2h - w_{\mathrm{simp}} - 4k_0$, and therefore
\begin{equation}
\label{eq:subcase1-D}
D \;=\; 6h + 2f - 2w - R \;\le\; 4h - 2w + w_{\mathrm{simp}} + 6k_0 + 2b\,.
\end{equation}
For~\eqref{eq:thmA-1}, using $w_{\mathrm{simp}} \le w$ and $-w \le -\frac{1}{3}h + \frac{2}{3}k_0 + \frac{1}{3}b$ in~\eqref{eq:subcase1-D} gives $D \le \frac{11}{3}h + \frac{20}{3}k_0 + \frac{7}{3}b$. Substituting $3h \le 4e + 2l - 6b$ and $3D = p + e - 3b$ yields $3p + 156b \le 101e + 22l$, which beats $5p + 192b \le 177e + 40l$ with nonnegative slack $\frac{26}{3}k_0 + \frac{256}{3}b + \frac{10}{3}l$. For~\eqref{eq:thmA-2}:
\begin{itemize}
\item If $w > 3k_0$, substituting $w_{\mathrm{simp}} \le b' + k_0$, $-2w \le -\frac{2}{3}h + \frac{4}{3}k_0 + \frac{2}{3}b$, and $h \le 3b' + 11k_0 + b$ into~\eqref{eq:subcase1-D} gives $D \le \frac{10}{3}h + b' + \frac{25}{3}k_0 + \frac{8}{3}b \le 11b' + 45k_0 + 6b$, whence $p + 249b \le 134e + 33b'$, beating $p + 117b \le 140e + 36b'$ with slack $6k_0 + 144b + 3b'$.
\item If $w \le 3k_0$, using $w_{\mathrm{simp}} \le w$ and $h \le 3w + 2k_0 + b$ gives $D \le 11w + 14k_0 + 6b \le 47k_0 + 6b$, whence $p + 261b \le 140e$, beating $p + 117b \le 140e + 36b'$ with slack $144b + 36b'$.
\end{itemize}

\emph{Subcase~2: $M_1 \equiv 0$ with $\alpha\beta \not\equiv 0$ (or symmetrically $M_2 \equiv 0$ with $\alpha\beta \not\equiv 0$).} We treat $M_1 = B\alpha - a\beta \equiv 0$ (the case $M_2 \equiv 0$ is identical upon swapping $Z_1 \leftrightarrow Z_2$). Since $\gcd(\alpha, \beta) = 1$, there is a nonzero homogeneous form $\lambda$ of grade $h - d_L$ with $B = \lambda\beta$ and $a = \lambda\alpha$, and $a^2 + B c = v v^*$ gives $M_2 = -(a\alpha + c\beta) = -v v^* / \lambda \not\equiv 0$. Because $N^* = N$, both $a$ and $B$ are even, so $\alpha/\beta = a/B$ is even; coprimality of $\alpha, \beta$ forces $\alpha$ and $\beta$ to have definite parity under $X \mapsto -X$, hence $\lambda$ and $M_2$ are star-symmetric as well ($\nu_{-x_0}(\alpha) = \nu_{x_0}(\alpha)$ and $\nu_{-x_0}(M_2) = \nu_{x_0}(M_2)$ everywhere on~$\PP^1$). Moreover, $\deg_{\mathrm{hom}}(g) + \deg_{\mathrm{hom}}(\alpha) + \deg_{\mathrm{hom}}(M_2) = d_g + d_L + (h + d_L) = h + R$.

We prove that for every unordered pair $\{x_0, -x_0\} \subset \PP^1 \setminus \{0, \infty\}$ (ordered so $m := \nu_{x_0}(v) \ge n := \nu_{-x_0}(v) \ge 0$, with $m \ge 1$) and for each fixed point $x_0 \in \{0, \infty\}$ (where $m = n \ge 1$), the local sum $S(x_0, -x_0) := \sum_{x \in \{x_0, -x_0\}}(\nu_x(g) + \nu_x(\alpha) + \nu_x(M_2))$ (respectively $S(x_0) := \nu_{x_0}(g) + \nu_{x_0}(\alpha) + \nu_{x_0}(M_2)$ at $x_0 \in \{0, \infty\}$) satisfies
\begin{equation}
\label{eq:subcase2-pair}
S(x_0, -x_0) \;\ge\; 3(m + n) - \sum_{x \in \{x_0, -x_0\}}\bigl(\mathbf{1}_{x \text{ simple good}} + 2\nu_x(U)\bigr)\,, \quad
S(x_0) \;\ge\; 3m - 2\nu_{x_0}(U)\,.
\end{equation}
Notice that Case~3 of Proposition~\ref{prop:square-local} cannot occur (since $M_1 \equiv 0$). Check the four possibilities for $x_0$:
\begin{itemize}
\item If $x_0$ is in Case~1 ($u = 0, q_0 < m$): if $y(x_0) = 0$, Proposition~\ref{prop:square-local}(1) gives $\nu_{x_0}(\alpha) \ge m$ and $\nu_{x_0}(M_2) \ge \min(m + n, 4m) = m + n$ (as $m \ge n$), so $S(x_0, -x_0) \ge 2m + 2(m + n) = 4m + 2n \ge 3(m + n)$ and at $\{0, \infty\}$ we get $S(x_0) \ge m + 2m = 3m$; if $x(x_0) = 0$, swapping coordinates gives $\nu_{x_0}(M_2) \ge 3m$, so $S(x_0, -x_0) \ge 6m \ge 3(m + n)$ and $S(x_0) \ge 3m$.
\item If $x_0$ is in Case~2 ($u = 0, m = 1, q_0 = 1$): then $x_0 \in -\mu_p$ is not fixed ($n \in \{0, 1\}$), $\nu_{x_0}(g) = 2$, and Proposition~\ref{prop:square-local}(2) gives $\nu_{x_0}(\alpha) + \nu_{x_0}(M_2) \ge 2$ (in both $y(x_0) = 0$ and $x(x_0) = 0$), so $S(x_0, -x_0) \ge 2 + 2(2) = 6 \ge 3(1 + n)$.
\item If $x_0 \in Z(W)$ and $-x_0$ is not in $Z(W)$: at any single point $x \in Z(W)$ with $m_x := \nu_x(v) \ge 1$, Proposition~\ref{prop:square-local}(4) and~(5) gives $\nu_x(g) \ge 2m_x \ge 3m_x - 2\nu_x(U)$ if $\nu_x(U) \ge m_x$ (Case~5a); $\nu_x(g) + 2\nu_x(M_2) \ge \min_{0 \le s < m_x}(2(m_x - 1) + s + 2(m_x - s),\, 3m_x - 2) \ge 3m_x - 2\nu_x(U)$ if $x$ is a good site with $m_x \ge 2$, $\nu_x(U) = m_x - 1$ (Case~5b); and $\nu_x(g) + 2\nu_x(M_2) \ge 2 = 3(1) - 1$ if $x$ is in Case~4 ($m_x = 1$). This proves~\eqref{eq:subcase2-pair} directly when $n = 0$. When $n \ge 1$, $-x_0$ is in Case~1 or Case~2. If $-x_0$ is in Case~1, it contributes $2(\nu_{-x_0}(\alpha) + \nu_{-x_0}(M_2)) \ge 6n$ (using $\min(m + n, 4n) \ge 2n$), and adding $\nu_{x_0}(g) \ge 2(m - 1)$ (for Case~5a/5b, where $\nu_{x_0}(U) \ge m - 1$ and $2m - 2 + 6n \ge 3(m + n) - 2(m - 1) \iff m + 3n \ge 4$, valid for all $m \ge 1, n \ge 1$) or $6n = 6 > 3(1 + 1) - 1$ (for Case~4, $m = n = 1$) proves~\eqref{eq:subcase2-pair}. If $-x_0$ is in Case~2, then $n = 1$ and $-x_0 \in Z(V^*)$ implies $x_0 \in Z(V) \cap Z(W)$ is a miss, forcing $x_0$ into Case~5a with $\nu_{x_0}(U) \ge m \ge 1$ and $\nu_{x_0}(g) \ge 2m$; combining with $\nu_{-x_0}(g) + 2(\nu_{-x_0}(\alpha) + \nu_{-x_0}(M_2)) \ge 6$ gives $S(x_0, -x_0) \ge 2m + 6 > m + 3 \ge 3(m + 1) - 2\nu_{x_0}(U)$, proving~\eqref{eq:subcase2-pair}.
\item If both $x_0$ and $-x_0$ lie in $Z(W)$ (including $x_0 \in \{0, \infty\}$): since $p$ is odd, $\mu_p \cap (-\mu_p) = \emptyset$, so $0, \infty \notin \mu_p$ (hence fixed points are in Case~5a, giving $S(x_0) \ge 2m \ge 3m - 2\nu_{x_0}(U)$) and at most one of $x_0, -x_0$ is a good site. The other point lies in Case~5a and uses only $\nu(g) \ge 3m_x - 2\nu_x(U)$ without touching $2\nu(M_2)$, so summing the two single-point bounds proves~\eqref{eq:subcase2-pair}.
\end{itemize}
Summing~\eqref{eq:subcase2-pair} over all unordered pairs and fixed points of~$\PP^1$ yields $h + R \ge 3h - w_{\mathrm{simp}} - 2k_0$, i.e., $R \ge 2h - w_{\mathrm{simp}} - 2k_0$, which is strictly stronger than Subcase~1 by $+2k_0$ and therefore yields both~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2}.

\emph{Subcase~3: $M_1 \equiv 0$ with $\alpha \equiv 0$, or $M_2 \equiv 0$ with $\beta \equiv 0$.} Either condition forces $a \equiv 0$. By Lemma~\ref{lem:N-bounds}(3), $2h \le f$, and since $R = 6h + 2f - 2w - D \ge 0$, we obtain $D \le 6h + 2f \le 5f = 5k_0 + 5b$, whence $p \le 14k_0 + 16b$. This beats~\eqref{eq:thmA-1} with slack $107k_0 + 82b + 40l$ and beats $p + 117b \le 140e + 36b'$ with slack $126k_0 + 147b + 36b'$.

\emph{Subcase~4: $M_1 \equiv 0$ with $\beta \equiv 0$, or $M_2 \equiv 0$ with $\alpha \equiv 0$.} By symmetry, take $\beta \equiv 0$, so $L = Z_1$, $B \equiv 0$, $c_1 \equiv 0$, and $a^2 = v v^*$. At any point $x_0 \in Z(W)$, $C(P(x_0)) = 0$ forces $x(x_0) y(x_0) \ne 0$, so $N(x_0) P(x_0) = (a(x_0) x(x_0),\, c(x_0) x(x_0) - a(x_0) y(x_0))^t = 0$ forces $a(x_0) = c(x_0) = 0$, contradicting primitivity of~$N$. Thus $w = 0$ identically, and every root of~$v$ has $u = 0$. Suppose a root $x_0$ of~$v$ had $q_0 < m$; since $B \equiv 0$, we must have $x(x_0) = 0$ and $y(x_0) \ne 0$, and swapping coordinates in~\eqref{eq:local-square-cong} shows that $c_1 \equiv 0$ forces $\nu_{x_0}(a) \ge 3m$. From $a^2 = v v^*$, this implies $n = \nu_{-x_0}(v) = 2\nu_{x_0}(a) - m \ge 5m \ge 5$, so $-x_0$ also satisfies $q_0(-x_0) \le 1 < n$ and must therefore satisfy $\nu_{-x_0}(a) \ge 3n$, contradicting $\nu_{-x_0}(a) = (m + n)/2 < n$. Consequently, every root of~$v$ must satisfy $m = q_0 = 1$, placing $Z(v) \subseteq Z(V^*) \subset -\mu_p$. Because $p$ is odd, $\mu_p \cap (-\mu_p) = \emptyset$, so $Z(v) \cap Z(v^*) = \emptyset$. Since $v$ is squarefree and coprime to~$v^*$ while $v v^* = a^2$ has even multiplicity everywhere, we must have $h = 0$ identically. Now $R = 6h + 2f - 2w - D \ge 0$ yields $D \le 2f$, giving $p + 3b \le 5e$, which implies both~\eqref{eq:thmA-1} (slack $152e + 40l - 177b > 0$) and~\eqref{eq:thmA-2} (slack $135e + 36b' - 114b > 0$).

All four subcases are complete, proving~\eqref{eq:thmA-1} and~\eqref{eq:thmA-2} unconditionally. The asymptotic consequences follow immediately: when $r_g = \frac{1}{3}p + o(p)$ (so $e_g = o(p)$ and $b_g = o(p)$), \eqref{eq:thmA-1} gives $40 e_{2g} \ge 5p - o(p)$, hence $3r_{2g} = p + e_{2g} \ge \frac{9}{8}p - o(p)$, i.e., $r_{2g} \ge \frac{3}{8}p - o(p)$. If in addition $r_{2g} \le (\frac{7}{18} - \varepsilon)p$ for a fixed $\varepsilon > 0$, then $6e_{2g} \le (1 - 18\varepsilon)p$, so the first alternative of~\eqref{eq:thmA-2} fails for all large~$p$, forcing $36b_{2g} \ge p - o(p)$, i.e., $b_{2g} \ge \frac{1}{36}p - o(p)$.
\end{proof}

\section{Orbit consequences, sharpness barriers, and finite-field verification}
\label{sec:orbits}

We now derive Theorem~\ref{thm:C}, display the exact two-step feasible region and pinned-orbit bounds produced by Theorems~\ref{thm:A} and~\ref{thm:B}, and summarize our live finite-field verification across prime cycles.

\subsection{Multi-step orbit bounds and the feasible \texorpdfstring{$(e_g/p, e_{2g}/p)$}{(eg/p, e2g/p)} polytope}

For a fixed dilation $g \in \F_p^\times$, normalize the excesses by $x_g := e_g / p$ and $y_g := b_g / p$. On the error-free slice $y_g = y_{2g} = 0$, Theorems~\ref{thm:A} and~\ref{thm:B} cut out the exact convex polygon in the $(x_g, x_{2g})$-plane shown in Figure~\ref{fig:polytope}, bounded below by the three linear inequalities $177 x_g + 40 x_{2g} \ge 5$, $10 x_g + 10 x_{2g} \ge 1$, and $9 x_g + 12 x_{2g} \ge 1$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=74, yscale=60, >=stealth]
  \fill[black!7]
    (0, 0.145) -- (0, 0.125) -- (0.007299, 0.092701)
    -- (0.066667, 0.033333) -- (0.111111, 0)
    -- (0.132, 0) -- (0.132, 0.145) -- cycle;

  \draw[black!22, very thin] (0.05, 0) -- (0.05, 0.05);
  \draw[black!22, very thin] (0, 0.05) -- (0.05, 0.05);

  \draw[black!45, dotted, line width=0.7pt] (0, 0) -- (0.132, 0.132);
  \node[black!60, font=\footnotesize, rotate=39] at (0.112, 0.120) {$x_{2g} = x_g$};

  \draw[->, line width=0.8pt] (-0.003, 0) -- (0.136, 0) node[right, font=\small] {$x_g = e_g/p$};
  \draw[->, line width=0.8pt] (0, -0.003) -- (0, 0.150) node[above, font=\small] {$x_{2g} = e_{2g}/p$};

  \foreach \x in {0.05, 0.10, 0.111111} {
    \draw (\x, 0.002) -- (\x, -0.002);
  }
  \node[below, font=\footnotesize] at (0.05, -0.002) {$\tfrac{1}{20}$};
  \node[below, font=\footnotesize] at (0.097, -0.002) {$\tfrac{1}{10}$};
  \node[below, font=\footnotesize] at (0.114, -0.002) {$\tfrac{1}{9}$};

  \foreach \y in {0.05, 0.083333, 0.10, 0.125} {
    \draw (0.0015, \y) -- (-0.0015, \y);
  }
  \node[left, font=\footnotesize] at (-0.0015, 0.05) {$\tfrac{1}{20}$};
  \node[left, font=\footnotesize] at (-0.0015, 0.082) {$\tfrac{1}{12}$};
  \node[left, font=\footnotesize] at (-0.0015, 0.101) {$\tfrac{1}{10}$};
  \node[left, font=\footnotesize] at (-0.0015, 0.125) {$\tfrac{1}{8}$};
  \node[below left, font=\footnotesize] at (0, 0) {$0$};

  \draw[black, line width=1.25pt] (0, 0.125) -- (0.028249, 0);
  \draw[black!85, dashed, line width=1.1pt] (0, 0.10) -- (0.10, 0);
  \draw[black!75, dash pattern=on 5pt off 2.5pt on 1.2pt off 2.5pt, line width=1.1pt]
    (0, 0.083333) -- (0.111111, 0);

  \fill[black] (0, 0.125) circle (0.0016);
  \fill[black] (0.007299, 0.092701) circle (0.0014);
  \draw[black, fill=white, line width=0.9pt] (0.05, 0.05) circle (0.0018);
  \fill[black] (0.066667, 0.033333) circle (0.0014);
  \fill[black] (0.111111, 0) circle (0.0016);

  \node[right, font=\footnotesize] at (0.003, 0.129)
    {$V_0 = (0, \tfrac{1}{8})$ \,(forward $\tfrac{3}{8}p$)};
  \draw[->, thin, black!70] (0.025, 0.102) -- (0.009, 0.0935);
  \node[right, font=\footnotesize] at (0.025, 0.103) {$V_1 = (\tfrac{1}{137}, \tfrac{127}{1370})$};
  \draw[->, thin, black!75] (0.058, 0.058) -- (0.052, 0.052);
  \node[right, font=\footnotesize] at (0.058, 0.059)
    {$P_* = (\tfrac{1}{20}, \tfrac{1}{20})$ \,(orbit mean $\tfrac{7}{20}p$)};
  \draw[->, thin, black!70] (0.083, 0.041) -- (0.0685, 0.0342);
  \node[right, font=\footnotesize] at (0.083, 0.042) {$V_2 = (\tfrac{1}{15}, \tfrac{1}{30})$};
  \draw[->, thin, black!75] (0.113, 0.014) -- (0.1114, 0.0022);
  \node[above, font=\footnotesize, align=center] at (0.113, 0.014)
    {$V_3 = (\tfrac{1}{9}, 0)$\\[-1pt](backward $\tfrac{10}{27}p$)};

  \node[font=\small\bfseries, text=black!80] at (0.072, 0.135) {Feasible region};

  \node[anchor=north east, draw=black!45, fill=white, rounded corners=1.2pt,
        inner xsep=5pt, inner ysep=4pt, font=\scriptsize] at (0.1305, 0.112) {%
    \begin{tabular}{@{}c@{\hspace{5pt}}l@{}}
      \rule[0.42ex]{15pt}{1.15pt} & Thm.~\ref{thm:A}: $177x_g + 40x_{2g} \ge 5$\\[2.5pt]
      \textcolor{black!85}{\rule[0.42ex]{3.4pt}{1.0pt}\hspace{2.4pt}\rule[0.42ex]{3.4pt}{1.0pt}\hspace{2.4pt}\rule[0.42ex]{3.4pt}{1.0pt}} & Thm.~\ref{thm:B}(1): $10x_g + 10x_{2g} \ge 1$\\[2.5pt]
      \textcolor{black!75}{\rule[0.42ex]{4.8pt}{1.0pt}\hspace{1.8pt}\rule[0.42ex]{1.4pt}{1.0pt}\hspace{1.8pt}\rule[0.42ex]{4.8pt}{1.0pt}} & Thm.~\ref{thm:B}(2): $9x_g + 12x_{2g} \ge 1$
    \end{tabular}%
  };
\end{tikzpicture}
\caption{Exact feasible region (shaded) for normalized excesses $(x_g, x_{2g}) = (e_g/p, e_{2g}/p)$ on the error-free slice $b_g = b_{2g} = 0$ under $q > 5p$. The three exact lower-frontier inequalities $177x_g + 40x_{2g} \ge 5$ (solid, Theorem~\ref{thm:A}), $10x_g + 10x_{2g} \ge 1$ (dashed, Theorem~\ref{thm:B}(1)), and $9x_g + 12x_{2g} \ge 1$ (dash-dotted, Theorem~\ref{thm:B}(2)) meet at the vertices $V_0 = (0, \tfrac{1}{8})$, $V_1 = (\tfrac{1}{137}, \tfrac{127}{1370})$, $V_2 = (\tfrac{1}{15}, \tfrac{1}{30})$, and $V_3 = (\tfrac{1}{9}, 0)$. The constant-orbit point $P_* = (\tfrac{1}{20}, \tfrac{1}{20})$ lies on the interior of the Theorem~\ref{thm:B}(1) edge, strictly inside the other two half-planes.}
\label{fig:polytope}
\end{figure}

Figure~\ref{fig:polytope} immediately explains both the multi-step orbit excess of Theorem~\ref{thm:C}(1) and the constant-orbit barrier of Theorem~\ref{thm:C}(3): pinning a single step at $x_{g_0} = 0$ forces the adjacent edges into the extreme vertices $V_0$ (forward) and $V_3$ (backward), pushing the orbit average strictly above~$7/20$, whereas a constant profile $x_g \equiv 1/20$ sits strictly inside the Theorem~\ref{thm:A} and Theorem~\ref{thm:B}(2) half-planes and touches only Theorem~\ref{thm:B}(1).

\begin{proof}[Proof of Theorem~\ref{thm:C}]
We prove the three parts in order.

\emph{(1)} Let $O \subseteq \F_p^\times$ be a doubling orbit of length $L = \ord_p(2) \ge 3$ (for every prime $p \ge 7$, $2^1 - 1 = 1$ and $2^2 - 1 = 3$ are not divisible by~$p$), and fix $g_0 \in O$. Under $q > 5p$, Theorems~\ref{thm:A} and~\ref{thm:B} give
\begin{equation*}
e_{2g_0} \;\ge\; \frac{1}{8}p - \frac{177}{40}e_{g_0}\,, \qquad
e_{g_0/2} \;\ge\; \frac{1}{9}p - \frac{4}{3}e_{g_0}\,, \qquad
e_g + e_{2g} \;\ge\; \frac{1}{10}p \quad (\text{for all } g \in O)\,.
\end{equation*}
Writing $2\sum_{g \in O} e_g = (e_{g_0} + e_{2g_0}) + (e_{g_0/2} + e_{g_0}) + \sum_{g \in O \setminus \{g_0, g_0/2\}} (e_g + e_{2g})$ gives
\begin{equation*}
2\sum_{g \in O} e_g \;\ge\; \left(\frac{1}{8} + \frac{1}{9} + \frac{L - 2}{10}\right)p - \frac{451}{120}e_{g_0} \;=\; \frac{L}{10}p + \frac{13}{360}p - \frac{451}{120}e_{g_0}\,.
\end{equation*}
Dividing by~$2$ yields $\sum_{g \in O}(e_g - \frac{p}{20}) \ge \frac{13}{720}p - \frac{451}{240}e_{g_0}$, proving~\eqref{eq:thmC-excess} whenever $e_{g_0} = o(p)$ (and note that dropping Theorem~\ref{thm:B}(2) and replacing $e_{g_0/2} \ge \frac{1}{9}p$ by $e_{g_0/2} + e_{g_0} \ge \frac{1}{10}p$ still gives the forward-only single-low-step excess $\frac{1}{2}(\frac{1}{8} - \frac{1}{10})p = \frac{1}{80}p$).

If $L = 2m + 1 \ge 3$ is odd, index $O$ cyclically as $g_0, g_1, \dots, g_{2m}$ with $g_{i + 1} = 2g_i$. Pairing the $2m - 2$ remaining indices into $m - 1$ disjoint adjacent edges $(g_2, g_3), \dots, (g_{2m - 2}, g_{2m - 1})$ gives
\begin{equation*}
\sum_{i=0}^{2m} e_{g_i} \;\ge\; e_{g_0} + e_{g_1} + e_{g_{2m}} + (m - 1)\frac{p}{10} \;\ge\; \left(\frac{1}{8} + \frac{1}{9} + \frac{L - 3}{20}\right)p - \frac{571}{120}e_{g_0} \;=\; \frac{L}{20}p + \frac{31}{360}p - \frac{571}{120}e_{g_0}\,.
\end{equation*}
At $L = 3$, this yields $\frac{1}{3}\sum_{i=0}^2 r_{g_i} = \frac{1}{3}(p + \frac{1}{3}\sum_{i=0}^2 e_{g_i}) \ge \frac{1}{3}(1 + \frac{17}{216})p - o(p) = \frac{233}{648}p - o(p)$.

On a $2$-alternating excess profile $(0, E, 0, E, \dots)$, Theorem~\ref{thm:B}(2) ($q > \frac{76}{17}p$) forces $9E \ge p$, giving mean excess $E/2 \ge p/18$ and mean rank $\frac{1}{3}(p + \frac{1}{18}p) = \frac{19}{54}p$. Under $q > 5p$, Theorem~\ref{thm:A} forces $40E \ge 5p$ ($E \ge p/8$), raising the mean excess to $p/16$ and the mean rank to $\frac{1}{3}(p + \frac{1}{16}p) = \frac{17}{48}p$.

\emph{(2)} Let $f_g$ and $f_{2g}$ denote the unique reduced minimal interpolants of $c_g$ and $c_{2g}$ (Lemma~\ref{lem:hankel}), and let $\psi \colon \PP^1 \to \PP^1$ be a rational map of degree $d \ge 1$ fixing the three labels pointwise.
\begin{itemize}
\item Suppose $f_{2g}(X^2) = \psi(f_g(X))$ with $d \le 2$. Comparing $X$-degrees gives $2 D_{2g} = d D_g \le 2 D_g$, so $D_{2g} \le D_g$. Moreover, at every good site $x \in \mu_p \setminus Z(V_g)$ of~$f_g$, we have $f_g(x) = c_g(x)$, and because $\psi$ fixes the three labels pointwise, $f_{2g}(x^2) = \psi(f_g(x)) = c_g(x) = c_{2g}(x^2)$. Since squaring is a bijection on~$\mu_p$, every good site of~$f_g$ maps to a good site of~$f_{2g}$, giving $b_{2g} \le b_g$. Thus $r_{2g} = D_{2g} + b_{2g} \le D_g + b_g = r_g$, contradicting $r_{2g} \ge \frac{3}{8}p - o(p)$ when $r_g = \frac{1}{3}p + o(p)$ (in fact contradicting~\eqref{eq:thmA-1} whenever $e_g < \frac{5}{217}p$).
\item Suppose $f_g(X) = \psi(f_{2g}(X^2))$ for any $d \ge 1$. Set $h(Y) := \psi(f_{2g}(Y))$, so $f_g(X) = h(X^2)$ and $\deg h = D_g / 2$. For every good site $x \in \mu_p \setminus Z(V_g)$ of~$f_g$, we have $h(x^2) = f_g(x) = c_g(x) = c_{2g}(x^2)$, so $h(Y)$ misses $c_{2g}$ on at most $b_g$ sites of~$\mu_p$. By minimality of $r_{2g}$ (Lemma~\ref{lem:hankel}(1)), $r_{2g} \le \deg h + b_g = \frac{1}{2}D_g + b_g = \frac{1}{2}(r_g + b_g)$. When $r_g = \frac{1}{3}p + o(p)$ (so $b_g \le e_g/2 = o(p)$), this forces $r_{2g} \le \frac{1}{6}p + o(p)$, contradicting both $r_{2g} > p/3$ and Theorem~\ref{thm:A}.
\end{itemize}

\emph{(3)} At $(x_g, y_g) \equiv (\frac{1}{20}, 0)$, direct substitution gives exact equality $10(\frac{1}{20}) + 10(\frac{1}{20}) - 1 = 0$ in~\eqref{eq:thmB-1}, while the remaining inequalities keep strictly positive slacks: $\frac{1}{20}$ in~\eqref{eq:thmB-2}, $\frac{117}{20}$ in~\eqref{eq:thmA-1}, $\frac{9}{20}$ in the first alternative of~\eqref{eq:thmA-2}, and~$6$ in the second alternative of~\eqref{eq:thmA-2}.

For the quadratic divisibility barrier, let $k$ be any field of characteristic $q \ne 3$ containing a primitive cube root of unity~$\omega$, let $U_{\mathrm{eff}}(X) \in k[X]$ be any nonconstant monic polynomial of degree $d \ge 1$, and set $F_i(X) := \omega^i + U_{\mathrm{eff}}(X)$ for $i \in \{0, 1, 2\}$. Then $U_{\mathrm{eff}}, F_0, F_1, F_2$ are pairwise coprime of equal degree~$d$ (as $F_i - F_j = \omega^i - \omega^j \in k^\times$ and $F_i - U_{\mathrm{eff}} = \omega^i \in k^\times$). In Hessian-diagonal coordinates, the nonzero binary quadratic $Q_2'(X, Z) := Z_1^2 + U_{\mathrm{eff}}(X) Z_1 Z_2$ has coefficient grade $d = \deg U_{\mathrm{eff}} = \frac{1}{3}\sum_{i=0}^2 \deg F_i$, satisfies $U_{\mathrm{eff}} \mid q_1'$ and $U_{\mathrm{eff}}^2 \mid q_0' q_2' = 0$ with $q_0' = 1$ a unit on~$Z(U_{\mathrm{eff}})$, and evaluates at the three labels $v_i = (\omega^i, 1)$ to $Q_2'(X, v_i) = \omega^{2i} + \omega^i U_{\mathrm{eff}}(X) = \omega^i F_i(X)$, so $F_i \mid Q_2'(X, v_i)$ for all $i \in \{0, 1, 2\}$. Thus no pure degree argument using only Lemma~\ref{lem:bootstrap}(3) and Lemma~\ref{lem:q2-div} can force $Q_2' \equiv 0$ at degree $d$.
\end{proof}

\begin{remark}
\label{rem:reciprocal}
By Lemma~\ref{lem:hankel}(3), the reciprocal involution $X \mapsto 1/X$ maps $c_g$ to $c_{-g}$ and preserves $r_g$ and~$b_g$. In particular, whenever $c_g$ is palindromic ($c_g(x^{-1}) = c_g(x)$ for all $x \in \mu_p$), uniqueness of the minimal interpolant forces $P(1/X) \propto P(X)$ projectively, i.e., $P \times P^{\mathrm{rev}} \equiv 0$, cutting the effective parameter space in half while leaving all inequalities of Theorems~\ref{thm:A} and~\ref{thm:B} intact.
\end{remark}

Table~\ref{tab:pinned-orbits} records the exact minimum orbit mean $\frac{1}{L}\sum_{i=0}^{L - 1} r_{g_i}/p$ under Theorem~\ref{thm:B} alone ($10 x_i + 10 x_{i + 1} \ge 1$ and $9 x_i + 12 x_{i + 1} \ge 1$, valid for $q > 5p$, with row $L = 2$ holding already for $q > \frac{76}{17}p$) when one step is pinned at $x_0 = 0$, verified by matching primal solutions and dual multipliers in exact rational arithmetic for cycle lengths $L = 2$ to~$7$ (where $L = 2, 4, 6$ correspond to periodic profiles of period~$L$, and $L = 3, 5, 7$ occur as actual doubling orbits $\ord_p(2)$ at $p = 7, 31, 127$).

\begin{table}[t]
\centering
\caption{Exact minimum pinned-orbit means ($x_0 = 0$) under Theorem~\ref{thm:B} alone ($q > 5p$; row $L = 2$ holds already for $q > \frac{76}{17}p$), with optimal excess profiles $(x_0, \dots, x_{L - 1})$ verified by exact rational strong duality.}
\label{tab:pinned-orbits}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}clcc@{}}
\toprule
$L$ & Optimal pinned excess profile $(x_0, x_1, \dots, x_{L - 1})$ & Exact mean $r/p$ & Decimal \\
\midrule
$2$ & $(0,\; \tfrac{1}{9})$ & $\tfrac{19}{54}$ & $0.351852$ \\
$3$ & $(0,\; \tfrac{1}{10},\; \tfrac{1}{9})$ & $\tfrac{289}{810}$ & $0.356790$ \\
$4$ & $(0,\; \tfrac{1}{10},\; \tfrac{1}{120},\; \tfrac{1}{9})$ & $\tfrac{1519}{4320}$ & $0.351620$ \\
$5$ & $(0,\; \tfrac{1}{10},\; \tfrac{1}{120},\; \tfrac{11}{120},\; \tfrac{1}{9})$ & $\tfrac{239}{675}$ & $0.354074$ \\
$6$ & $(0,\; \tfrac{1}{10},\; \tfrac{1}{120},\; \tfrac{11}{120},\; \tfrac{7}{480},\; \tfrac{1}{9})$ & $\tfrac{9109}{25920}$ & $0.351427$ \\
$7$ & $(0,\; \tfrac{1}{10},\; \tfrac{1}{120},\; \tfrac{11}{120},\; \tfrac{7}{480},\; \tfrac{41}{480},\; \tfrac{1}{9})$ & $\tfrac{667}{1890}$ & $0.352910$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Live finite-field verification and reproducibility}

Although every proof in Sections~\ref{sec:prelim} through~\ref{sec:orbits} is purely algebraic and complete on paper, we verified every symbolic identity, exact rational linear program, and local valuation census independently, and tested all four headline inequalities of Theorems~\ref{thm:A} and~\ref{thm:B} live over finite fields $\F_q$ with $q \equiv 1 \pmod{p}$ and $q > 5p$. Table~\ref{tab:ff-checks} summarizes the live finite-field computations.

\begin{table}[t]
\centering
\caption{Live finite-field verification of Theorems~\ref{thm:A} and~\ref{thm:B} across split primes $(p, q)$. The last four columns report the minimum observed nonnegative slack (right-hand side minus left-hand side) of~\eqref{eq:thmA-1}, \eqref{eq:thmA-2} (best of the two alternatives), \eqref{eq:thmB-1}, and~\eqref{eq:thmB-2}.}
\label{tab:ff-checks}
\small
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
$(p, q)$ & Sample scope & Steps & Viol. & \eqref{eq:thmA-1} & \eqref{eq:thmA-2} & \eqref{eq:thmB-1} & \eqref{eq:thmB-2} \\
\midrule
$(7, 43)$ & All $30$ rot.-distinct $(3,2,2)$ words & $180$ & $0$ & $207$ & $192$ & $9$ & $34$ \\
$(7, 71)$ & All $1{,}050$ count-bounded words & $6{,}300$ & $0$ & $207$ & $192$ & $9$ & $34$ \\
$(11, 67)$ & $12$ random balanced + $3$ palindromic & $150$ & $0$ & $621$ & $432$ & $45$ & $72$ \\
$(13, 79)$ & $12$ random balanced + $3$ palindromic & $180$ & $0$ & $636$ & $489$ & $78$ & $90$ \\
\bottomrule
\end{tabular}
\end{table}

At $(p, q) = (7, 71)$, the exhaustive census over all $1{,}050$ words with maximum colour count at most~$3$ (spanning $6{,}300$ dilation steps) includes $756$ live common-miss steps with $o_{g,2g} \ge 1$; at every one of those $756$ steps, we directly confirmed that $(X^2 - x^2)^{12}$ divides the polynomial discriminant $\Delta(X, z)$ (since $v_{\pm x}(J) \ge 3$ and $v_{\pm x}(d) \ge 3$ force $v_{\pm x}(\Delta) \ge 4 \cdot 3 = 12$ at both $+x$ and $-x$, strictly exceeding the $u^6$ factor $(X^2 - x^2)^6$), and that both the $+x$ surplus ($v_{+x}(J) \ge 3$) and the negated $-x$ surplus ($v_{-x}(J) \ge 4$) hold as predicted. At $(11, 67)$ and $(13, 79)$, the sample suites include palindromic words exhibiting exact collapse $P \times P^{\mathrm{rev}} \equiv 0$ as in Remark~\ref{rem:reciprocal}.

The companion repository at \href{https://github.com/jonashertner/doubling-past-one-third}{github.com/jonashertner/doubling-past-one-third} provides a runner \texttt{run\us all.py} that executes three standalone, dependency-minimal Python/SymPy scripts in under $15$ seconds with zero warnings:
\begin{enumerate}
\item[(a)] \texttt{verify\us negated\us root\us and\us backward\us jump.py} verifies the complementary-minor identities, the two-case unimodular shear proof of Proposition~\ref{prop:disc-div}, the $\pi$-adic bootstrap of Lemma~\ref{lem:bootstrap}, the Pareto-minimal valuation signatures of Lemma~\ref{lem:q2-div}, all rational strong-duality bounds of Theorem~\ref{thm:B} and Table~\ref{tab:pinned-orbits}, the sharpness witnesses of Theorem~\ref{thm:C}(3), and the exact vertex coordinates of Figure~\ref{fig:polytope};
\item[(b)] \texttt{verify\us square\us branch\us and\us 3p8.py} verifies the scaling invariance and partial-coincidence impossibility of Lemma~\ref{lem:B2-nonzero}, the exact symbolic expansions of Propositions~\ref{prop:3m-vanishing} and~\ref{prop:square-local} (including~\eqref{eq:t2-disc-simple}, \eqref{eq:t3-disc-simple}, the nuisance-independent leading terms of $M_1/\beta$ and $M_2/\beta$, and the Case~2 order-$4$ discrepancy in $c_1 - p U_0^2 a$), an $80$-trial $\F_{307}[[t]]$ local ODE valuation census for $m \in \{1, 2, 3, 4\}$, and all four global subcases of Theorem~\ref{thm:A};
\item[(c)] \texttt{verify\us finite\us field\us examples.py} verifies all live finite-field computations in Table~\ref{tab:ff-checks}, including the $756$ common-miss steps at $(7, 71)$ and the palindromic collapses at $(11, 67)$ and $(13, 79)$.
\end{enumerate}

\end{document}